\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[inner=29mm,outer=28mm,top=28mm,bottom=27mm,
  headheight=23pt,headsep=8mm,footskip=13mm]{geometry}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{array,booktabs,enumitem,needspace,etoolbox}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{fancyhdr,titlesec}
\usepackage{hyperref}
\usepackage{bookmark}
\input glyphtounicode
\definecolor{ink}{HTML}{162F4D}
\definecolor{accent}{HTML}{0B6163}
\definecolor{muted}{HTML}{465B6C}
\definecolor{pale}{HTML}{CAD8DE}
\hypersetup{
  pdftitle={Integral Obstructions for Periodic Motions of Circles},
  pdfauthor={Rui Hao},
  pdfsubject={Cyclic motion, integral graph relations and norm obstructions},
  pdfkeywords={configuration spaces, link homotopy, free Lie algebras, cyclic groups, gain graphs},
  pdfcreator={LaTeX with hyperref},pdfdisplaydoctitle=true,
  colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
  bookmarksnumbered=true,bookmarksopen=false}
\renewcommand{\headrulewidth}{0.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{pale}\leaders\hrule height\headrulewidth\hfill}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{accent}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{3.0ex plus .8ex minus .2ex}{1.2ex}
\titlespacing*{\subsection}{0pt}{2.0ex plus .6ex minus .2ex}{.8ex}

\hypersetup{bookmarksdepth=2}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2.1em}}
\makeatother
\pretocmd{\section}{\Needspace{7\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{5\baselineskip}}{}{}
\allowdisplaybreaks[1]
\setlist{leftmargin=*,itemsep=2pt,parsep=0pt,topsep=4pt}
\numberwithin{equation}{section}
\newtheoremstyle{statement}{8pt plus 2pt}{6pt plus 2pt}{\itshape}{}{\bfseries\color{ink}}{.}{.5em}{}
\newtheoremstyle{upright}{8pt plus 2pt}{6pt plus 2pt}{}{}{\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{statement}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\theoremstyle{upright}

\newtheorem{problem}[theorem]{Open problem}
\newtheorem{mainthm}{Theorem}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Oc}{\mathcal O}
\newcommand{\G}{\mathfrak g}
\newcommand{\one}{\mathbf 1}
\newcommand{\uu}{\mathbf u}
\newcommand{\ang}{\vartheta}
\newcommand{\eps}{\varepsilon}
\newcommand{\sym}{\mathfrak S}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\cE}{\mathcal E}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cD}{\mathcal D}

\newcommand{\cP}{\mathcal P}
\newcommand{\cL}{\mathcal L}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}

\newcommand{\la}{\lambda}
\newcommand{\La}{\Lambda}
\newcommand{\tate}{\widehat H}
\newcommand{\mk}{\overline M}

\newcommand{\bfv}{\mathbf v}

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\cyc}{\operatorname{cyc}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Conf}{\operatorname{Conf}}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\cpt}[1]{\par\smallskip\noindent{\small\color{muted}#1}\par}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\prosehead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\title{Integral Obstructions for Periodic Motions of Circles}
\author{Rui Hao}
\date{December 27, 2026}
\begin{document}
\thispagestyle{empty}
\pdfbookmark[1]{Integral Obstructions for Periodic Motions of Circles}{cover}
\null\vspace*{.224\textheight}
\begin{center}
{\fontsize{27}{34}\selectfont\bfseries\color{ink}
Integral Obstructions for\\[2pt]
Periodic Motions of Circles\par}
\vspace{14mm}
{\Large Rui Hao\par}
\vspace{5mm}
{\large December 27, 2026\par}
\end{center}
\vfill\null
\clearpage
\pdfbookmark[1]{Abstract and contents}{abstract}
\section*{Abstract}
Let $p\ge5$ be prime. Consider a based $S^{p-1}$-family of motions
of $p$ disjoint horizontal circles of prescribed common radius
$0<\rho<1$. The circles permute cyclically in the complement
of a distinguished unit circle. We require nullity after deleting
the distinguished circle over one period and after deleting each
small circle over $p$ periods, all in the embedding space. We
then allow the distinguished circle to cross itself. After
unfolding $p$ periods the observed table retains every integral
coefficient but reduces the relative positions modulo $m$.

For angular budget $R$ put $L=\lceil 2R\rceil-1>0$ and $s=m/L$. The lattice of
first moments of all admissible graph relations lies in the fourth
lower central term of the derived free Lie algebra for $s>5$. For
$5<s\le6$ we bound it on both sides over the integers and reduce the
extra contribution from fixed residue positions to a norm test in its
actual four-block image. On a sufficiently small right-hand interval
at each fixed $a_0\in[5,6)$, and for sufficiently large primes, only
the cubic character can contribute. The dimension is at most
$\tfrac14\binom{p-5}{3}$. Suppose also that $p\mid m$ and
$s=p/q$ in this interval, where $q=\lfloor p/s\rfloor>0$.
A nonzero slope-one correction then forces a rank increase of
one for every legal short-chord expansion of the input. A motion with
31 small circles has a permanent coefficient of $+31$ and
zero correction. The general vanishing question remains open.
\begingroup
\small
\setlength{\parskip}{0pt}
\renewcommand{\baselinestretch}{1.145}\selectfont
\tableofcontents
\endgroup
\clearpage

\section{Fixed positions and the main results}\label{sec:intro}

A cyclic permutation of $p$ labels closes after $p$ periods. During
these periods a material point on a circle can wind around the
distinguished component. Recording relative winding numbers assigns
a position to each multilinear direction of the motion. An observer
who knows these positions modulo $m$ may lose distinctions between
different lifts. We study the part of this loss that remains after
the distinguished component is allowed to cross itself.

The extra difficulty comes from a residue position fixed by the
cyclic permutation. Consider a difference with zero table.
At a moving position one can choose one residue in the orbit and
transport every summand there. At a fixed position only the sum
over all $p$ translates must vanish.
The distinction survives even though the coefficients in the table
are integers. The example in Section~\ref{sec:examples} gives a
nonzero permanent difference at a fixed position that is already
accounted for by a relation before unfolding.

Throughout, $P=\Z/p\Z$, $p\ge5$ is prime, $\sigma i=i+1$,
$C=\langle\sigma\rangle$ and $N=\sum_{i=0}^{p-1}\sigma^i$.
Let $F$ be the ordinary free Lie algebra over $\Z$ on the letters of
$P$. A subscript $P$ denotes multidegree one in each letter. Put
\[
 \G=F',\qquad \Gamma_1=\G,\qquad
 \Gamma_{j+1}=[\G,\Gamma_j],\qquad
 L_6=(\Gamma_5+\G'')_P .
\]
Primes on Lie algebras denote derived algebras. In particular,
$\G''=[[\G,\G],[\G,\G]]$. The parameter $s=m/L$ compares the
modulus with the largest permitted integral height difference on
one edge. We take $L>0$. The graph lattice $M(s)\subseteq F_P$
is the sum of the first moments of relations between lifts at a
single residue, over \emph{all} admissible graphs. Its integral
definition is given in Section~\ref{sec:graphs}.

\begin{mainthm}[Integral bounds and reduction]\label{thm:A}
For every $s>5$ one has $M(s)\subseteq(\Gamma_4)_P$. For
$5<s\le6$ one has
\begin{equation}\label{eq:sand}
 L_6\ \subseteq\ M(s)\ \subseteq\ (\Gamma_4)_P .
\end{equation}
In this latter range write $P_4$ for the quotient onto
$Q=(\Gamma_4)_P/L_6$ and
$\mk=P_4 M(s)$. The quotient $Q$ decomposes into summands on partitions
into four blocks of size at least two. For $x\in M(s)^C$,
\[
 x\in NM(s)\quad\Longleftrightarrow\quad P_4x\in N\mk .
\]
The image $\mk$ in this test is generated over the integers.
\end{mainthm}

To relate this statement to the observations, put
$G=(F_P)_C$ and let $\pi:F_P\to G$ be the projection. Let
$I_{m,L}$ be the group of relaxed differences between inputs with
the same complete table. Single-period relations account for
$m\pi M(s)$. Write $\cD=I_{m,L}/m\pi M(s)$ for the additional
contribution, called the \emph{correction}. It can occur only for
$m$ divisible by $p$ and $q=\lfloor p/s\rfloor>0$. The nonzero
fixed positions are then indexed by slopes $c\in\Fp^\times$.
Their invariant relations $r\in R_c^C$ give moments $X_c(r)$.
Section~\ref{sec:graphs} identifies $\cD$ with their joint image
in $M(s)^C/NM(s)$. This group is killed by $p$. We use the action
of $g_t:i\mapsto ti$ on ordinary Lie words and put
$e=\dim_{\Fp}\cD$.

The distinction between the two norm equations can be seen
before choosing coordinates. The ambient four-block quotient is
free over $\Z C$, so every invariant in $Q$ has a norm preimage.
The question is whether a preimage can be chosen in $\mk$.
Discarding an integral index in this image can erase an entire
obstruction. Section~\ref{sec:comparison} illustrates the issue
with five factors of order eleven in a comparison lattice.

\Needspace{15\baselineskip}
\begin{mainthm}[Characters and dimensions]\label{thm:B}
For $5<s\le6$ and $p\ge11$, the correction has only the possible
characters $t^{-2},t^2,t^{-3},t^3$ and
\[
                  e\le \tfrac12\binom{p-5}{3}.
\]
For each fixed $5\le a_0<6$ there are $\eta>0$ and $p_0$ such that
\begin{equation}\label{eq:range}
 p>p_0,\qquad a_0<s\le a_0+\eta\le6
\end{equation}
imply that only $t^3$ can occur. The image from slope one then
equals the full correction and
\[
                  e\le \tfrac14\binom{p-5}{3}.
\]
The proof gives no effective uniform choice of the interval or of
the prime threshold.
\end{mainthm}

In the small cases $p=5,7$ there is no four-block term.
For the next statement assume $p\mid m$, $q>0$ and $s=p/q$.
Let $r\in R_1^C$. By taking one partition per orbit as in
Section~\ref{sec:sandwich}, choose an integral preimage $b_0$
of $P_4 X_1(r)$ under $N$ in $Q$. In the expansions
of Section~\ref{sec:chord} a summand uses one short chord per block.
The two matrices $C_0,C_1$ have one row per pair of these chords
in each summand. The first records endpoint distances. The second
can be read from overlaps of arcs.

\begin{mainthm}[A necessary rank condition]\label{thm:C}
Fix $5\le a_0<6$. Use the interval and prime bound of
Theorem~\ref{thm:B} and suppose
$p>p_0$ and $a_0<s=p/q\le a_0+\eta\le6$.
If $r$ gives a nonzero correction,
then \emph{every} complete legal short-chord expansion for that
input satisfies
\begin{equation}\label{eq:rank}
       \rk_{\Fp} C_1=\rk_{\Fp} C_0+1 .
\end{equation}
A nonzero $\cD$ thus requires some slope-one input with this
property. The condition is necessary only.
\end{mainthm}

Throughout $5<s=p/q\le6$, an exact integral solution of the
distance equations kills the two signed tests without a
primitivity hypothesis. A lift modulo $p^2$ gives this
conclusion when the actual column lattices are primitive
or divisibility in them is established separately.

The proofs of Theorems~\ref{thm:A}--\ref{thm:C} occupy
Sections~\ref{sec:blocks}--\ref{sec:chord}. The quantifiers in
\eqref{eq:range} matter even at endpoints $s=p/q$. We leave one
boundary membership problem open there. The general assertion
$X_1(R_1^C)\subseteq NM(s)$ is not among the results.

\subsection{Relation to earlier work}

Brendle and Hatcher \cite{BH} compare spaces of unlinked round
circles and smooth unlinks. Damiani \cite{Dam} surveys descriptions
of the loop braid groups. Boyd and Bregman \cite{BB} use
separating systems to study embeddings of split links and
their motion groups. The motions here form based
$S^{p-1}$-families with a moving time seam in a filling. The radius,
the frame and the budget refer to their representatives. A homotopy
equivalence of unrestricted spaces alone gives no estimate for
that budget.

The configuration-space fibration of Fadell and Neuwirth \cite{FN}
and the homotopy groups of wedges of spheres \cite{Hilton} supply
the underlying point-space calculation. Kohno \cite{Kohno}
describes the four-term relations for the homology of the based
loop space of an ordered Euclidean configuration space. In
another setting, Cohen, Kohno and Xicot\'encatl \cite{CKX}
study Lie algebras of orbit configurations over the upper
half-plane. Here the lifts lie in the infinite cyclic cover
of the complement of a distinguished circle. The angular
constraint restricts which collision meridians can contribute.

Cohen, Komendarczyk and
Shonkwiler \cite{CKS} study injectivity of the $\kappa$-invariant
on homotopy Brunnian links. Komendarczyk, Koytcheff and Voli\'c
\cite{KKV} relate iterated Whitehead products to trees in a
diagrammatic setting. In our problem the deletion conditions are
imposed before relaxation, the observation includes a cyclic sum,
and each folded position retains its entire integral coefficient.

The algebra uses gain graphs \cite{Zas}, partial commutation
\cite{CF,DK} and free Lie algebra methods \cite{Reut}.
Robinson \cite{Rob} studies integral tree representations by
partition complexes. Arone and Kankaanrinta \cite{AK} compute
mod-$p$ homology of Young subgroups with Lie module coefficients.
Here the coefficients for transfer are the particular sublattice
cut out by the graph relations or its actual quotient image.
Changing the lattice can change both boundary tests. We use the
standard transfer and cyclic resolutions in \cite{Brown} and
supply the comparisons and signs needed for these coefficients.
The assertions below concern this specified observation problem.
We make no claim of priority or of a method of physical motion
control.

\subsection{Guide to the proofs}

Section~\ref{sec:model} fixes the observation and explains how
to realize a tree at positive radius. Section~\ref{sec:graphs}
identifies the correction and its source. The cut argument in
Sections~\ref{sec:blocks}--\ref{sec:sandwich} produces the
integral bounds. Sections~\ref{sec:test}--\ref{sec:finite}
give the character tests, and Sections~\ref{sec:distance}
and~\ref{sec:chord} turn them into distance equations.
Sections~\ref{sec:examples}--\ref{sec:question} give realizations,
a finite test and the remaining question.

The geometric justification is in Appendices~\ref{sec:topology}
and~\ref{sec:width}. Appendix~\ref{sec:bounds} treats larger
ratios. Appendices~\ref{sec:cost}--\ref{sec:smallq} bound the
source and the coverage threshold. Appendices~\ref{sec:window}
and~\ref{sec:fourcuts} recover data from the fixed graph and
from one cut. Appendix~\ref{sec:verification} describes the scope
of the numerical certificates.

\section{The motions and their integer tables}\label{sec:model}

\subsection{The two deletion conditions}
Let $K$ be the oriented parametrized unit circle in $Z=0$ in
$\R^3$. Choose the same radius $0<\rho<1$ for all $p$ small circles
before constructing a motion. They have the horizontal frame
$(e_1,e_2)$ and material points $x_i=c_i+\rho e_1$, where $c_i$
are their centres. A based family has parameter $u\in S^{p-1}$
and time seam
\[
                  x_i(u,t+1)=x_{i-1}(u,t).
\]
The reference motion cyclically exchanges separated circles in a
distant ball, keeping them in $Z=0$. We work in its component.
The circles are initially unlinked. Distinct components stay disjoint at all stages.

For $x_i=(X,Y,Z)$ put
\[
 \ang_i(u,t)=\frac1{2\pi}\widetilde{\arg}
             (X^2+Y^2+Z^2-1+2\mathrm i Z).
\]
Use the continuous lift along the actual $p$ periods, with compatible
time shifts for the labels. Its reference has zero net winding.
The input condition is
\begin{equation}\label{eq:width}
 \sup_{u,i,\,0\le t\le p}
 |\ang_i(u,t)-\ang_i(u,0)|\le R,\qquad
 L=\max(0,\lceil2R\rceil-1).
\end{equation}
The initial configuration may depend on $u$. Both the time origin and
the material point in this formula are fixed.

We first take the common kernel in the space of parametrized
embeddings. After deleting $K$ the family must be null over one
period. After unfolding $p$ periods it must be null on deletion
of each small circle separately. No null homotopies are recorded.
During a filling the seam may move, the distinguished component
may move, and the budget is removed. Strict components may be
deformed through smooth embeddings. A component permitted to
cross itself may be any continuous circle map. These permissions
enter only after the strict kernel has been taken. We denote the
map allowing the distinguished component to cross itself by $i_*$.

\subsection{Cyclic Lie directions}

In a word each letter below occurs once. We identify a label $i$
with a Lie generator $x_i$ when writing a bracket. For an ordered
word $w$ write $[w]Y$ for its coefficient in a tensor $Y$, and
$[w]$ in a subscript for its cyclic order, taken up to rotation.
Reversal is a distinct order. Let $\cyc$ denote the projection
to cyclic words. The lattice $T$ of directions is obtained by
opening at a root $i$. More explicitly,
\[
       v^{(i)}=\sum_w v_{[iw]}\,w\in\Lie(P\setminus\{i\}),
       \qquad v=\cyc(x_i v^{(i)}).
\]
Here $\Lie(B)$ denotes the multilinear Lie lattice on $B$.
The condition at one root implies it at every root.
Indeed $\cyc([A,B]D)=\cyc(A[B,D])$ moves the root through a
bracket. Opening at $i$ is thus an integral isomorphism and
$\rk T=(p-2)!$. It is convenient to work with ordinary brackets
$[U,V]=UV-VU$. In the graded point-space calculation a rooted
word $w$ acquires the sign of the entire permutation $(i,w)$.
This changes the bracket convention to the ordinary one up to
the orientation of the generator. A cyclic shift of $p$ letters
is even. Other relabellings have a common sign, which may be
implemented by reversing the parameter sphere.

Given a graph $H$ on the labels, let $T_H\subseteq T$ be the
\emph{integer span} of the following constructions. Start with
the cyclic word of a seed edge. To attach a new vertex $j$ to a
present vertex $i$ along an edge, replace $x_i$ by $[x_i,x_j]$.
Continue to a spanning tree. One may reverse a sign at any step.
Equivalently, at each join of two branches retain representatives
of both children, require an edge between those representatives
and pass one of them to the parent. At the seed take $\cyc(UV)$
for the two resulting branches. Expanding from the seed proves
the equivalence. If $H$ is disconnected then $T_H=0$. We use $S$
for translation on $T$, including reopening the root if necessary.

\subsection{The position and comparison maps}

Set $\La=\Z^P/\Z\one$, let $(\sigma\la)_i=\la_{i-1}$ and let
$H_\la$ contain exactly the pairs with $|\la_i-\la_j|\le L$.
The formal symbol $t^\la$ denotes a position in the group ring.
For $k\in\La$ define
\begin{equation}\label{eq:Phi}
 \begin{split}
 \Phi(k,v)&=\sum_{i\in P} k_i[x_i,v^{(i)}]\in F_P,\\
 [w]\Phi(k,v)&=(k_{w_0}-k_{w_{p-1}})v_{[w]} .
 \end{split}
\end{equation}
The second formula follows by cutting a cyclic word on the two
sides of the root. It also verifies independence of the common
height origin. For $U,V$ on disjoint supports and
$v=\cyc(UV)$, a height equal to $1$ on the support of $U$ and
$0$ on that of $V$ gives exactly $[U,V]$.

\begin{prop}[Integer model]\label{prop:model}
Let $\cE(R)$ be the group of strict classes submitted under
\eqref{eq:width} and both deletion conditions. In the coinvariants
of the augmentation ideal of $\Z[\La]$ tensored with $T$, put
$b_\la(v)=[(t^\la-1)v]$. Then
\begin{equation}\label{eq:geom}
 \cE(R)=\bigoplus_{\la\ne0\ \mathrm{mod}\ C} b_\la(T_{H_\la}),
 \qquad i_*b_\la(v)=\pi\Phi(\la,v)\in G .
\end{equation}
Only permitting small components to cross themselves preserves
the strict class. Permitting all individual self-intersections
gives the same comparison as permitting them on $K$.
The integral identification on the relaxed side is
\[
 G\simeq T/N_ST,\qquad
 \pi\Phi(\la,v)\longmapsto
 \left[\sum_i\la_i S^{-i}v\right],\qquad N_S=\sum_j S^j .
\]
Here $N_S$ has $p$ terms. If $L=0$ the source in
\eqref{eq:geom} vanishes.
\end{prop}

Appendices~\ref{sec:topology} and \ref{sec:width} give the
comparison and the width necessity. We give the positive-radius
realization below because it also specifies the motions in the
examples. The subsequent algebra can be read directly from
\eqref{eq:Phi} and \eqref{eq:geom}.

For $W=\sum b_\la(v_\la)$ the unfolded table $Z=NW$ has
$Z_{\sigma^j\la}=S^j v_\la$ away from the origin. Each nonzero
position orbit has length $p$, since an integral vector fixed
up to a constant by a nontrivial translation is constant.
The entry at zero is $-\sum_\la N_S v_\la$. The complete observation is
\begin{equation}\label{eq:obs}
 (O_m W)_\alpha=\sum_{\la\bmod m=\alpha} Z_\la\in T,\qquad
 \alpha\in\La/m\La,\qquad I_{m,L}=i_*(\ker O_m).
\end{equation}
In particular the origin is included. Reduction modulo $m$ applies
only to positions. Each attainable table gives a coset of $I_{m,L}$
on the relaxed side. We call a relaxed difference \emph{permanent}
when its norm in $F_P$ is nonzero. Such a difference has infinite
order since $F_P$ is torsion free.

\subsection{Realization at the prescribed radius}\label{sec:real}
Fix a signed growth tree at position $\la$, and choose
$0<\epsilon<R-L/2$, $\epsilon\le1/10$. For an edge $ij$ we
construct a based meridian sphere with relative sheet number
$k=\la_j-\la_i$. We take $\la$ with sign opposite to the lifted
angular sheets. Thus the two local sheets $n_i,n_j$ meet after the
height translation precisely when
$n_i+\la_i=n_j+\la_j$. All passive circles stay far away.

A positive turn raises a centre, moves it above the axis of $K$,
lowers it through the disk along the axis and returns below the
disk to the distant reference region. The material point has
horizontal coordinate $\rho$ at the crossing. The entire small
circle fits inside the disk there, and its lifted angle stays
between zero and one turn. Reversing the path gives a negative
turn. These paths can be used successively, with the remaining
circles at rest.

For $k=2n$ make $n,-n$ turns. Far from $K$ move one centre over a
sphere of radius greater than $2\rho$ about the other. The two
circles have either different heights or disjoint horizontal
disks. Transport to this sphere and back can be taken arbitrarily
far away, with angular error below $\epsilon$. This includes $k=0$.

For $k=2n+1>0$ first make $n,-n$ turns and put
\[
 b=\frac{1+\rho}{2},\qquad H=\frac{(1-b^2)\epsilon}{16},\qquad
 x_\pm(v)=(0,0,H)\ \pm\ (bv_1,bv_2,Hv_3/2),\qquad v\in S^2 .
\]
Bring the negative side from below, taking its centre up the axis
through the disk. At height $H$ move the material point to
$(-b,0,H)$. Bring the positive side down from above to $(b,0,H)$.
The respective sheet numbers are $-n-1$ and $n$. On the ellipsoid
$0<Z\le3H/2$ and
\[
             \frac{2Z}{1-b^2-Z^2}<\epsilon .
\]
Hence the principal angle in turns is between $1/2-\epsilon$ and
$1/2$. Recover each centre by subtracting $\rho e_1$. The circles
are both above $K$. At equal height they are separated by
$2b>2\rho$. Return along the incoming paths. Exchange the endpoints
and adjust the orientation for a negative odd $k$.

In the point-space calculation the local sphere or ellipsoid can
be shrunk to a small meridian. Its degree is one, with a choice
of orientation, on exactly the prescribed relative sheet. The
small circles in the input have kept radius $\rho$ throughout.
Each edge costs at most $|k|/2+\epsilon<R$.

The $p-1$ two-spheres give an iterated Whitehead product of dimension
$p$. The attaching maps factor through wedges, so a parameter
uses at most one of the edge spheres or its access path at a time.
The cost is their maximum. A connected tree fixes all height
differences, so its only position is $\la$. Deletion of any small
circle kills an incident edge. Subtract the same tree at zero
displacement to obtain the other deletion condition. This realizes
$b_\la(v)$.

Use $S^p=S^{p-1}\wedge(I/\partial I)$ to insert the sphere into a
pause of the reference motion. On a collar shrink the pause to
recover the given parametrization outside the insertion. Disjoint
parameter disks and reversal of a parameter give arbitrary finite
integer sums. Unfolding then takes the simultaneous norm in
\eqref{eq:obs}. This construction applies in particular to each
integral certificate below. Its use of the horizontal frame is
essential to the stated range of prescribed radii.

\section{Graph relations and the fixed-position correction}\label{sec:graphs}

\subsection{Admissible gains and all connected lifts}
We work with $s=m/L>5$, $m,L\in\Z_{>0}$. For auxiliary label sets
and real $s$ the cycle inequality below defines the same monotone
family of lattices. On a finite set this inequality is constant
between finitely many rational thresholds with the indicated closed
upper endpoints. One can thus use a rational realization when
working at any specified parameter.

Give each oriented edge $ij$ of a connected graph $H$ an integer
gain $\eps_{ij}\in\{0,1,-1\}$, with $\eps_{ji}=-\eps_{ij}$.
Write $\eps(Z)$ for the sum around a directed cycle. Admissibility
means
\begin{equation}\label{eq:gains}
           |Z|\ge s|\eps(Z)|\quad\text{for every simple cycle }Z .
\end{equation}
We allow missing edges. A graph is balanced if all cycle sums vanish.
For an admissible graph the system
\[
                 |y_i-y_j+m\eps_{ij}|\le L
\]
has an integer solution. Indeed the inequalities are directed
difference constraints with lengths $L-m\eps_{ij}$ on the arcs from
$j$ to $i$. Both orientations of \eqref{eq:gains} exclude negative
cycles, and shortest distances from a new source are integral.
Conversely summation gives \eqref{eq:gains}. In an actual residue
table we may take $0\le y_i<m$. The gain on a short pair is unique
because $2L<m$. Shifting the reference by $m$ times an integer
vector changes the gains by a coboundary.

For $k\in\La$ keep the edges on which $k_i-k_j=\eps_{ij}$,
and call the resulting graph $H_k$. Use only connected $H_k$.
There are finitely many potentials, since integration on a spanning
tree determines one modulo constants. The corresponding position
is $y+mk$. A connected balanced graph has only one such potential.
With $\Sigma$ denoting the sum of directions, put
\begin{equation}\label{eq:M}
 \begin{aligned}
 M_H&=\bigoplus_k T_{H_k},&
 R_H&=\ker(\Sigma:M_H\longrightarrow T),\\
 X_H(f)&=\sum_k\Phi(k,f_k),&
 M(s)&=\sum_H X_H(R_H)\subseteq F_P .
 \end{aligned}
\end{equation}
The sum includes all connected unbalanced admissible gain graphs.
Changing the reference alters $X_H$ by a term
$\pm\Phi(t,\Sigma f)$, zero on $R_H$. Adding available edges and
setting unused components to zero preserves every old relation.
Consequently the sum can equally be taken over completed residue
graphs, including those with repeated positions. It is stable
under all permutations. Each relation produces an actual difference
with relaxed value $m\pi X_H(f)$, since the common reference cancels
in \eqref{eq:Phi}. Both the chosen residue and the origin have zero
coefficient sum even before unfolding.

\subsection{A free summand for division}
Let $A_B=\ker(\Z^B\xrightarrow{\sum}\Z)$ for any finite set $B$.
Write $\Delta=\sigma-1$. We record the integral facts needed to
divide after taking fixed positions.

\begin{lemma}\label{lem:free}
The map $\Phi:\La\otimes T\to F_P$ is a $C$-isomorphism.
One has $\ker N_S=(S-1)T$.
The subgroup $G_0=\pi(F''_P)$ is free,
$G=G_0\oplus\Z/p$, and the norm $G\to F_P$ is injective on
$G_0$. The image $\cJ=\pi((\Gamma_3)_P)$, where the projection is
taken on full support, is primitive in $G_0$.
\end{lemma}

\begin{proof}
Fix a terminal letter $r$. Coefficients of words ending in $r$
are integral coordinates for a multilinear Lie polynomial. Indeed
the corresponding right-normed combs span by Jacobi and give the
identity matrix on these words. Set $k_r=0$ and split those
coordinates according to the initial letter $i\ne r$. For
$\Phi(e_i,v)$ the $i$-block is exactly the terminal-$r$ coordinates
of $v^{(i)}$ and all other blocks vanish. This proves the first
claim, including the absence of any factorial. Coinvariants in
\[
       0\longrightarrow T\longrightarrow\Z^P\otimes T
           \longrightarrow F_P\longrightarrow0
\]
give the stated description $G=T/N_ST$ by taking
$e_i\otimes v$ to $S^{-i}v$.

For a $C$-lattice $B$ put
$\tate^0(C,B)=B^C/NB$ and
$\tate^{-1}(C,B)=\ker N/\Delta B$. These groups alternate
in the two-periodic complete resolution. A free $\Z C$-module
has both groups zero. In the multilinear part of the
Chevalley--Eilenberg complex for $F$, positive homology on this
support vanishes. The enveloping algebra is the tensor algebra
and its augmentation ideal is free on the last letters, so the
only positive homology is in single-letter degrees. The top term
is $\bigwedge^p\Z^P$, trivial under $C$. All intermediate terms
are free over $\Z C$, since a nontrivial proper partition has
orbit length $p$. Dimension shifting through the $p-2$ intermediate
terms gives
\[
       \tate^0(C,F_P)=0,\qquad \tate^{-1}(C,F_P)=\Fp .
\]
The middle term $\Z^P\otimes T$ above is also free with diagonal
action. Another shift gives $\ker N_S=(S-1)T$. The torsion of
$G$ is exactly the norm kernel $\Fp$, since composing the norm
with projection multiplies by $p$.

Let $D_i$ sum the coefficients of linear words beginning with $i$.
For $|B|\ge2$ the map $D:F_B\to A_B$ has kernel $F''_B$ by
Lemma~\ref{lem:blocks}. If $\Delta Y\in F''_P$ then
$DY\in A_P^C=0$. Thus $(F''_P)_C$ embeds in $G$. The block
decomposition in that lemma makes $F''_P$ free over $\Z C$ and
gives a free quotient $F''_P/(\Gamma_3)_P$ over $\Z C$ as well.
This proves primitivity of $\cJ$ in $G_0$. Finally
$(A_P)_C=\Z/p$, generated by the class of $e_1-e_0$.
The torsion of $G$ injects into this quotient and has order $p$.
This proves the splitting and the claim about the norm.
\end{proof}

\subsection{The two types of orbit}
At a residue with orbit of length $p$ choose a single representative
and transport every term to it. The coefficient sum in that cell
of $O_m$ is zero precisely for a relation in \eqref{eq:M}. This
part contributes $mA(s)$ with $A(s)=\pi M(s)$, allowing also
single-period relations at fixed cells. The zero residue has only
the constant connected lift because $m>L$.

A fixed residue has constant successive differences modulo $m$,
killed by $p$. Nonzero ones require $m=hp$. Set
\[
 q=\lfloor L/h\rfloor=\lfloor p/s\rfloor,\qquad
 x_i=[ci]_p,\qquad c\in\Fp^\times ,
\]
where brackets with a subscript $p$ denote least nonnegative
residues. The fixed cell is $hx$ up to a constant. If $q=0$
it admits no connected lift. Otherwise the graph $H_c$ contains
all edges satisfying $|x_i-x_j+p\eps_{ij}|\le q$, and the
actual lifts are $h(x+pk)$. We abbreviate $R_{H_c},X_{H_c}$
by $R_c,X_c$. Translation acts affinely on potentials. Its common
offset cancels from $X_c$ on $R_c$, which makes that map equivariant.

\begin{prop}[Image of the correction]\label{prop:correction}
For $s>5$ let $B(q)=\sum_{c\ne0}p^{-1}\pi X_c(R_c^C)$,
interpreted as zero if the fixed cells are absent. The division
takes place in $\cJ\subseteq G_0$. Then
\begin{equation}\label{eq:correction}
 \begin{split}
 I_{m,L}&=m(A(s)+B(q)),\qquad pB(q)\subseteq A(s),\\
 \cD&\simeq (A(s)+B(q))/A(s)
   \simeq \sum_{c\ne0}[X_c(R_c^C)]
                    \ \subseteq\ \tate^0(C,M(s)).
 \end{split}
\end{equation}
In particular all slopes are detected from slope one and its
multiplicative relabellings.
\end{prop}

\begin{proof}
In a nonzero fixed cell each actual lift has a free orbit. A
one-period choice $f\in M_{H_c}$ unfolds to $r=Nf$.
The folded coefficient is $\Sigma r$, and if this is zero
the origin cancels too. Conversely any $r\in R_c^C$ has such an
$f$, by taking its direction on one lift per orbit. Write
$w=\Sigma f$. We have $N_S w=0$ and so $w=(S-1)t$ for some
$t\in T$. The value of the chosen one-period motion in $G$ is
\[
       \alpha=h\pi\Phi(x,w)+m\pi X_c(f).
\]
In $T/N_ST$ the first unscaled term is represented by
$\sum_i(x_{i+1}-x_i)S^{-i}t$, which lies in
$cN_St+pT$. Hence $\alpha\in mG=mG_0$.
On unfolding, $p\alpha=m\pi X_c(r)$. The upper inclusion
of Theorem~\ref{thm:A}, proved below independently of this
proposition, gives $A(s)\subseteq\cJ$. Write $\alpha=m\beta$
with $\beta\in G_0$. Cancel $m$ in $G_0$ to get
$p\beta=\pi X_c(r)$ and use the torsion-free quotient
$G_0/\cJ$ to get $\beta\in\cJ$.

Applying the norm and cancelling $p$ in $F_P$ gives
$N\beta=X_c(r)$. Since the norm is injective on $G_0$, a sum
of the $\beta$ lies in $A(s)$ exactly when the corresponding sum
of the $X_c(r)$ lies in $NM(s)$. This proves \eqref{eq:correction}.
The maps $g_t$ normalize $C$, preserve $M(s)$ and permute the
nonzero slopes transitively. A relabelled certificate is inserted
using the original reference exchange, with the sign adjustment
described in Section~\ref{sec:model}.
\end{proof}

For a fixed $q$ the largest possible ratio is $p/q$ and the graph
lattice there is smallest. A proof of vanishing at that endpoint
applies to smaller ratios with the same $q$. Failure of membership
at the endpoint requires a new test when the lattice grows.

\subsection{The quantifier in the source condition}\label{sec:sourcequant}

At slope one write $D_*=T_{H_1}$, where the underlying graph
has all circular steps of length at most $q$. Every growth tree
integrates to a potential, hence $\Sigma M_{H_1}=D_*$. In the
notation of the proof, the exact source statement is
\begin{equation}\label{eq:quant}
 \begin{aligned}
 r\in NR_1
 &\ \Longleftrightarrow\ 
       \exists\,t_0\in D_*\quad w=(S-1)t_0\\
 &\ \Longleftrightarrow\ t\in D_*+T^C
             \quad\text{for any solution }w=(S-1)t\text{ in }T .
 \end{aligned}
\end{equation}
Indeed if $r=Na$, $a\in R_1$, then $f-a=(\sigma-1)b$ on the
free lift orbits and $t_0=\Sigma b$ works. Conversely lift $t_0$
to $b$ and take $a=f-(\sigma-1)b$. The same argument, starting
with any $w\in D_*$ of norm zero, gives
\[
       R_1^C/NR_1\simeq \ker(N_S|D_*)/(S-1)D_* .
\]
Source vanishing suffices for zero correction. Membership in
$NM(s)$ also permits relations from other graphs.

For an explicit check on the quantifier, read the cyclic order of
constant step $(p-1)/2>q$. Every word of a growth tree has the
last attached short pair adjacent. The indicated coefficient
vanishes on $D_*$. A right comb opened in that order has unit
coefficient there. Its norm reads $p$ since the order is translation
invariant. Adding this norm to a solution in $D_*$ supplies a
solution outside $D_*$ without changing $w$.

There is a useful sign check. For $x_i=i$ one has
$\sigma x=x-\one+pe_0$. On iterating, the offset on potentials
is $h_j=\sum_{i<j}e_i$, with $0\le i<j$. Thus
\begin{align*}
 X_1(r)&=NX_1(f)+\sum_j\Phi(h_j,S^jw)\\
 &=NX_1(f)+\sum_i\Phi(e_i,t-S^{i+1}t)\\
 &=N\big(X_1(f)-\Phi(e_0,St)\big).
\end{align*}
The telescope gives an ambient norm preimage. It provides no
membership assertion for that preimage in $M(s)$.

\section{Integral block coordinates and cuts}\label{sec:blocks}

\begin{lemma}[Block coordinates]\label{lem:blocks}
The first-letter sums give $F_B/F''_B\simeq A_B$ for $|B|\ge2$.
With $\Pi$ ranging over partitions of $P$ into $j$ blocks of size
at least two, there is a natural integral isomorphism
\begin{equation}\label{eq:blocks}
 (\Gamma_j/\Gamma_{j+1})_P
   \simeq \bigoplus_{\Pi}\Lie(\Pi)\otimes
                  \bigotimes_{B\in\Pi}A_B .
\end{equation}
The formula holds on an arbitrary finite support. At prime total
size the groups $(\Gamma_j)_P$ for $j\ge2$ and their successive
quotients are free over $\Z C$.
\end{lemma}

\begin{proof}
Fix the terminal letter $r$ in a right comb. Its first-letter
sums depend only on the penultimate letter $z$ and equal
$(-1)^{|B|-2}(e_z-e_r)$. Differences between combs with the
same $z$ are generated by interchanging adjacent prefix letters.
The difference at an interchange is an adjoint of a bracket of
two nonsingleton expressions by Jacobi. It lies in $F''$. The
opposite inclusion follows because each factor of such a bracket
has total coefficient zero. The displayed differences of basis
vectors form an integral basis of $A_B$.

Choose a section on each support of size at least two. Brackets
of the chosen lifts on disjoint supports generate $\G$ in
multilinear degrees by induction on support size. To check
independence use the exponential generating function
\[
 u(z)=\sum_{b\ge2}(b-1)\frac{z^b}{b!}=1+(z-1)e^z,\qquad
 \sum_{j\ge1}\frac{u(z)^j}{j}
       =-\log(1-u(z))=\sum_{b\ge2}\frac{z^b}{b}.
\]
The left side counts unordered partitions with a Lie comb on the
block names, and the right side gives the ranks $(b-1)!$ of the
multilinear components. The integral surjection therefore has
zero kernel. The lower central filtration counts at least $j$
blocks since Lie words of length $j$ are spanned by right combs.
A change of section contributes an extra block. This proves
naturality of \eqref{eq:blocks}. At prime size a translation-invariant
partition is a coset partition of a subgroup, hence trivial or
discrete. For $j\ge2$ all blocks used here are proper. Choose
their sections on orbit representatives and translate. Each
partition orbit gives a free module, as claimed.
\end{proof}

\subsection{Reopening a tree at a specified edge}

A legal rooted expression retains a representative as in
Section~\ref{sec:model}. Let $\mathcal R_i$ now denote the span of such
expressions retaining $i$ on a specified support.
If $U$ retains $i$ and $Z$ is a Lie expression in branches whose
representatives are all neighbours of $i$, then $[U,Z]$ is an
integer combination retaining $i$. Expand
$\ad_{[A,B]}=\ad_A\ad_B-\ad_B\ad_A$ until the branches can be
attached separately.

Suppose a tree has direction $\cyc(UV)$ and $U=[U_1,U_2]$ retains
the representative of $U_1$. The equalities
\[
 \cyc([U_1,U_2]V)=\cyc(U_1[U_2,V])=\cyc(U_2[V,U_1])
\]
move the opening into either branch. In the first expression on
the right the outside branches still have representatives adjacent
to that of $U_1$. In the second, expand the outside expression
retaining the representative of $U_1$ by the preceding adjoint
rule. Repeating along the unique path to an edge $ij$ permits that
edge as seed, in an integral combination, keeping the two
supports of its deletion separate. If $B$ is the side containing
$i$, then $\Phi(\one_B,v)$ is the corresponding sum of top
brackets by \eqref{eq:Phi}. Each has adjacent representatives $i,j$.

\subsection{Every cut constrains the same element}\label{sec:cuts}

Use $m$ circular sites and write $\ell$ for the integer edge budget
in this argument. Thus $m>5\ell$, and at a slope-one endpoint
$(m,\ell)=(p,q)$. The label sites $y_i$ may repeat. Complete
the graph by all pairs whose circular distance is at most $\ell$.
Write $i\sim j$ for two such distinct labels. For the cut after
$t$, put
\[
  W_-=[t-\ell+1,t],\qquad W_+=[t+1,t+\ell]
\]
in common integer coordinates around that cut. Let $E_t$ be
the integer span of the brackets
\[
 [U,V],\qquad U\in \mathcal R_i,\quad V\in \mathcal R_j,\quad
 y_i\in W_-,\quad y_j\in W_+,\quad i\sim j
\]
on disjoint supports using every label. For a graph relation $f$
choose representatives of its residue heights starting at $t+1$.
The resulting change of reference cancels on $\Sigma f=0$. On
each tree the potential modulo constants is the sum over edges
of a side indicator times the potential difference across that
edge. A nonzero difference is exactly $\pm1$ at a short edge
crossing this cut. Reopen at that edge. It follows for the same
moment $Y$ that
\begin{equation}\label{eq:allcuts}
                Y=X_H(f)\in\bigcap_{t\in\Z/m\Z} E_t .
\end{equation}
This uses representatives on both sides of the top bracket. The
representation by trees may vary with $t$.

\subsection{Traces with distinguished letters}

A \emph{trace} is a word up to interchanging consecutive letters
that are a short pair. All supports in this proof are multilinear.
Order each long pair by its occurrence in the word, then take
the transitive closure. This partially ordered set determines the
trace, since every linear extension can be reached by moving
successive minimal letters to the front. Restriction to a subword
is well defined, with the closure taken anew. These are the usual
partial commutation conventions \cite{CF,DK}. Write $\min\tau$
and $\max\tau$ for the minimal and maximal letters.

Mark a nonempty set of letters. Form a free Lie algebra on symbols
$ua$, where $a$ is a mark and $u$ a trace of unmarked letters,
possibly empty. An unmarked $x$ acts by prefixing $x$ on each
generator and extending as a derivation. The actions of short
unmarked pairs commute. The semidirect product with the Lie
algebra of these actions gives a homomorphism from $F$ by sending
a mark to the corresponding empty-prefix generator. For purposes
of finding $\min(ua)$ we also put the terminal $a$ into the
partial order. The recorded symbol keeps the mark at the end.

An unmarked legal subtree of size at least two contains two
sibling leaves forming a short pair, and its value is zero.
The remaining trees have strings of singleton adjoints attached
to the bracket on the marks. Each adjoint distributes to one
descendant mark. Its letter enters the corresponding prefix in
outside-to-inside order. After a common tree sign has been fixed,
each assignment has coefficient one. For every tuple of prefixes
the coefficient is a Lie element on the mark names. Distinct
tuples, including their supports, remain separate.

A retained representative occurs as a minimal letter of one
received word. For a marked representative all earlier letters
of its word are neighbours. For an unmarked representative choose
the recipient at its own adjoint. All later adjoints on the path
that prefix that word use neighbours of the retained letter.
At a top join both representatives satisfy this observation,
even when they are assigned to the same word.

We also need a property of a single-mark chain. For a legal
$\ad_{x_1}\cdots\ad_{x_d}a$, the incomparability graph of the
word $x_1\cdots x_da$ is connected. On prefixing a letter the
previous representative is minimal, and the new letter is
incomparable with it. This proves the assertion by induction.
Consequently, at a split into a nonempty prefix and suffix,
some maximal letter of the prefix is adjacent to some minimal
letter of the suffix. Otherwise all such pairs would be ordered
across the split, forcing every prefix letter below every suffix
letter. This would disconnect the graph.

\subsection{The integral contribution of short pairs}\label{sec:ideal}

Let $I$ be the Lie ideal generated by the short brackets.
For a full trace $\tau$ on $B$ put $M_\tau=\max\tau$. Then
\begin{equation}\label{eq:ideal}
 (I/[I,I])_B\simeq\bigoplus_{\tau} A_{M_\tau},\qquad
 (\gamma_j I/\gamma_{j+1}I)_P\simeq
 \bigoplus_{\Pi,\,(\tau_B)_{B\in\Pi}}
     \Lie(\Pi)\otimes\bigotimes_{B\in\Pi} A_{M_{\tau_B}} .
\end{equation}
Only blocks of size at least two need be used.

Indeed, $I$ is additively generated by $\ad_w[a,b]$, with a
string $w$ of single letters and a short final pair. This span
is closed under each letter adjoint. Modulo $[I,I]$ adjacent
short letters in $w$ may be exchanged, by Jacobi. In the trace
$wab$ the two final letters are maximal. Any two maximal letters
can be placed last. Placing three last gives the triangle relation
by Jacobi, so it suffices to take pairs incident to one fixed
maximal letter per trace. A single mark kills this expression
unless placed on one of the two endpoints. The two endpoint
coefficients are $-1,1$, in that order for $[a,b]$. The prefix
together with the marked last letter recovers the trace. This
test kills $[I,I]$ and separates the chosen differences with
unit coefficients.

For arbitrary $j$, bracketing lifts from the first isomorphism
gives a surjection from the indicated tensor sum onto
$(\gamma_j I/\gamma_{j+1}I)_P$. In the test with $j$ marks each $I$-factor needs
a mark. Thus $\gamma_{j+1}I$ is killed, and among $j$ factors
each must receive exactly one. The complete trace and support
of each factor are recovered, and the outer right-comb
coordinates separate $\Lie(\Pi)$. This gives an integral inverse
on the image and proves \eqref{eq:ideal}.

Forgetting partial order in a block turns its one-mark test
into the sum of coefficients ending with that mark. Reversal of
a Lie word of length $b$ contributes $(-1)^{b-1}$. The first-letter
vector therefore differs by precisely that sign. In particular
each block difference obtained from \eqref{eq:ideal} maps to a
difference supported on an actual short pair, up to sign.

\section{Cancellation with three marks}\label{sec:trace}

\begin{prop}\label{prop:cuts}
On a circle of $m>5\ell$ sites, for any number of labels and
with repeated sites allowed,
\[
 \bigcap_t E_t\ \subseteq\
 \big(\gamma_{\max(4,\lceil m/(2\ell)\rceil)}I\big)_P .
\]
Here the subscript denotes full support also for an auxiliary
label set.
\end{prop}

\subsection{Coverage and the exceptional case}

Fix $Y\in\bigcap_t E_t$. For a trace tuple with nonzero coefficient
let each marked word contribute the sites of its minimal letters.
These form a short clique. A clique fits in an arc of length at
most $\ell$. Indeed place one of its points at zero and choose
representatives in $[-\ell,\ell]$. If their span exceeded $\ell$,
the reverse distance between the extremes would also exceed $\ell$.
A clique covers a cut $t$ if it meets $[t-\ell+1,t]$. It covers
at most $2\ell$ consecutive cuts. Because the same coefficient
must be obtained at every cut, the observation on representatives
implies that these cliques together cover all cuts. Equivalently
the gaps between successive minimal sites are at most $\ell$.
Thus for $j$ marks,
\begin{equation}\label{eq:cover}
                            2j\ell\ge m .
\end{equation}

Only the case of three marks with $5\ell<m\le6\ell$ needs more
than this estimate. Suppose that a triple has nonzero coefficient.
Fix a mark $c$. Among nonzero triples take one whose word at $c$
has maximal length. Name the other marks $a,b$ so that the minimal
cliques occur in positive order $A,B,C$. Write the three target
words, terminal marks included, as $\tau_a,\tau_b,\tau_c$.
A letter of class $A,B,C$ means any letter of that target word.
Its site need not lie in the arc of the minimal clique.

Take the smallest closed arcs of the three cliques. Two cannot
meet, since their union would cover at most $3\ell$ cuts, leaving
more than $2\ell$ to the third. Denote their endpoints in order by
$a_1,a_2,b_1,b_2,c_1,c_2$. Each of the three lengths and the
three intervening gaps is at most $\ell$. Since their sum exceeds
$5\ell$, any $j$ of the six numbers sum to more than $(j-1)\ell$.

\begin{center}
\begin{tikzpicture}[x=1.93cm,y=.75cm,font=\small]
\foreach \i/\lab in {0/A,2/B,4/C}{
 \draw[accent,line width=3.3pt] (\i,0)--(\i+1,0);
 \draw[muted,densely dashed,line width=.75pt] (\i+1,0)--(\i+2,0);
 \node[above,text=accent] at (\i+.5,.10) {$\lab$};
}
\foreach \i/\lab in {0/a_1,1/a_2,2/b_1,3/b_2,4/c_1,5/c_2,6/{a_1+m}}{
 \fill[ink] (\i,0) circle(1.6pt);
 \node[below] at (\i,-.07) {$\lab$};
}
\end{tikzpicture}
\cpt{The three minimal arcs and their gaps, drawn in cyclic order.
Only the bound of $\ell$ on each of the six lengths is used.}
\end{center}

Choose the cut $t=c_1-2\ell-1$ and translate it to zero. Subtract
successive lengths from $c_1=2\ell+1$ in the preceding inequalities.
This gives
\begin{equation}\label{eq:locations}
\begin{array}{c|cc}
  &\text{first end}&\text{last end}\\ \hline
 A&[1-2\ell,-\ell]&[1-\ell,0]\\
 B&[1,\ell]&[\ell+1,2\ell]\\
 C&2\ell+1&[2\ell+1,m-2\ell].
\end{array}
\end{equation}
Use $W_-=[1-\ell,0]$, $W_+=[1,\ell]$, $W=W_-\cup W_+$.
Write $\mathcal N$ for closed short neighbourhoods of sites and put
\[
 B_*=\{x\in\min\tau_b:x\text{ is adjacent to a letter of }\min\tau_c\},
 \qquad N_-=\mathcal N(W_-)=[1-2\ell,\ell].
\]
In site notation $B_*\subseteq[\ell+1,2\ell]$. The set
$\min\tau_c$ has no neighbour in $W$, and $B_*$ has no
neighbour in $W_-$. The endpoint bounds also give
\begin{equation}\label{eq:neighbours}
 N_-\cap\mathcal N(B_*)\subseteq W_+,\qquad
 N_-\cap\mathcal N(\min\tau_c)\subseteq[1-2\ell,-\ell].
\end{equation}

\subsection{A signed sum of coefficients}

Let $J_*$ consist of the unmarked letters of class $A$ in $W_-$
and those of class $B$ outside $B_*$. For a temporary tuple
$(A',B',C')$ require a trace $v$ satisfying
\begin{equation}\label{eq:prefix}
 \begin{gathered}
 C'=v\tau_c,\qquad \supp v\subseteq J_*,\\
 \operatorname{rev}(v_A)A'=\tau_a,\qquad
 \operatorname{rev}(v_B)B'=\tau_b .
 \end{gathered}
\end{equation}
The subscripts restrict to the indicated classes. Reversal is on
unmarked letters alone. The test uses equality of traces with a
fixed terminal mark. Each letter is distinct, so deleting the
letters of $\tau_c$ from $C'$ determines $v$ uniquely. Sum the Lie
coefficients of all these tuples with weight $(-1)^{|v|}$ and
call the result $\Theta(Y)$. Every tuple with $v$ nonempty has
a longer third word and hence total coefficient zero by our
choice. Thus $\Theta(Y)$ equals the target coefficient. We keep
all these temporary contributions when evaluating a single tree.

In an assignment satisfying \eqref{eq:prefix}, letters of class
$C$ must go to $c$. Letters of the other two classes go to their
own mark or, if in $J_*$ and with $c$ below them, may transfer to
$c$. Each transfer changes the sign in $\Theta$.

After moving singleton adjoints to the left and pulling the
resulting common sign outside, the three possible forms are
\begin{equation}\label{eq:threeforms}
 \begin{array}{ll}
 \mathrm{I}&\ad_T[A_0,\ad_U[B_0,C_0]],\\
 \mathrm{II}&\ad_T[B_0,\ad_U[A_0,C_0]],\\
 \mathrm{III}&\ad_T[C_0,\ad_U[A_0,B_0]] .
 \end{array}
\end{equation}
Here $A_0,B_0,C_0$ are the single-mark chains. $T,U$ are strings
read from outside in, and $\ad_T$ denotes successive letter
adjoints. We show that forms I and III contribute zero.

For form I read the string $TU$. For form III read only $T$.
Select its earliest letter satisfying all the following
conditions.
\begin{enumerate}[label=(\roman*)]
\item It lies in $J_*$ and has both its own mark and $c$ below it.
\item No earlier letter in the string has class $C$.
\item It is adjacent to all earlier letters of its own class in
the string.
\end{enumerate}
The choice depends only on the tree and the target. If a letter
is selected, toggle its assignment between its own mark and $c$.
In the third word it enters the transfer prefix, since there is
no earlier class $C$. Any later transfers can still pass the
necessary class $C$ letters after the insertion. Deletion is the
reverse subword operation. In its reconstructed home word, later
transfers of the same class are before it under either choice
and later untransferred letters are after it. The only letters it
passes are earlier ones of its own class, all adjacent to it.
The two home traces are unchanged. The Lie bracket on the marks
is unchanged too, whereas $(-1)^{|v|}$ reverses sign. This is an
involution without fixed points.

\subsection{Exclusion of unpaired assignments}

It remains to consider a tree admitting \eqref{eq:prefix} but
without a selectable letter. Its first class $C$ letter in the
read string, if present, is in $\min\tau_c$. A first class $B$
letter before any $C$ must lie in $B_*$, since otherwise it
would be selectable. A first class $A$ letter of $T$ before any
$C$ cannot lie in $W_-$.

\prosehead{Transfers to the third branch.}
In the actual word received by $c$ let $z$ be the first class $C$
letter, possibly the terminal mark. It is in $\min\tau_c$. If any
transfer occurs after it, the last such letter $y$ must pass $z$
to form the required prefix. Reversal makes $y$ minimal in its
home word. A class $A$ transfer lies in $W_-$ and cannot be
adjacent to $z$. A class $B$ transfer adjacent to $z$ would be
in $B_*$, also impossible.

There is no transfer inside $C_0$ either. If $z$ is earlier this
already follows. Otherwise any transfers in $C_0$ form an initial
segment of its chain. If this segment is nonempty, connectivity
of the incomparability graph gives a maximal letter of the segment
adjacent to a minimal letter of the suffix. The latter is in
$\min\tau_c$. The former can pass all later letters of its class
in the segment, and after reversal becomes minimal in its home
word, giving the same contradiction. Consequently $C_0$ contains
only class $C$. When no earlier class $C$ has acted its
representative is in $\min\tau_c$.

\prosehead{The outer string.}
If $T$ is nonempty, its first letter $x$ and the representative
$y$ of the rest are adjacent across the cut. The first-letter
restrictions and \eqref{eq:locations} exclude classes $C$ and $B$
for $x$. A class $A$ letter in $W_-$ would be selectable. Thus
$x$ is of class $A$ in $W_+$ and $y\in W_-$. If $y$ comes from
$T$ it was retained through all preceding letters and is adjacent
to them. Up to and including $y$ there can be no first $C$ or $B$,
since $\min\tau_c$ and $B_*$ avoid $W_-$ and its neighbours.
Then $y$ itself is a selectable class $A$ letter. It follows that
$y$ comes from below $T$. All of $T$ is adjacent to it, and the
same argument shows that $T$ consists entirely of class $A$.

For form III, $U$ cannot act on $c$. The representative of $C_0$
is in $\min\tau_c$. If $T$ is empty it must lie at the cut.
Otherwise it must equal or be adjacent to $y\in W_-$. Both
possibilities are excluded. This removes form III.

\prosehead{The inner string in form I.}
The representative of $\ad_U[B_0,C_0]$ lies in $N_-$. If $T$ is
empty this follows from the cut, and otherwise by its equality
or adjacency to $y$. Strip off the longest initial class $A$
segment of $U$. These letters must all transfer to $c$ and hence
lie in $W_-$. The remaining representative $r$ still lies in
$N_-$, by adjacency to the innermost stripped letter if there
was one.

If the string is exhausted, the two bottom representatives are
adjacent and minimal in their respective full target words. They
lie in $B_*$ and $\min\tau_c$, neither of which meets $N_-$.
Otherwise the first remaining letter $z$ lies in $B_*$ or
$\min\tau_c$. In particular $r\ne z$ and $r$ must have been
retained past $z$.

If $z\in B_*$, \eqref{eq:neighbours} puts $r\in W_+$. No first
$C$ can occur before $r$ is retained, because it would have to
be adjacent to $W_+$. If $r$ comes from the string it cannot be
the first $C$ or a transferring $A$. As a $B$ outside $B_*$
it is adjacent to every earlier $B$ and is selectable. If it
comes from the bottom join it must equal or be adjacent to the
representative of $C_0$ in $\min\tau_c$. This is impossible.

If $z\in\min\tau_c$, \eqref{eq:neighbours} puts
$r\in[1-2\ell,-\ell]$. No transfers follow $z$, and no $B$ or
$C$ precedes it in the strings. The remainder has only classes
$B,C$. Whether $r$ comes from the string or the bottom join,
it is minimal in its home word, having been retained past
all earlier letters of that class. Neither $\min\tau_b$ nor
$\min\tau_c$ meets this interval. This removes form I.

\subsection{Reflection and the integral conclusion}

Only a multiple of $[b,[a,c]]$ can remain in $\Theta(Y)$.
Reverse the circle orientation, keep the same longest third word
and choose the cut anew. All cuts are available, and the short
pairs are unchanged. Interchanging $a,b$ in the argument puts
the very same target coefficient in the span of $[a,[b,c]]$.
The two terminal-$c$ right combs are integrally independent.
This contradicts the chosen nonzero coefficient.

Each generator of $E_t$ belongs to $I$, since it has a sibling
pair of short leaves. Starting there, apply the $j$-mark
coordinates of \eqref{eq:ideal} successively. For
$j<\lceil m/(2\ell)\rceil$ coverage is impossible. For $j=3$
the argument above applies whenever coverage alone did not
suffice. This proves Proposition~\ref{prop:cuts}. By
\eqref{eq:allcuts} and $I\subseteq\G$ we have proved the upper
inclusion of Theorem~\ref{thm:A}, before taking any coinvariants.
The maximal letters in \eqref{eq:ideal} provide the short
differences used below. The minimal letters were used for coverage.

\section{Six layers and the four-block image}\label{sec:sandwich}

\subsection{Two bridges between the same branches}

Assume $5<s=m/L\le6$. Place six layers at heights
$y_t=\lfloor mt/6\rfloor$, $0\le t\le5$. Consecutive differences
and the wrap from $y_5$ to $m$ are at most
$\lceil m/6\rceil\le L$. Each factor from $\G$ has at least two
leaves. Put its leaves in two consecutive layers, with both layers
occupied. Their union is a clique, so in any bracket we may retain
a chosen leaf by following the path from it to the root. Let
$\mathcal R(t)$ be the span of expressions retaining a representative
on layer $t$. A bracket between adjacent layers can retain either
representative.

For five factors use the assignment in Figure~\ref{fig:bridges} and set
\[
                   U=[A,[B,[C_*,Y]]],\qquad V=E .
\]
To retain layer zero, start with layer one of $Y$, attach layer
two of $C_*$ and $B$ successively and then retain layer zero of
$A$. To retain layer three, distribute $\ad_A$ as a derivation
over $B,C_*,Y$. Each affected factor can retain layer two, since
$A$ has a representative on layer one. At least one of $B,C_*$
is unaffected. Start at its layer three and, along the path from
there to the top, attach each sibling with a representative on
layer two. This gives $U\in\mathcal R(0)\cap\mathcal R(3)$ over
the integers. The second construction may require a sum of trees.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=2.1cm,y=.63cm,font=\small]
\foreach \i in {0,...,5}{
 \draw[pale,line width=.6pt] (\i,-.3)--(\i,4.8);
 \node[above,text=ink] at (\i,4.87) {$\i$};}
\foreach \i/\j/\y/\lab in {0/1/4/A,1/2/3/Y,2/3/2/B,2/3/1/{C_*},4/5/1/E}{
 \draw[accent,line width=2.3pt] (\i,\y)--(\j,\y);
 \fill[accent] (\i,\y) circle(1.65pt);
 \fill[accent] (\j,\y) circle(1.65pt);
 \node[above,fill=white,inner sep=1.2pt] at ({(\i+\j)/2},\y+.08) {$\lab$};}
\draw[ink,line width=.85pt,dashed] (3,1)--(4,1);
\node[below,text=ink] at (3.5,.88) {first bridge};
\draw[ink,line width=.85pt,dashed] (0,4)--(-.32,4)--(-.32,-.86)--(5.32,-.86)--(5.32,1)--(5,1);
\node[fill=white,text=ink,inner sep=2pt] at (2.5,-.86) {second bridge after lowering $E$ by $m$};
\end{tikzpicture}
\caption{The five factors occupy the pairs $01,12,23,23,45$.
The first lift joins layers three and four. The second joins
layer zero to the translated layer five.}\label{fig:bridges}
\end{figure}

For four factors put $U=[A,B]$, $V=[C_*,E]$, with
$A,B,C_*,E$ occupying $01,12,34,45$ respectively.
Now $U$ can retain layer zero or two and $V$ layer three or five.

In each construction let $\la$ be the indicated lift and let
$\mu=\la-m\one_{\supp V}$. At $\la$ use the middle bridge.
At $\mu$ use the wrap from zero to the translated layer five.
Both give the same cyclic vector $v=\cyc(UV)$. All edges used
satisfy the gain constraints together. For a nonzero vector the
two distinct connected potentials imply that their union is
unbalanced. Equation~\eqref{eq:Phi} gives
\[
 b_\mu(v)-b_\la(v)\in\ker O_m,\qquad
 X_H(f)=\Phi(-\one_{\supp V},v)=[U,V].
\]
Moving $E$ to the outside left up to sign gives all right combs on
five factors in $\G$, hence the full component of $\Gamma_5$.
The four-factor brackets span $\G''_P$. This proves the lower
inclusion in \eqref{eq:sand} over $\Z$.

\subsection{Norms in the actual image}

In \eqref{eq:blocks} take exactly four blocks and divide the
outer Lie factor by its second derived part. By the same
first-letter calculation as in Lemma~\ref{lem:blocks},
\begin{equation}\label{eq:Q}
 Q=(\Gamma_4)_P/L_6
 \simeq
 \bigoplus_{\substack{|\Pi|=4\\ |B|\ge2\ (B\in\Pi)}}
            A_\Pi\otimes\bigotimes_{B\in\Pi}A_B .
\end{equation}
All terms with at least five blocks lie in $L_6$, and the
four-block part of $L_6$ takes exactly the outer second derived
part. Transporting sections along proper support orbits makes
both $L_6$ and $Q$ free over $\Z C$.

Let $P_4:(\Gamma_4)_P\to Q$ be this projection, and set
$\mk=P_4 M(s)$. Given invariant $x\in M(s)$ with
$P_4x=N\bar y$ for some $\bar y\in\mk$, lift $\bar y$ to
$y\in M(s)$. Then $x-Ny$ lies in $L_6^C=NL_6$ and can be
corrected inside $M(s)$. The converse follows by projection.
Moreover, for an invariant $\bar x\in\mk$ the difference of any
lift lies in $\ker(N|L_6)=\Delta L_6$, so an invariant lift
exists. This proves Theorem~\ref{thm:A} and, more precisely,
\begin{equation}\label{eq:tateQ}
              \tate^0(C,M(s))\simeq\tate^0(C,\mk).
\end{equation}
The equality $NQ=Q^C$ holds for the ambient lattice and
does not settle \eqref{eq:tateQ}.

For computation, mark one letter in each specified block and let
all unmarked letters commute in the prefix calculation. Retain only
the tuples in which each marked letter receives precisely the other
letters in its block. Take the first-letter sums on the four mark
names and multiply by $\prod_B(-1)^{|B|-1}$. This gives the
corresponding coordinates of $P_4$. More than four factors force
an unmarked bracket to vanish. At four factors the prefix supports
separate the partition, and reversal accounts for the sign.
The same operations give linear rows on arbitrary Lie inputs,
but the augmentation identities in \eqref{eq:Q} are only asserted
on the indicated domain. Apply them to the total relation.

For later use put $b=P_4 X_1(r)$ for $r\in R_1^C$. By
\eqref{eq:ideal} each summand of $b$ may be expanded in four
differences on genuine short pairs, with an outer vector in
$A_\Pi$. Take the full tensor at one partition of each free
partition orbit. The resulting $b_0\in Q$ satisfies $Nb_0=b$.
One can keep these differences unmerged. In general $b_0$ is
only an ambient preimage. Our tests will retain this distinction.

\section{Two integral tests for each pair of characters}\label{sec:test}

Put $\Oc=\Z_{(p)}$, $\mathcal S=\sym_P$, $E=\Oc^P$,
$\uu=\sum_i e_i$ and $h=(p-1)/2$ for the rest of the algebraic
tests. All lattices in these tests are extended to $\Oc$. Since
the obstruction groups are killed by $p$, localization leaves
their elements and zero tests unchanged. It is important to keep
the $p$-part of every index.

\subsection{The exterior columns}

Write $Q_j^\wedge=\bigwedge^j E$ and orient subsets by the
standard order $0,\ldots,p-1$. Define
\[
 \begin{aligned}
 d e_I&=\sum_{\nu=1}^{j}(-1)^{\nu-1}e_{I\setminus\{i_\nu\}},
 &\delta z&=\uu\wedge z,\\
 *e_I&=\sgn(I,I^c)e_{I^c},
 &d\delta+\delta d&=p\,\mathrm{id}.
 \end{aligned}
\]
Thus $d$ is contraction by the all-ones functional, $d^2=\delta^2=0$
and $*_{j-1}d=(-1)^{j-1}\delta *_j$. For an $\mathcal S$-lattice
$B$ write
\[
 K_j(B)=(B\otimes Q_j^\wedge)_{\mathcal S},\qquad
 \langle b,z\rangle_j=[b\otimes z].
\]
For $1\le j\le p-1$, restriction to the stabilizer of a fixed
$j$-subset followed by signed coinvariants computes this functor.
The stabilizer order $j!(p-j)!$ is a unit in $\Oc$. The functor
is exact and carries inclusions of lattices to inclusions without
changing their images by saturation.

In the case $B=M(s)$ this has a concrete word formula. For a
linear word $w$ let $P_w e_i=e_{\mathrm{pos}_w(i)}$, starting
at position zero. Transporting to the standard word in the
regular representation identifies the column with
\begin{equation}\label{eq:Xi}
             \Xi_z(Y)=\sum_w [w]Y\,(\bigwedge^j P_w)z.
\end{equation}
Indeed the full permutation word lattice is regular and the
functor is exact on the inclusion into that lattice. The sign in
\eqref{eq:Xi} records the order of the marked letters. When
$5<s\le6$ we can instead take $B=\mk$ by \eqref{eq:tateQ}.
We suppress $B$ on $K_j$ when the choice is specified.

Set
\begin{equation}\label{eq:z}
 \omega=\sum_{i\in P}e_i\wedge e_{i+1},\qquad
 z_{2a}=e_0\wedge e_1\wedge\omega^{a-1},\qquad
 z_{2a+1}=e_0\wedge\omega^a .
\end{equation}
Powers in this section are exterior powers under multiplication.
For even $k=2a$, $4\le k\le p-3$, and $b\in B^C$, use
\begin{equation}\label{eq:tests}
\begin{aligned}
 D^-_k(b)&=[\langle b,z_k\rangle_k]\in
                \mathcal B^-_k=\frac{\ker(d|K_k)}{dK_{k+1}},\\
 D^+_{k+1}(b)&=[\langle b,*z_{p-1-k}\rangle_{k+1}]\in
                \mathcal B^+_{k+1}
                   =\frac{\ker(\delta|K_{k+1})}{\delta K_k}.
\end{aligned}
\end{equation}
We call these the ordinary and signed tests. They are boundary
tests in the displayed lattices.

\begin{prop}\label{prop:tests}
For $B=M(s)$ the tests \eqref{eq:tests} together identify
$\tate^0(C,B)$ with the direct sum of the displayed groups.
The two projections in the $k$-pair select the characters $t^{-a}$
and $t^a$, respectively. The same statement holds with $B=\mk$
in the range of \eqref{eq:sand}. On a single slope one must take
the joint image of its tests. On all slopes the correction is
the direct sum of the individual projected slope-one images.
\end{prop}

\begin{proof}
We give the comparison to fix the signs and normalization.
The augmented exterior complex with differential $d$ is
contracted by $e_0\wedge{}$. Each intermediate term is a
projective $\Oc\mathcal S$-module induced from the sign on the
first factor of $\sym_j\times\sym_{p-j}$. Its top term is the
sign module $\varepsilon$. Splice on another copy twisted by
$\varepsilon$ and repeat. The first splice uses
$d_1\otimes\varepsilon$ followed by $d_p$, giving
\[
 \cdots\longrightarrow Q_1^\wedge\otimes\varepsilon
  \longrightarrow Q_{p-1}^\wedge
  \xrightarrow{d}\cdots\xrightarrow{d} Q_1^\wedge
  \longrightarrow\Oc\longrightarrow0 .
\]
In the first stretch $Q_j^\wedge$ is in degree $j-1$. The
resolution restricts to $C$. Tensor diagonally with $B$ and
take coinvariants. With a sign twist on the coefficients the
complement $*$ turns the first stretch into the $\delta$ complex,
up to the degree signs. At the splice the image is the same as
that through $Q_p^\wedge$ by right exactness.

On $C$ the usual free resolution has successive maps
$\Delta,N,\Delta,N,\ldots$ starting at degree one. In positive
odd degrees its homology is $B^C/NB$ with either coefficient
choice, since $\sigma$ is even. Send the cyclic generator in degree
$j-1$ to $z_j$. Directly,
\[
 dz_1=1,\qquad dz_{2a}=\Delta z_{2a-1},\qquad
 dz_{2a+1}=Nz_{2a},\qquad z_p=h!\,e_0\wedge\cdots\wedge e_{p-1}.
\]
Here $d\omega=0$, and the path left after deleting zero has
a unique perfect pairing by adjacent edges. Use $e_0\otimes z_p$
at the splice. This comparison lifts the identity and induces
an isomorphism in homology by the comparison theorem for
projective resolutions. Projection from $C$ to $\mathcal S$
now sends the class of $b$ to the tensor represented by
$b\otimes z_{2a}$. The twisted version uses its oriented
complement.

For completeness let $j_*$ denote projection and $t_*$ the
transfer, the sum over representatives of $C\backslash\mathcal S$.
The composite $j_*t_*$ is multiplication by $(p-1)!$, a unit.
In $t_*j_*$, double cosets outside the normalizer have trivial
intersection $C\cap g^{-1}Cg$. Their contributions factor through
positive homology of the trivial subgroup and vanish. The
remaining representatives are $g_t:i\mapsto ti$, since an
element normalizing $C$ is affine on $P$. These are the
standard transfer identities \cite{Brown}.

The action also changes the resolution. For $1\le t<p$ put
$D_t=1+\sigma+\cdots+\sigma^{t-1}$. In degrees $2a,2a-1$
a semilinear lift of $\sigma\mapsto\sigma^t$ has multipliers
$t^a,t^{a-1}D_t$ respectively. This follows from
$\Delta D_t=\sigma^t-1$ and $ND_t=tN$. On invariant coefficients
in degree $2a-1$ the action is $t^a g_t$. For a sign twist it
acquires the extra factor $t^h$ in $\Fp$, as follows by applying
$g_t$ to the Vandermonde product. The sum over $t\in\Fp^\times$
therefore selects precisely the exponents $-a$ and $-a-h$,
with multiplier $p-1$ on the selected eigenspace. The transfer
is injective and projection is onto. As $1\le a\le h$ these
lists account for all characters, each once.

For $B=M(s)$ there is no rational trivial or sign quotient.
The total coefficient sum of a bracket vanishes. The alternating
sum on a right comb of length at least three vanishes by
interchanging the innermost pair as a block with the next
letter, a move of even sign with opposite coefficients.
Semisimplicity over $\Q$ passes these facts to $B$.
Rational exactness at the top thus makes $d$ injective on
$K_{p-1}$ and, after twisting, $\delta$ injective on $K_1$.
These intermediate lattices are torsion free, so the top two
tests vanish integrally as well. This excludes exponents $0,h$.

Pair ordinary degree $k=2a$ with twisted exterior degree
$p-1-k$. The latter goes to $k+1$ after complementation and has
exponent $a$ modulo $p-1$. Since $M(s)\subseteq(\Gamma_4)_P$,
two marks leave a nonsingleton factor unmarked and $K_2=0$
by the total coefficient sum. On $\ker(\delta|K_3)$ we have
$p=\delta d$ and $dK_3=0$, so this kernel is zero. This removes
the pair of exponents $\pm1$. Naturality and \eqref{eq:tateQ}
give the same identifications on the actual image $\mk$.

Finally, a single slope need not be closed under multiplication
of the labels. All of its translates together span a stable
subspace. The character idempotents are linear combinations of
these translations by multipliers, since $p-1$ is a unit.
This proves the assertion on images.
\end{proof}

\subsection{The common index bound}

Put $Z_k=\ker(d|K_k)$ and $V_{k+1}=\ker(\delta|K_{k+1})$.
The two maps $d:V_{k+1}\to Z_k$ and
$\delta:Z_k\to V_{k+1}$ compose in both directions to $p$.
They have equal rank, and their Smith factors are complementary
$1$'s and $p$'s. Indeed in a diagonal basis for one, the other
is $p$ times its inverse. Allowing the full boundary domains in
\eqref{eq:tests} can only decrease the dimensions, so
\begin{equation}\label{eq:pairbound}
          \dim\mathcal B^-_k+\dim\mathcal B^+_{k+1}
                      \le \rk_\Oc Z_k .
\end{equation}
All dimensions of the obstruction spaces are over $\Fp$.

There is also an exact description of the signed test in even
degree. The map induced by $d$ gives
\begin{equation}\label{eq:signed}
 \mathcal B^+_{k+1}\xrightarrow{\ \sim\ }
 \frac{\{z\in Z_k:\delta z\in pK_{k+1}\}}{d\delta K_k}.
\end{equation}
Its inverse sends $z$ to $\delta z/p$. Both statements follow
by composing the maps on the two kernels and checking that
$d\delta y$ goes to $\delta y$. Since $pZ_k\subseteq d\delta K_k$,
zero can be tested in $K_k/pK_k$ using the image of $d\delta$.
Indeed $pK_k\cap Z_k=pZ_k$ by torsion freeness of $K_{k-1}$.
Testing in a larger lattice modulo $p$ requires an additional
primitivity or divisibility argument.

\section{The four-block column lattices}\label{sec:rows}

In Sections~\ref{sec:rows} and~\ref{sec:finite}, assume $5<s\le6$ and
$p\ge11$. Write $K_j=K_j(\mk)$ and $U_j=K_j(Q)$. Thus
$K_j\subseteq U_j$ is the span of all columns arising from actual
graph moments. We first work over $\Oc$.

\subsection{One or two marks per block}

Order the four blocks temporarily. Put $n_i=|B_i|$,
$A_4=A_{\{1,2,3,4\}}$ and $V=A_4\otimes\sgn$ for the block
permutation action. For $a\in A_{B_i}$ the local readings are
\begin{equation}\label{eq:local}
 \begin{array}{c|ccc}
    \text{oriented marks}&e_h&e_h\wedge e_l&\text{other degrees}\\ \hline
    \text{reading}&a_h&a_l-a_h&0 .
 \end{array}
\end{equation}
To see this, fix the marked subset and take the coinvariants of
its stabilizer with the sign on the marked letters. With no marks
the augmentation summand has zero average. With at least three
marks a transposition away from any specified coordinate kills
that coordinate after signed averaging. With one mark the specified
coordinate remains, and with two only the difference remains.
The factor two for a two-letter block is a unit. All these operations
are valid over $\Oc$ since $n_i<p$.

Gather the marked letters into block order, multiplying by the
permutation sign and preserving order inside a block. Record a
second mark in block $i$ by $\epsilon_i$ in an exterior algebra
on four basis elements and insert the additional sign
\begin{equation}\label{eq:blocksign}
           (-1)^{\sum_{i\ \mathrm{with\ two\ marks}}(i-1)} .
\end{equation}
If the two neighbouring blocks have $1+a$ and $1+b$ marks,
exchanging them has gathering sign $(-1)^{(1+a)(1+b)}$ and
changes \eqref{eq:blocksign} by $(-1)^{a+b}$. Their product
is $-(-1)^{ab}$. This accounts for the sign twist in $V$.
Record the lengths by the monomial $\prod_i T_i^{n_i-2}$.
Averaging over the $24$ block permutations identifies coinvariants
with invariants and gives
\begin{equation}\label{eq:rowmodule}
 \begin{split}
 U_j&\simeq
 \left(V\otimes\Oc[T_1,T_2,T_3,T_4]_{p-8}
        \otimes\bigwedge^{j-4}\Oc^4\right)^{\sym_4},\\
 d&=\sum_i\iota_i,\qquad
 \delta=\sum_i\epsilon_i\wedge(2+T_i\partial_{T_i}).
 \end{split}
\end{equation}
Here $\iota_i$ contracts against the $i$th coordinate functional.
Inside a double-marked block deletion gives $a_l-a_h$. In a
single-marked block insertion gives
$\sum_l(a_h-a_l)=n_i a_h$. Insertion in an unmarked block gives
the augmentation sum zero. The sign \eqref{eq:blocksign} removes
the first mark of each preceding block from the exterior signs.

Only degrees $4$ through $8$ occur. Deletion in degree $8$ is
injective because it is contraction on the top exterior degree
of four slots by a nonzero functional. Degree $9$ vanishes. Thus
only $k=4,6$ occur in \eqref{eq:tests}. The four possible
characters are $t^{-2},t^2,t^{-3},t^3$.

\subsection{Counting the two kernel ranks}

In \eqref{eq:pairbound} enlarge only the kernels used for the
upper bound to those in $U_k$. At a fixed ordered length vector
their sum for $k=4,6$ has coefficient representation
\[
      (A_4\otimes\sgn)\otimes
                     \left(\Oc\oplus\bigwedge^2 A_4\right).
\]
Indeed the kernel of contraction in exterior degree two is
$\bigwedge^2 A_4$. The identity has trace $12$. A transposition
has eigenvalues $1,1,-1$ on $A_4$, giving trace zero on the
second factor. A three-cycle gives trace zero on the first.
Neither a double transposition nor a four-cycle fixes an ordered
length vector of odd total. There are $\binom{p-5}{3}$ ordered
vectors $n_i\ge2$ of sum $p$. Averaging over $\sym_4$ gives
\begin{equation}\label{eq:globalbound}
                        e\le\frac12\binom{p-5}{3}.
\end{equation}
The number of rows in the tests is separate from the cost of
constructing their lattices from all graphs.

\section{A right-hand interval with only the cubic character}\label{sec:finite}

\subsection{Adding letters at the same height}

We use auxiliary supports of arbitrary size $n$. No geometry
or periodic quotient is asserted at these auxiliary sizes.
Let $M_n(s)$ be defined by \eqref{eq:M} with $n$ labels and
\eqref{eq:gains}. The upper inclusion from Proposition~\ref{prop:cuts}
holds without a primality assumption.

Replace one label by a Lie monomial on several new labels at the
same site, with the same potential in each lift. They form a
clique and inherit the old neighbours. Each tree can first use a
copy of the old representative and then expand inside this clique.
Relations remain relations. For the substituted direction $v'$
and potentials $k'$ one has
\[
       \Phi(k',v')=\Phi(k,v)\big|_{\text{same substitution}}.
\]
Indeed a cut internal to the substituted word sees two equal
potentials, and every other cut sees the old difference. This
also proves compatibility when coincident lifts are combined.

The substitution preserves the lower central filtration and
$\G''$. In a fixed block, replacing letter $h$ by a nonsingleton
Lie monomial changes its first-letter vector $a$ to $a_h$ times
the first-letter vector of that monomial. Contributions beginning
elsewhere contain its total coefficient sum, zero. Use a left
comb of length $r+1\ge2$ with initial pair $u,v$. Its first-letter
vector is $e_u-e_v$ and the length increases by $r$. The outer
bracket on block names is unchanged.

\subsection{An action on the actual columns}

For this argument use $D_0=\Z[1/24]$. Take the direct sum over
$n$ of the column images of $P_4 M_n(s)$ under
\eqref{eq:local}--\eqref{eq:blocksign}, with the block average.
Denote this sum by $\cB(s)$. In every size it is defined as an
image by those explicit formulas. We need no identification
with coinvariants at arbitrary size over $D_0$.
Its ambient module is
\[
 \cU=\left(V\otimes D_0[T_1,T_2,T_3,T_4]
                      \otimes\bigwedge^\bullet D_0^4\right)^{\sym_4}
\]
with coefficients now over $D_0$. The polynomial degree is $n-8$.
The actions of $d,\delta$ preserve the columns by the integral
local identities. Define
\[
        \mathsf p_r=\sum_i T_i^r,\qquad
        H_r=\sum_i T_i^r\epsilon_i\wedge{},\qquad r\ge1 .
\]

\begin{lemma}\label{lem:powers}
The operators $\mathsf p_r,H_r$ preserve $\cB(s)$, and on this module
$dH_r+H_rd=\mathsf p_r\,\mathrm{id}$.
\end{lemma}

\begin{proof}
For each marked letter in turn perform the same-height substitution
above, putting just the new mark $u$ in its former position.
Sum the resulting columns. A block with one mark contributes
$a_h$. In a block with two marks $h,l$ the two replacements
contribute $-a_h$ and $a_l$. Their sum is the old difference.
The increased length gives $T_i^r$ in the block used, so the
operation is multiplication by $\mathsf p_r$.

Next put both $u,v$ at the old marked position and multiply by
$(-1)^{j-1}(-1/2)$ if the mark was $j$th in the original oriented
list. A two-mark block now has three and vanishes. A single-mark
block gives $-2a_h$. On gathering the marks, the positional sign
counts all preceding marks, and \eqref{eq:blocksign} removes one
from every preceding block. The resulting sign is exactly that
of left exterior multiplication by $\epsilon_i$. A block
unmarked before the operation remains unmarked and still gives
zero. This proves the second stability assertion. Contraction
against the all-ones functional now gives the identity.
\end{proof}

\subsection{Finiteness and the direction of the interval}

Newton's identities over $D_0$ give the symmetric polynomial
ring $\cA=D_0[\mathsf p_1,\mathsf p_2,\mathsf p_3,\mathsf p_4]$. Each $T_i$ satisfies the same
monic quartic over $\cA$. Hence $\cU$ is finite over the
Noetherian ring $\cA$. So are $\cB(s)$ and its $d$-homology.
The four positive-degree generators kill that homology by
Lemma~\ref{lem:powers}. A finite homogeneous generating set
therefore confines it to finitely many polynomial degrees.

The integer torsion submodule of $\cU/\cB(s)$ is finite as an
$\cA$-module as well. Choose a nonzero integer annihilator for
each generator of that submodule and multiply them. Only finitely
many primes divide the result. For sufficiently large $p$, take
$n=p$ and localize at $p$. Now all proper block lengths are
smaller than $p$, so the calculation \eqref{eq:rowmodule}
identifies the columns with the actual $K_j$. Their quotients
$U_j/K_j$ are torsion free over $\Oc$, and the ordinary tests
vanish. In particular each $K_j$ is primitive in its $U_j$.
This order of the argument avoids averaging over a large label
stabilizer in a characteristic dividing its order.

Fix $5\le a_0<6$. As $s$ decreases to $a_0$ from above, the
modules increase by \eqref{eq:gains}. Their union inside $\cU$
is finitely generated. All generators of the union occur
simultaneously at some $s_*>a_0$, $s_*\le6$. Thus
\[
              \cB(s)=\cB(s_*)\qquad(a_0<s\le s_*).
\]
The preceding prime bound works uniformly on that interval.
This ascending-chain argument gives neither a specified length
nor a prime bound valid throughout $5<s\le6$. On a strictly
smaller such interval the generating columns can be taken from
graphs with a bounded number of distinct residue heights. Indeed
the finitely many generators at $s_*$ use finitely many heights
and the power sums add labels only at existing heights. This
statement concerns generators of the column image alone.

\subsection{The surviving signed test}

For this subsection a bar on $U_j,K_j,Z_j$ denotes reduction
modulo $p$ in the named lattice. When $K_k$ and $K_{k+1}$ are
primitive in $U_k,U_{k+1}$, \eqref{eq:signed} becomes
\begin{equation}\label{eq:joint}
 \mathcal B^+_{k+1}\simeq
 \frac{\overline{Z_k}\cap W_k}{d\delta\overline{K_k}},
 \qquad
 W_k=\ker(d|\overline{U_k})\cap\ker(\delta|\overline{U_k}).
\end{equation}
Indeed $\delta z\in pU_{k+1}$ then implies $\delta z\in pK_{k+1}$,
and $Z_k$ is primitive in $K_k$. To test only the zero class of
an existing signed cycle $v$, primitivity of $K_k$ alone suffices.
If $dv-d\delta y$ lies in $pU_k$, it lies in $pZ_k$.

At fixed lengths $\delta$ is exterior multiplication by
$n=(n_1,\ldots,n_4)$. Modulo $p$ this is a nonzero vector of the
augmentation space $A_4$. It gives an injection in exterior degree
zero, so $W_4=0$. In degree two the kernel of $d$ is
$\bigwedge^2 A_4$, and its intersection with the kernel of
$n\wedge{}$ is $n\wedge A_4$. Consequently
\[
 W_6=\left(\bigoplus_{\substack{n_i\ge2\\ \sum n_i=p}}
       (A_4\otimes\sgn)\otimes(n\wedge A_4)\right)^{\sym_4}
       \quad\text{over }\Fp .
\]
To count its dimension, lift $n$ to the primitive vector
$n^*=n-(p/4)\one$ in the augmentation lattice over $\Oc$.
It is fixed by the length stabilizer. This subtraction is
essential in characteristic zero. For a stabilizer element $g$
with $f$ fixed blocks the trace on the lifted coefficient module is
$\sgn(g)(f-1)(f-2)$, since the second factor is the standard
module modulo the fixed line. Averaging is exact because $24$
is a unit. Transpositions and three-cycles contribute zero, and
the other nonidentity types fix no length vector of odd total.
Thus
\begin{equation}\label{eq:W6}
                    \dim W_6=\frac14\binom{p-5}{3}.
\end{equation}
Only the $k=6$ signed test, of character $t^3$, can contribute in
\eqref{eq:range}. All multiplicative translates of the slope-one
image now act by scalars, so it already supplies the entire
correction. Together with \eqref{eq:globalbound} this proves
Theorem~\ref{thm:B}.

\subsection{A comparison lattice and its indices}\label{sec:comparison}

The argument just given does not force the last character to
disappear. To see its limit, take in the ambient four-block
modules the sum of images of alternation on any seven labels,
closed under relabelling and the same-height Lie substitutions.
Call this family $B^\sharp$. This is an algebraic comparison
family. We do not identify it with a lattice of graph moments.

If $t$ of the original seven alternating letters have become
nonsingleton groups, each such group requires a mark. Indeed
after substitution the affected block's first-letter vector
is supported on the new group, and two distinct nonsingleton
substitutions in the same block already give zero there.
Among the remaining $7-t$ alternating letters at most one can
be unmarked, by a transposition. Thus degrees below six vanish.
In degrees seven and eight alternate on seven marked letters.
The two signs cancel and the multiplier $7!$ is a unit for
$p\ge11$. These degrees give all of $U_7,U_8$. In degree six,
\[
        dU_7\subseteq K_6(B^\sharp)
             \subseteq\ker(d|U_6)=dU_7,
\]
using contraction of the $d$ complex by external multiplication
with $\tfrac14\sum_i\epsilon_i$. Its lattices are primitive,
the ordinary tests vanish, and $d\delta$ on degree six equals
multiplication by $p$. The signed quotient is all of $W_6$.

For a second check add $11Q$ in arity $11$. Compute the index of
$\delta(dU_7+11U_6)$ inside $\ker(\delta|U_7)$ over
$\Z_{(11)}$. Table~\ref{tab:smith} gives the diagonal entries
from the separate equal-length stabilizers. They follow by
imposing adjacent equal-length swaps with the block sign in
\eqref{eq:blocksign}, taking the kernel of wedge by the length
vector and reducing the indicated column matrix in this kernel.
The supplementary program \texttt{block.py} performs these
operations with integral changes of basis.

\begin{table}[htb]
\centering\small
\caption{Smith entries for the comparison lattice in arity eleven.}
\label{tab:smith}
\begin{tabular}{@{}lccc@{}}
\toprule
Lengths & Ranks in degrees $4$ to $8$ & Smith entries & $\dim W_6$\\
\midrule
$(2,2,2,5)$ & $0,1,3,3,1$ & $1,11$ & 1\\
$(2,2,3,4)$ & $1,5,9,7,2$ & $1,1,11,11,11$ & 3\\
$(2,3,3,3)$ & $0,1,3,3,1$ & $1,11$ & 1\\
\bottomrule
\end{tabular}
\end{table}

Saturating the degree-six lattice at the outset would replace it
by $U_6$ and lose all five directions. This example supplies
neither a graph realization nor a nonzero input for $\cD$.

\section{Distance polynomials for the two boundary tests}\label{sec:distance}

The comparison in this section works for every $s>5$ with
$B=M(s)$, $b=X_1(r)$, and ambient lattice $(\Gamma_4)_P$.
For $5<s\le6$ we use $B=\mk$, $b=P_4X_1(r)$ and ambient $Q$.
In both cases the ambient lattice is free over $\Oc C$. Take
$b_0$ in it with $Nb_0=b$. In the second case we may use the
choice on partition orbits in Section~\ref{sec:sandwich}. We
write $K_j=K_j(B)$ and use the corresponding ambient $U_j$.
Let $k=2a$, $4\le k\le p-3$, and $h=(p-1)/2$.

\subsection{Ordinary comparison}

Let $\xi=(\xi_1,\ldots,\xi_h)^{\mathsf t}$ be indeterminates,
$\mathbf f_i$ the distance coordinate vectors and
$\lambda(\xi)=\sum_{c=1}^h c\xi_c$. Put
\[
 \begin{split}
 q_\xi&=\sum_c\xi_c\, e_0\wedge e_c,\qquad
 t_\xi=\sum_c\xi_c\sum_{j=0}^{c-1}e_j,\qquad
 \omega_c=\sum_i e_i\wedge e_{i+c},\\
 \Omega_\xi&=Nq_\xi=\sum_c\xi_c\omega_c,\qquad
 F_k(\xi)=\langle b,q_\xi\wedge\Omega_\xi^{a-1}\rangle_k
         =\langle b_0,\Omega_\xi^a\rangle_k .
 \end{split}
\]
The second expression for $F_k$ uses norm transfer in diagonal
coinvariants and invariance of $\Omega_\xi$. The first puts the
coefficients in the actual $K_k$. We claim, coefficient by
coefficient, that
\begin{equation}\label{eq:ord}
       dF_k=0,\qquad
       F_k(\xi)\equiv\lambda(\xi)^a F_k(\mathbf f_1)
                                     \pmod{dK_{k+1}} .
\end{equation}

Indeed $dt_\xi=\lambda(\xi)$, $dq_\xi=\Delta t_\xi$ and
$d\Omega_\xi=0$. In successive exterior degrees $2j,2j+1$ use
$q_\xi\wedge\Omega_\xi^{j-1}$ and $t_\xi\wedge\Omega_\xi^j$.
Their differentials alternate between $\Delta$ and $\lambda N$
on the preceding term, starting with $dt_\xi=\lambda$.
Compare them with $\lambda^j z_{2j}$ and
$\lambda^{j+1}z_{2j+1}$, which satisfy the same recursions.
For the difference at each step subtract the current operator
applied to a $d$-preimage from the preceding step. The result
is closed because two consecutive operators compose to zero.
Use $e_0\wedge{}$ to lift the closed term. In even degree the
last difference term is a $\Delta$-multiple and vanishes on
pairing with invariant $b$. This proves \eqref{eq:ord}, with
$F_k(\mathbf f_1)=\langle b,z_k\rangle_k$.

\subsection{The signed unit}

Use the circular order to define
\begin{equation}\label{eq:J}
 J=\sum_{0\le i<j<p}e_i\wedge e_j,\qquad
 \Lambda_c=cJ+\sum_{d<c}(d-c)\omega_d,\qquad
 \Lambda_\xi=\sum_c\xi_c\Lambda_c .
\end{equation}
In this section $\Lambda_c$ and $\Lambda_\xi$ are two-vectors.
In degrees up to $p-2$ define
\[
 B_{2j}=\frac{J^j}{(2j)!},\qquad
 B_{2j+1}=\frac{e_0\wedge J^j}{(2j+1)!},\qquad
 B'_i=\frac{(-1)^{\lfloor i/2\rfloor}}{h!}*z_{p-i}.
\]
All denominators are units in $\Oc$. Direct translation gives
$\Delta J=2\uu\wedge e_0$ and
$\sigma^iJ=J+2\uu\wedge\sum_{l<i} e_l$ for $0\le i<p$.
Consequently
\begin{align*}
 N(e_0\wedge J^j)
   &=\uu\wedge J^j+
      2j\,\uu\wedge\sum_{l<i}e_l\wedge e_i\wedge J^{j-1}\\
   &=(2j+1)\uu\wedge J^j .
\end{align*}
For $j=0$ take just the first term. The translation of $J$ supplies
the factor $2j+1$. In particular
\[
          \Delta B_{2j}=\delta B_{2j-1},\qquad
          N B_{2j+1}=\delta B_{2j}.
\]
The first identity uses $j\ge1$. The complement identity for $*$
and \eqref{eq:z} give the same recursions for $B'_i$, and
$B'_0=B_0=1$.

For clarity put $L_i=\Delta$ for odd $i$ and $L_i=N$ for even
$i$. We can write
\[
                    B_i-B'_i=\delta T_{i-1}+L_iT_i
                       \qquad (1\le i\le p-2),
\]
starting with $T_0=0$. After subtracting the first term, the
recursion shows that the other alternating operator kills the
difference. Each intermediate exterior power is free over
$\Oc C$, since proper nonempty subsets have free translation
orbits. Its kernel for that operator is the image of $L_i$,
which gives the induction. At odd $i$ the final $\Delta$ term
disappears on pairing with $b$.

Define in ambient coordinates
\[
                  \widehat F_k(\xi)=
                  d\delta\langle b_0,\Lambda_\xi^a\rangle_k .
\]
We now check that this polynomial has coefficients in the
\emph{actual} $Z_k=\ker(d|K_k)$ and that
\begin{equation}\label{eq:signunit}
 \begin{aligned}
 \widehat F_k(\xi)&\equiv\lambda(\xi)^a\widehat F_k(\mathbf f_1)
                                                &&\pmod{d\delta K_k},\\
 \widehat F_k(\mathbf f_1)&\equiv
 \frac{(-1)^a(2a)!}{h!}\,
 d\langle b,*z_{p-1-k}\rangle_{k+1} &&\pmod{d\delta K_k}.
 \end{aligned}
\end{equation}
Write $\Lambda_\xi=\lambda(\xi)J+\Omega_\zeta$ for the appropriate
linear $\zeta$. Each mixed term, including the term without $J$,
has an invariant factor $\Omega_\zeta=Nq_\zeta$. Since
$\uu\wedge J^j$ is invariant, for $j<a$ we obtain
\[
 \langle b_0,\uu\wedge J^j\wedge\Omega_\zeta^{a-j}\rangle_{k+1}
  =\delta\langle b,J^j\wedge q_\zeta
                      \wedge\Omega_\zeta^{a-j-1}\rangle_k .
\]
These are actual $\delta$-boundaries. The pure $J$ term gives
\[
       \langle b_0,\uu\wedge J^a\rangle_{k+1}
                 =(2a)!\langle b,B_{2a+1}\rangle_{k+1}
\]
by the norm identity. It too belongs to the actual lattice.
Applying $d$ and using the comparison with $B'_{2a+1}$ proves
\eqref{eq:signunit}. The multiplier shown there is a unit.

\subsection{The second difference and exact division}

Let $D$ be the symmetric tridiagonal $h$ by $h$ matrix with
diagonal $2,\ldots,2,3$ and immediate off-diagonals $-1$.
In this and the next section $D$ always denotes this distance
matrix. Define
\[
 A_{ij}=p\min(i,j)-2ij,\quad 1\le i,j\le h,\qquad
 w^0=A\mathbf f_1=(p-2,p-4,\ldots,p-2h)^{\mathsf t}.
\]
Taking successive differences gives $DA=p\,\mathrm{id}$.
The leading principal minors before the last step are
$2,3,\ldots,h$ and the last is $3h-(h-1)=p$, so $A=\operatorname{adj}D$.

Extend the distance variables oddly by $\xi_0=0$ and
$\xi_{p-d}=-\xi_d$. With $\partial_i=e_i^*-e_{i+1}^*$,
\begin{equation}\label{eq:diff}
 \begin{aligned}
 \Omega_\xi(\partial_i,\partial_j)
   &=2\xi_{j-i}-\xi_{j-i-1}-\xi_{j-i+1}=(D\xi)_{j-i},\\
 \Lambda_\xi(\partial_i,\partial_j)&=\xi_{j-i}.
 \end{aligned}
\end{equation}
For the second identity $J$ gives $\pm1$ at distance $\pm1$
and zero otherwise. Apply the first difference formula to
the truncated sequence $(d-c)\mathbf 1_{d<c}$ on positive
distances and add the contribution from $cJ$. Only the unit at
distance $c$ and its odd extension remain.

The $\partial_i$ generate the annihilator of $\uu$ integrally,
and $\uu$ extends to a basis. Thus
$\Omega_\xi-\Lambda_{D\xi}\in\uu\wedge E$. Exterior multiplication
by $\uu$ removes this difference, including in the $a$th powers.
Since $d\Omega_\xi=0$, applying $d$ gives the first identity below.
Substitution of $A\xi$ and homogeneity give the second.
\begin{equation}\label{eq:dist}
           \widehat F_k(D\xi)=p F_k(\xi),\qquad
           F_k(A\xi)=p^{a-1}\widehat F_k(\xi).
\end{equation}
The right side of the second equality is in $p^{a-1}Z_k$.
It also proves independence of the auxiliary choice of $b_0$.
Combining \eqref{eq:signed}, \eqref{eq:ord} and
\eqref{eq:signunit} yields the equivalent pair of zero conditions
\begin{equation}\label{eq:finaltwo}
      F_k(\mathbf f_1)\in dK_{k+1},\qquad
      F_k(w^0)/p^{a-1}\in d\delta K_k.
\end{equation}
The quotient on the left of the second membership is first taken
in $Z_k$. For instance a generator $p$ of $p\Oc$ is zero in
$\Oc/p\Oc$ and nonzero in $p\Oc/p^2\Oc$. This simple example
explains the order of division and reduction.

\subsection{A one-sided test using the polynomial coefficients}

Write the polynomial $F_k$ or $\widehat F_k$ as a matrix $U$,
using monomials as columns and ambient coordinates as rows. Let
$l_a$ be the coefficient row of $\lambda^a$. A nonzero value
of the corresponding test requires
\[
       l_a\bmod p\ \in\
       \left(\operatorname{row}_{\Q}U\cap
               \Oc^{\binom{h+a-1}{a}}\right)\bmod p .
\]
Indeed choose a functional on $Z_k/dK_{k+1}$ or $Z_k/d\delta K_k$
sending the relevant class at $\mathbf f_1$ to one. Lift it on
a basis of $Z_k$ and extend rationally to the ambient space.
The polynomial congruences give the claimed integral row modulo
$p$. When $K_k$ is primitive, $Z_k$ is primitive there too, so
the functional extends integrally and the ordinary row space
modulo $p$ suffices. This use of a saturated row space gives a
necessary condition only. A separating functional must still
annihilate the boundaries from every admissible graph.

\section{Short chords and the lifting obstruction}\label{sec:chord}

Return to the four-block test with a fixed graph of slope one,
$m$ divisible by $p$, and $5<s=p/q\le6$. A
\emph{complete short-chord expansion} of $b_0$ is an integral
tensor expansion on its chosen partitions, with each of the four
block vectors a difference $e_s-e_t$ on an actual short pair in
that block. We use all terms, including their outer coefficients
and signs. Section~\ref{sec:sandwich} gives such expansions by
the maximal-letter description. The number of summands and their
choice can vary. Within each summand the four chords have disjoint
endpoints.

\subsection{Two matrices from the same chords}

For each of the six pairs within each summand take the two
difference functionals $\alpha=e_s^*-e_t^*$ and
$\beta=e_l^*-e_j^*$. In this formula $s,t,l,j$ are endpoint
labels. Stack the following readings as rows of two matrices,
using the odd distance extension of Section~\ref{sec:distance}.
\begin{equation}\label{eq:rows}
 \begin{aligned}
 (C_0\xi)_{\alpha,\beta}
   &=\Omega_\xi(\alpha,\beta)
     =\xi_{l-s}-\xi_{j-s}-\xi_{l-t}+\xi_{j-t},\\
 (C_1\xi)_{\alpha,\beta}
   &=\Lambda_\xi(\alpha,\beta).
 \end{aligned}
\end{equation}
Orient a chord along its short positive arc, changing a row sign
if needed. Let $I,J'$ be the two sets of edge starts along the
half-open arcs. Expressing each difference as a sum of $\partial_i$
and using \eqref{eq:diff}, the coefficient at distance $d$ in the
second row is
\[
                    |(I+d)\cap J'|-|(I-d)\cap J'|.
\]
In particular $C_0=C_1D$ row by row. Reversing an orientation
changes the corresponding row signs and leaves the tests unchanged.

The local readings of a chord vector in \eqref{eq:local} are
its difference functional $\alpha_i$ and
$\eta_i\wedge\alpha_i$, where $\eta_i$ is the all-ones
functional on its own block, extended by zero. At degree four
there are four chord functionals. At degree six there are two
additional $\eta_i$. Pairing them against the $a$th power of a
two-vector gives $a!$ times the signed sum over perfect matchings.
Every matching pairs at least two chord functionals to each
other. In degree four two disjoint chord pairs are required.
It follows for $k=4,6$ that
\begin{equation}\label{eq:rowzero}
 C_0\xi=0\ \Longrightarrow\ F_k(\xi)=0,\qquad
 C_1\xi=0\ \Longrightarrow\ \widehat F_k(\xi)=0 .
\end{equation}
For the latter implication the pairing with $\Lambda_\xi^a$
already vanishes before applying $d\delta$. A partial list of
summands cannot certify these implications.

\subsection{Exact integral solutions}

Set $\bfv=(1,\ldots,h)^{\mathsf t}$, so
$\lambda(\xi)=\bfv^{\mathsf t}\xi$ and $D\bfv=p\mathbf f_h$.
If
\begin{equation}\label{eq:exactw}
                 w\in\Z^h,\qquad w\equiv\bfv\pmod p,
                      \qquad C_0w=0 ,
\end{equation}
write $w=\bfv+pu$. Then $\xi=Dw/p=\mathbf f_h+Du$ is integral,
$C_1\xi=0$, and $\lambda(\xi)\equiv h\ne0\bmod p$.
Equations~\eqref{eq:rowzero} and \eqref{eq:signunit} kill both
signed tests in the actual lattices. No primitivity is needed.

Conversely if $C_1\xi=0$ over $\Oc$ with $\lambda(\xi)$ a unit,
then $C_0 A\xi=0$ and
$A\xi\equiv-2\lambda(\xi)\bfv\bmod p$. Clear denominators prime
to $p$ and multiply by an integer giving the inverse residual
scalar to recover \eqref{eq:exactw}. Equivalently, putting
$W_i'=\operatorname{row}_{\Q}(C_i)\cap\Oc^h$, a nonzero signed
test requires $\overline{\bfv}\in\overline{W_1'}$. A nonzero
ordinary test requires $\overline{\bfv}\in\overline{W_0'}$.
This follows by duality with the integral kernels of the two
matrices, which are direct summands over $\Oc$.

In particular if a signed test is nonzero and
$r_0=\rk_{\Q} C_0$, then $\rk_{\Fp} C_0<r_0$. Otherwise a unit
minor lifts every modular kernel vector, including $\overline{\bfv}$,
to an integral kernel vector over $\Oc$, and clearing denominators
as above gives \eqref{eq:exactw}. Every nonzero full-rank minor
is then divisible by $p$. The sum of absolute values in each
row of $C_0$ is at most four. Hadamard's bound gives $p\le4^{r_0}$.

\subsection{Lifting modulo the square of the prime}

From $D\bfv=p\mathbf f_h$ and $\det D=p$ it follows that
$\ker\overline D=\Fp\overline{\bfv}$ and
$\im\overline D=\overline{\bfv}^{\perp}$. Thus
\begin{equation}\label{eq:lift}
 \begin{aligned}
 &\exists\, w\in\Z^h,\quad w\equiv\bfv\pmod p,\quad
                          C_0w\equiv0\pmod{p^2}\\
 &\qquad\Longleftrightarrow\
    \ker\overline C_1\ \text{meets }\{\xi:\lambda(\xi)=h\}
    \quad\Longleftrightarrow\quad
             \rk_{\Fp} C_0=\rk_{\Fp} C_1 .
 \end{aligned}
\end{equation}
Indeed $C_0(\bfv+pu)=pC_1(\mathbf f_h+Du)$. The image of
$\mathbf f_h+\overline D u$ is the indicated affine hyperplane.
The restriction of $\overline C_1$ to
$\overline{\bfv}^{\perp}$ has its full rank exactly when its
kernel contains a vector outside that hyperplane of vectors
orthogonal to $\overline{\bfv}$. Such a vector can be scaled
to $\lambda=h$.

A solution modulo $p^2$ initially shows only that
$\widehat F_k(\xi)\in pU_k$ for $\xi=Dw/p$.
If $K_k$ is primitive in $U_k$, or the divisibility in $K_k$
has been checked separately, we obtain membership in
$pZ_k\subseteq d\delta K_k$. Then \eqref{eq:signunit} kills
the corresponding signed test. Without this step reduction in
ambient coordinates is insufficient.

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Under \eqref{eq:range} the ordinary tests vanish and $K_6$ is
primitive. A nonzero correction on the given $r$ has a nonzero
signed test at $k=6$. Equal ranks in any complete legal expansion
would kill this test by \eqref{eq:lift}. Since restricting to a
hyperplane decreases rank by at most one, the rank difference
must be exactly one in every expansion. The slope-one image
equals the whole correction in this range by Theorem~\ref{thm:B}.
\end{proof}

\subsection{Crossings and a limitation of the rank test}

For any $c\in\Fp^\times$ set $w_d=2[cd]_p-p$ on positive
distances. The odd extension to nonzero distances is given by
the same formula, and $w\equiv2c\bfv\bmod p$. Place the labels
in the order of $[ci]_p$. In \eqref{eq:rows} the linear contributions
cancel, and the four wrap indicators give $0$ for nonalternating
endpoints and $\pm2p$ for alternating endpoints. Therefore if
a signed test survives, each multiplicative order must have a
summand with a crossing pair. For the signed test at $k=4$ it
must have two crossing pairs sharing no chord in one summand,
by the matching argument with $\xi=Dw/p$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x/\a/\b/\c/\d/\lab in {0/0/90/180/270/0,6/0/180/90/270/{\pm 2p}}{
\begin{scope}[shift={(\x,0)}]
 \draw[pale,line width=1.2pt](0,0) circle (.92);
 \draw[accent,line width=1.5pt](\a:.92)--(\b:.92);
 \draw[ink,line width=1.25pt](\c:.92)--(\d:.92);
 \foreach \k/\l in {\a/s,\b/t,\c/l,\d/j}{
   \fill[ink](\k:.92) circle(1.5pt);
   \node at(\k:1.18){$\l$};}
 \node[below,text=ink] at(0,-1.39){$(C_0 w)_{\alpha,\beta}=\lab$};
\end{scope}}
\end{tikzpicture}
\end{center}

For the ordinary test the polynomial row condition gives a
separate sparsity bound. At $k=4$ all quadratic monomials of
$\lambda^2$ have nonzero coefficients modulo $p$, hence must
occur in $F_4$. The three matchings of four chords each cover
at most $4^2$ such monomials. At $k=6$ every pure cube must occur
in $F_6$, and at least one chord pair is involved in each
matching. The six chord pairs of one summand together involve
at most $24$ distances. Thus the corresponding numbers of
summands must be at least
$\lceil\binom{h+1}2/48\rceil$ and $\lceil h/24\rceil$
respectively if those ordinary tests are nonzero.

An explicit collection of short pairs shows the limit of this
geometric condition. For $p\ge11$, $q\ge2$, take
$(0,1),(d,d+1)$ for $2\le d\le h$. The resulting rows of $C_0$
are rows $2,\ldots,h$ of $D$, killed by $w^0=A\mathbf f_1$.
It is a nonzero multiple of $\bfv$ modulo $p$ and may be
normalized there. Add $(0,2),(1,3)$. Its row $3\xi_1-\xi_3$
is row two of $D$ plus twice row one. Placing this row first
gives determinants $2p$ and $2$ for the two square matrices.
Even the lift in \eqref{eq:lift} is now impossible. Each pair
can be completed to four disjoint short chords, since deletion
of its four endpoints leaves at least seven vertices in at most
four runs, containing two disjoint unit edges. This calculation
uses selected rows. It gives no relation realizing their joint
occurrence and no functional annihilating the all-graph boundaries.
In particular it gives no converse to Theorem~\ref{thm:C}.

\section{Permanent differences at fixed positions}\label{sec:examples}

The following motions distinguish a permanent coefficient from
a nonzero correction. Both numerical examples have $m=p$, $L=q$ and lie
in the original strict kernel. In each one, the difference already
comes from a relation before unfolding.

\subsection{Five factors at slope one}

Take $q\ge4$, $5q<p\le6q-4$, and $R=(2q+1)/4$.
This includes all sufficiently large primes with
$q=\lfloor(p-1)/5\rfloor$. The residue height is $x_i=i$.
Intervals below include both endpoints. In Table~\ref{tab:cores}
each of the five sets has two specified core labels.

\begin{table}[htb]
\centering\small
\caption{Supports and core labels for the two lifts.}\label{tab:cores}
\begin{tabular}{@{}clcc@{}}
\toprule
Factor & Support & First core & Second core\\
\midrule
$A$ & $[p-q+1,p-1]\cup[0,q-1]$ & $0$ & $q-1$\\
$Y$ & $[q,2q-3]$ & $q$ & $2q-3$\\
$B$ & All remaining labels & $2q-2$ & $3q-3$\\
$C_*$ & $\{2q-1,3q-4\}$ & $2q-1$ & $3q-4$\\
$E$ & $[p-2q,p-q]$ & $p-2q$ & $p-q$\\
\bottomrule
\end{tabular}
\end{table}

Begin with the bracket of the two cores. Except in $B$, replace
the first core by the left comb starting there and adjoining
the noncore labels in increasing order. In $B$ replace the
second core in the same way. A comb with no further label is
its initial letter. The centre of each such comb can be retained
until the core join, which permits either core to be retained.

Take
\[
 \la=x-p\one_{[p-q+1,p-1]},\qquad \mu=\la-p\one_E,\qquad
 U=[A,[B,[C_*,Y]]],\qquad v=\cyc(UE).
\]
The internal distances to the centre in $A$ are at most $q-1$
and in $Y,E$ at most $q$. In $B$ the least label is $2q-2$
and the largest at most $p-2q-1$, so the distances to $3q-3$
are at most $\max(q-1,p-5q+2)\le q$. The same checks apply
to both lifts, since all of $E$ moves together.

At $\mu$ retain $q$ in $Y$, attach $2q-1$ and $2q-2$ in
$C_*,B$ and then attach and retain $0$ in $A$. Join to the
second core of $E$, of actual height $-q$. At $\la$ apply the
derivation $\ad_A$ to the other three factors of $U$. Use the
second cores of $A,Y$ and the representatives in
Table~\ref{tab:trees}. In its first row evaluate the left child,
then the right child, then their join. In the other rows proceed
from inside out.

\begin{table}[htb]
\centering\small
\caption{The three terms at $\la$. The final triple lists the
retained representatives at the joins within $U$.}\label{tab:trees}
\begin{tabular}{@{}lccc@{}}
\toprule
Term & $B$ & $C_*$ & Retained labels\\
\midrule
$[[A,B],[C_*,Y]]$ & $2q-2$ & $3q-4$ & $2q-2,3q-4,3q-4$\\
$[B,[[A,C_*],Y]]$ & $3q-3$ & $2q-1$ & $2q-1,2q-1,3q-3$\\
$[B,[C_*,[A,Y]]]$ & $3q-3$ & $2q-1$ & $2q-3,2q-1,3q-3$\\
\bottomrule
\end{tabular}
\end{table}

Each retained pair is within budget. The last bridge to $p-2q$
has difference at most $p-5q+4\le q$. Thus one tree at $\mu$
and three terms at $\la$ give the identical cyclic direction.
Put $f_\mu=v$, $f_\la=-v$ and
$W=b_\mu(v)-b_\la(v)$. Then
\begin{equation}\label{eq:example}
 \begin{gathered}
 f\in R_1,\qquad X_1(f)=[U,E],\qquad O_p W=0,\\
 i_*W=p\pi[U,E]\in pA(s),\qquad X_1(Nf)=N[U,E]\in NL_6 .
 \end{gathered}
\end{equation}
The cancellation includes the origin. Each factor has a first-letter
vector with two unit entries of opposite sign. On the five block
names the first-letter vector is $e_{C_*}-e_Y$. In
$\Gamma_5/\Gamma_6$ the translates of this partition are all
distinct. Projecting also to the first-letter vector on the
block names, we can therefore read $+1$ on $N[U,E]$ on the
original partition and $+p$ on the norm of $i_*W$. This reading
vanishes on the five-block part of $\G''$. The $\Gamma_5$ term
in $L_6$ accounts for it.

\subsection{A positive linear coefficient at thirty-one labels}\label{sec:31}

Set $p=31$, $q=6$, $R=13/4$. The positive internal coordinates
of $A,B,C_*,Y,E$ are $0,12,11,6,19$ respectively. For an
independent linear-word check take
\[
\begin{split}
 w={}&(0,1,2,3,4,26,27,28,29,30,5,10,15,12,13,16,\\
     &\phantom{(}17,18,11,14,6,7,8,9,19,20,21,22,23,24,25).
\end{split}
\]
In $[U,E]$ the ordered leaves of each displayed bracket give
this word with coefficient $+1$. In any translate the support
of $E$ is a cyclic interval of seven labels and must occupy the
first or last seven places. The first seven labels of $w$ do
not form such an interval. The last seven fix $E$ uniquely.
Thus only the identity translate contributes, and
\[
                    [w]\,N(i_*W)=+31,\qquad [W]_{\cD}=0 .
\]
Here $[W]_{\cD}$ means the class of its relaxed value modulo
the single-period differences.

\begin{center}
\begin{tikzpicture}[x=.321cm,y=.86cm,font=\small]
\foreach \y/\lab in {1/\lambda,0/\mu}{
 \node[left] at(-12.4,\y){$\lab$};
 \draw[pale](-12,\y)--(25,\y);
 \draw[accent,line width=3pt](-5,\y)--(18,\y);}
\draw[ink,line width=3pt](19,1)--(25,1);
\draw[ink,line width=3pt](-12,0)--(-6,0);
\draw[muted,-{Stealth},dashed](22,.84)--(-9,.16);
\node[fill=white,inner sep=1.4pt]at(6.5,.5){$-31$};
\node[above]at(-5,1.07){$-5$};
\node[above]at(18,1.07){$18$};
\node[above,text=ink]at(22,1.07){$E$};
\node[below,text=ink]at(-9,-.07){$E$};
\end{tikzpicture}
\cpt{Two actual height vectors in the same fixed cell. Only the
seven labels of $E$ change sheet.}
\end{center}

The four signed trees have $120$ joins in total.
Section~\ref{sec:real} realizes each with $30$ edge spheres,
giving $S^{31}=S^{30}\wedge(I/\partial I)$ at any prescribed
$0<\rho<1$. Subtraction of each zero-displacement tree kills
the deletion of $K$ over one period. Every small deletion kills
an incident edge on unfolding. This gives an actual family in
the specified geometry.

\subsection{Two consecutive groups and independent coordinates}

Here is a second construction with an explicit range that
includes the seventeen-label example. Take $q\ge3$ and
$5q<p\le8q-5$, let $m=p$, $L=q$, and set
\[
 a=(p+1)/2,\quad b=a-1,\quad D=\max(2q+1,a-q),\quad r=D-q .
\]
Use two consecutive groups of lengths $a,b$, indexed locally
from zero. Here $D$ is an integer.
Then $2q+1\le D\le3q-2$, $D<n$ and $n-D\le q$ for either
length $n$. In a group of length $n$ use the eight consecutive
or singleton supports listed below, with the indicated local
representatives.
\begin{center}\small
\begin{tabular}{@{}ccccccccc@{}}
\toprule
 & $A$ & $B$ & $C_*$ & $D_0$ & $E_0$ & $F_0$ & $G_0'$ & $H_0$\\
\midrule
Set & $[0,q-3]$ & $q-2$ & $q-1$ & $[q+1,r]$ & $q$ &
      $r+1$ & $[r+2,D-1]$ & $[D,n-1]$\\
Head & $0$ & $q-2$ & $q-1$ & $r$ & $q$ & $r+1$ & $r+2$ & $D$\\
\bottomrule
\end{tabular}
\end{center}
Each set is a clique. Use any Lie monomial on each and form
\[
        U_n=[[[A,B],[C_*,D_0]],[[E_0,F_0],[G_0',H_0]]] .
\]
The left child can retain $0$ or $r$, using the bridges
$(0,q-1)$ and $(q-2,r)$ respectively. The right child can
retain $q$ or $D$ using $(q,r+2)$ and $(r+1,D)$. The final
bridges $(0,q)$ and $(r,D)$ give retentions $0,D$.
Every displayed edge and every join within the four bottom
pairs costs at most $q$.

Let $U,V$ be the two expressions on their original labels.
With $\la_i=i$ and $\mu=\la-p\one_{\supp V}=\sigma^a\la$
in $\La$, join $D,a$ in the first lift and $0,a+D$ in the
second. The costs are $a-D,b-D$. Both give $\cyc(UV)$.
As in \eqref{eq:example}, their difference gives $p\pi[U,V]$
and zero correction.

Use the right-comb basis with fixed terminal letter in each
set. In the first group read the sets in order
$A,B,C_*,D_0,G_0',H_0,E_0,F_0$, and read the second in
bracket order. Inside each set read the corresponding comb
word ending in its prescribed letter. Its coefficient in
$[U,V]$ is $-1$. Under translation a first group of length
$a$ in this word forces the identity translation. The other
order would put a cyclic interval of length $b$ first, but
those $b$ letters include $0,a-1$ at circular distance $b$.
The selected coordinates thus give a negative identity matrix
on the norms after removing the common factor $p$. Their number is
\[
         ((q-3)!)^4 ((D-2q-1)!)^2(a-D-1)!(b-D-1)! .
\]
This counts independent permanent directions already in the
single-period subgroup.

\subsection{A single orbit at seventeen labels}

For $p=m=17$, $q=L=3$, $R=7/4$ let
$\la_i=i$, $\mu=\la-17\one_{[9,16]}$. Put
\[
 \begin{aligned}
 U&=[[[0,1],[2,4]],[[3,5],[6,[7,8]]]],\\
 V&=[[[9,10],[11,13]],[[12,14],[15,16]]],\\
 v&=\cyc(UV),\qquad Y=[U,V].
 \end{aligned}
\]
Table~\ref{tab:17} gives the two growth instructions for $v$.
Each pair $(a,b)$ in a growth list replaces the old $b$ by $[b,a]$.
Both trees take a negative overall sign before forming the
difference of their positions.

\begin{table}[htb]
\centering\small
\caption{Signed growth certificates. Each row group uses its
seed once, then reads the growth pairs from left to right.}
\label{tab:17}
\begin{tabular}{@{}cl@{}}
\toprule
Seed & Growth in the specified lift\\
\midrule
$\la:\ (7,9)$ & $(4,7),(5,7),(6,7),(8,7),(3,5),(1,4),(2,4),(0,1)$\\
 & $(12,9),(11,9),(10,9),(13,11),(15,12),(14,12),(16,15)$\\
\addlinespace
$\mu:\ (0,16)$ & $(3,0),(2,0),(1,0),(4,2),(6,3),(5,3),(7,6),(8,7)$\\
 & $(13,16),(14,16),(15,16),(12,14),(10,13),(11,13),(9,10)$\\
\bottomrule
\end{tabular}
\end{table}

Each height difference is at most three. Expanding the replacements
or deleting the new leaves in reverse order verifies the common
cyclic vector. Each growth doubles the support because deletion
recovers the unique old cyclic word and the side of insertion
fixes the sign. There are $2^{15}=32\,768$ words per tree.

Now $\mu=\sigma^9\la$ up to a constant. With
$f_\mu=v$, $f_\la=-v$, the two contributions on the same actual
orbit must be merged.
At the $17$ positions $x+17h_j$, $h_j=\sum_{i<j}e_i$, the
coefficients of $Nf$ are
\[
         r_j=S^{j-9}v-S^jv,\qquad
         \sum_j r_j=0,\qquad X_1(f)=Y,\quad X_1(Nf)=NY .
\]
For the word
\[
                w=(0,1,2,4,6,7,8,3,5,9,10,11,13,12,14,15,16)
\]
the bracket $[[3,5],[6,[7,8]]]$ contributes its reversed product,
giving sign $-1$. A translated $V$ must occupy a cyclic interval
of eight labels. The first eight places contain both $0$ and $8$
and cannot have this support. The last eight force the identity.
Thus $[w]NY=-1$ and the permanent coefficient is $-17$.
The folded table, including its origin, is zero. Again $f\in R_1$
and hence the correction vanishes. The two signs and the two
successive operations in this example are independent of a choice
of representative of the position orbit.

\subsection{The size of the single-period subgroup}

For comparison with Appendix~\ref{sec:bounds}, fix
$5<s\le s_0<\infty$, require $p\mid m$ and put
$q=\lfloor p/s\rfloor$. For sufficiently large primes, even
one fixed cell supplies a subgroup of permanent
differences of rank at least $\exp(p\log p-O_{s_0}(p))$.
All these differences have zero correction.

Indeed choose a fixed $d\ge2$ with $2(d+1)>s_0$ and put
$c=\max_j\binom dj$. Within each group of length $n=a,b$ use
$d+1$ segments starting at $\lfloor jn/(d+1)\rfloor$.
Sort the leaves of a complete binary tree of depth $d$ by the
number $j$ of right turns. Assign the $\binom dj$ leaves of
type $j$ distinct representatives from the start of segment
$j$, and give all remaining labels there to its first leaf.
For sufficiently large $p$,
\[
 \lfloor b/(d+1)\rfloor\ge c,\qquad
                   \lceil a/(d+1)\rceil+c-1\le q .
\]
Each leaf support is a clique. Each subtree can retain either
extreme leaf representative, by choosing both corresponding
extremes in the children. These meet in adjacent segments.
The last segment starts within $q$ steps of the next group.
Use the same two lifts as above and scale the heights by
$m/p$ to respect the actual modulus.

Choose a leaf in an interior segment and direct the products
along its branch so that its set is read last in the first
group. The first $b$ letters still include both extreme labels.
The exclusive-coordinate proof just given applies again,
with the sign fixed by the chosen products. Varying the terminal
combs gives rank at least
\[
 \nu_0=\prod_{n\in\{a,b\}}\prod_{j=0}^d
       \left(\left\lfloor\frac n{d+1}\right\rfloor-\binom dj\right)! .
\]
The factorial estimate gives $\log\nu_0=p\log p-O_{s_0}(p)$.
The dimension $e$ counts only additional classes modulo the
single-period subgroup.

\section{A finite integral test at an endpoint}\label{sec:algorithm}

This section describes the equations at $m=p$, $L=q$,
$s=p/q>5$. The ordinary word readings \eqref{eq:Xi} apply at
every such endpoint. For $5<p/q\le6$ one may use the four-block
readings. The procedure tests an individual endpoint. Its size
is not bounded by the number of rows alone.

\subsection{Completing the graphs}

Take each map $y:P\to\{0,\ldots,p-1\}$, join every pair of
circular distance at most $q$, and give it the unique gain with
$|y_i-y_j+p\eps_{ij}|\le q$. Keep the connected unbalanced
graphs. Any admissible graph has an integer solution of the
difference inequalities. Reducing each height to this interval,
shifting the potentials correspondingly and completing the short
edges retains its old trees, relations and moments. This proves
that the procedure gives precisely $M(p/q)$.

Write $M((p/q)^+)$ for the sum over graphs with strict inequalities
on all nonzero-gain simple cycles. There is an exact endpoint formula
\begin{equation}\label{eq:endpoint}
    M(p/q)=M((p/q)^+)+\sum_{g\in\mathcal S}gX_1(R_1).
\end{equation}
Indeed equality on a cycle implies $q|Z|=p|\eps(Z)|$.
The cycle is simple and $p$ is prime, so its length is $p$ and
the absolute gain is $q$. The sum of short increments reaches
the maximum possible absolute value $pq$. Each increment then
has length $q$ in the same direction. The cycle visits every
residue once, and completion gives a relabelled slope-one graph.
The reverse inclusion is immediate. This formula retains all
strict-inequality graphs, including repeated-height assignments.

\subsection{Signed compression of the full boundary matrix}

In exterior degree $j$ record, at each height $t$, its population
$n_t$ and its number $b_t$ of marked labels. Use one standard
labelling for each list with $0\le b_t\le n_t$,
$\sum_t n_t=p$ and $\sum_t b_t=j$. The allowed relabellings
of identical colours have group and character
\[
 H_*=\prod_t(\sym_{b_t}\times\sym_{n_t-b_t}),\qquad
 \chi=\prod_t\sgn_{\sym_{b_t}} .
\]
The order of $H_*$ is a unit in $\Oc$ in the intermediate degrees.
For the standard oriented subset $I$ the readings obey
$\langle gY,e_I\rangle_j=\chi(g)\langle Y,e_I\rangle_j$.
Signed coinvariants under $H_*$ are exact.

Use a free lattice on formal trees, recording the ordered seed,
insertion order and old and new endpoint at each step. Integrate
the potential on the tree. Combining first in each lift maps
this lattice onto $M_H$. Forgetting potential gives a map
$\Lambda_T$ to $T$, and $\ker\Lambda_T$ maps onto $R_H$.
The inclusion of $T$ into the cyclic word table stays injective
under the signed coinvariants. Labelled tree slots have trivial
stabilizer. A cyclic word stabilizer has order dividing $p$ and
has trivial intersection with $H_*$.

Consequently one may record in each cyclic word just the height
and mark status of each letter. Take the least rotation, restore
standard labels of each colour and multiply by the permutation
sign on marked letters. The least rotation is unique because
the length is prime and the colouring is nonconstant. Normalize
tree columns by insertion order in the same way. Sum the signed
contributions to obtain a compressed direction matrix. Take its
full integer kernel, for instance by Smith transformations.
For a combination $z$ of standard columns representing a kernel
element the lift
\begin{equation}\label{eq:signedlift}
                      \widetilde z=\sum_{g\in H_*}\chi(g)gz
\end{equation}
is an actual relation. The signed sum kills the defining
coinvariant relations, and the target is scaled by the unit
$|H_*|$. Every column of the localized image is recovered in
this way up to units. Apply $P_4$ to the restored relation
moment. Individual formal tree columns need not lie in
$(\Gamma_4)_P$.

As a check on the sign, the eleven-label test in
\texttt{colour\_columns.py} uses a stabilizer of order eight.
The signed calculation gives $170$ nonzero position rows.
Omitting the sign gives zero on all of them. This test uses a
specific submatrix, with no assertion that it spans the full
image.

\subsection{The slope-one matrix and integral back-substitution}

For a branch of \eqref{eq:tests} let $z$ be its test chain,
$\partial$ its boundary operator and $D_{\mathrm{all}}$ a
matrix of boundary generators from all the preceding graphs.
The boundary lattices are $dK_{k+1}$ and $\delta K_k$ respectively.
On the actual $H_1$ choose one slot per lift orbit. List its legal
directions with integral coefficients and take the full kernel
\begin{equation}\label{eq:input}
                             N_S\Sigma f=0 .
\end{equation}
Free lift orbits imply that $Nf$ runs through $R_1^C$. The test
columns $B_{\mathrm{in}}$ are the readings of $X_1(Nf)$ on a
basis of this kernel, projected when appropriate. The exact
branch condition is
\[
                    \im B_{\mathrm{in}}\subseteq
                    \im D_{\mathrm{all}}\quad\text{over }\Oc .
\]
One may multiply both matrices by a common denominator prime to
$p$. Compression can introduce indices prime to $p$.
For integral back-substitution first lift the localized solution
to the original uncompressed lattice, using actual relations as in
\eqref{eq:signedlift}. After clearing unit denominators suppose
$c$ times the target is an actual boundary, with $(c,p)=1$.
In the original lattice $p$ times the target is a boundary by
$d\delta+\delta d=p$. Combining these two preimages with
$\alpha c+\beta p=1$ gives an integer preimage. This argument
does not require a purely integral solution in the compressed
matrix.

\subsection{Local equations and a common equation}

Let $\mathcal R_z$ denote the column reading paired with $z$.
For the four-block option an equivariant extension to individual
Lie inputs is obtained by the four-mark calculation following
\eqref{eq:tateQ}, subtracting coordinate means to project each
factor to its augmentation lattice. The block lengths and four
are units in $\Oc$. On $(\Gamma_4)_P$ this still gives $P_4$.
For the full word version use \eqref{eq:Xi}. All equations in
the next two displays are in $\Q/\Oc$.

A rational linear functional $\ell$ annihilates all boundary
columns in that group if and only if for each graph $H$ and each
oriented subset $I$ in the boundary domain there is a functional
$u_{H,I}:T\to\Q/\Oc$ satisfying
\begin{equation}\label{eq:localall}
      \ell\mathcal R_{\partial e_I}(\Phi(k,v))=u_{H,I}(v)
       \qquad\text{for every }k,\quad v\in T_{H_k}.
\end{equation}
Indeed the left side on the direct sum must kill $\ker\Sigma$.
It then descends to $\im\Sigma$ and extends to $T$ by divisibility
of $\Q/\Oc$, taking roots in a Smith basis. On relation moments
the readings commute with the boundary differential.

Write $\iota_k v$ for a vector placed in a chosen orbit slot.
For the same $\ell$, vanishing on the input columns requires
one common $u:T\to\Q/\Oc$ with
\begin{equation}\label{eq:common}
       \ell\mathcal R_z\big(X_1(N\iota_k v)\big)=u(N_Sv)
                    \qquad\text{for all representative slots and }v .
\end{equation}
This time the relevant kernel is \eqref{eq:input}. The formula
uses the linear definition of $X_1$ on individual terms. Its
equivariance is needed only on relations.

To see the precise certificate of failure, put $D_{\mathrm{all}}$
in local Smith coordinates. A nondivisible target entry $a_i$
at a nonzero diagonal $d_i$ satisfies $pa_i=d_i u_i$ with
$u_i$ a unit, because the class is killed by $p$. No nonzero
entry can occur beyond the rational rank. Divide that coordinate
functional by $d_i u_i$. Its value on every boundary is integral
over $\Oc$ and the offending column reads $1/p$ modulo $\Oc$.
Conversely, such a functional and the same bad input $f$ show
that \eqref{eq:localall} holds and \eqref{eq:common} fails.
Choose integral representatives of the input by clearing unit
denominators and adjusting the scalar modulo $p$. At the
endpoint the corresponding family would be
\[
 W=\sum_k b_{x+pk}(f_k),\qquad O_p W=0,\qquad
             i_*W=\pi X_1(Nf)\notin pA(p/q).
\]
Both the fixed cell and the origin cancel by \eqref{eq:input}.
Section~\ref{sec:real} gives the positive-radius realization.
This describes the evidence needed for a counterexample. Neither
of the families in Section~\ref{sec:examples} has this property.

\section{The remaining membership problem}\label{sec:question}

The rank condition loses the global boundary information in
\eqref{eq:localall}. The source condition~\eqref{eq:quant} suffices
for vanishing. We make no assertion of injectivity of the map from
the source quotient to the full target. In the range
\eqref{eq:range}, the exact problem takes the following form.

\begin{problem}\label{prob:last}
Fix $a_0$ and impose both bounds in \eqref{eq:range}.
At $s=p/q$ with $p\mid m$ and $q>0$,
take the complete integral kernel \eqref{eq:input} on the
slope-one graph. For $r=Nf$ and $b=P_4X_1(r)$, decide whether
every such input satisfies
\begin{equation}\label{eq:open}
       \boxed{\displaystyle
       \overline{F_6(w^0)/p^2}\ \in\ d\delta\overline{K_6}
         \quad\text{in }U_6/pU_6 .}
\end{equation}
Here $K_6$ is generated using every admissible graph at the tested
ratio, including all permitted repeated heights.
\end{problem}

The exact division in \eqref{eq:dist} precedes reduction.
Equations~\eqref{eq:signunit} and \eqref{eq:joint} show that
\eqref{eq:open} is equivalent in this range to the vanishing of
the last signed reading for the input. Its universal validity
is unresolved. Outside the primitivity range one must retain
the actual lattices in \eqref{eq:finaltwo}. Neither the endpoint
inclusion for all ratios nor a uniform effective prime threshold
follows from the interval argument.

\appendix
\section{From the deletion kernel to the first moment}\label{sec:topology}

We give the geometric reduction underlying
Proposition~\ref{prop:model}. All statements on equivalence concern
the image of the prescribed families. No deformation retraction of
an unrestricted link space onto these representatives is required.

\subsection{Points and the large component}

Write $M_K=\R^3\setminus K$, $X=\Conf_P(M_K)$ and
$X_0=\Conf_P(\R^3)$, with ordered labels. Let
\[
 Y=\{(x,a):x\in X_0,\quad a:S^1\longrightarrow
                      \R^3\setminus\{x_i:i\in P\}\}.
\]
Use $Y_{\rm e}$ for the version with $a$ an embedding. Evaluation
at the material point of each small circle gives the corresponding
point-space family, even when those circles may pass through
themselves.

Here is the reverse comparison for the given boundary. Subtract
the same $v$, $0\le v<\rho^2$, from all squared radii and apply
the similarity about zero of ratio $(1-v)^{-1/2}$. This restores
$K$. In horizontal planes of different heights there is no
intersection. In a common plane external separation is preserved
under the initial shrinking, and the absolute difference of
unequal radii increases, preserving strict containment. Equal
concentric small circles were excluded at the outset. At the
limit the centres $c_i/\sqrt{1-\rho^2}$ are distinct and avoid
$K$ by the same strict inequalities. The moving material points
give a homotopy to this limiting point family. Stop the strict
circle homotopy before the limit, uniformly on the compact
parameter space, once the circles are in disjoint safe balls.
Conversely any compact point homotopy has a positive minimum
mutual clearance, also from the large component. Add small
embedded circles of a common sufficiently small positive radius,
and join them on collars in the safe balls. This step compares
fillings, whose radii and angular width are unrestricted.
Section~\ref{sec:real} separately gives representatives at the
original radius and budget.

For a space $Z$ with label shift write
$\Gamma_\sigma Z=\{\gamma:[0,1]\to Z:\gamma(1)=\sigma\gamma(0)\}$,
and use $LZ$ for the free loop space. The projection
$\Gamma_\sigma Y_{\rm e}\to L\operatorname{Emb}(S^1,\R^3)$ has
fibre $\Gamma_\sigma X$ over the constant $K$. Isotopy extension
\cite{Palais} supplies local lifts. In a compact lifting problem
subdivide in the homotopy direction and transport the points
using a tubular neighbourhood displacement for each successive
nearby pair of embeddings. The displacement depends on that
pair alone, so it respects the seam. A standard exchange in a
ball above the highest point of the entire loop of embeddings
gives a continuous section. At $K$ it can be joined to the
reference exchange by moving the ball in the complement and
using simple connectivity of ordered point configurations in
a three-ball. Thus the fibre injects on the homotopy groups in
question. The strict side is computed by $X$, and the side
with the distinguished component relaxed by $Y$. The collar
argument proves both assertions about the permissions on small
components in Proposition~\ref{prop:model}.

\subsection{Time and support}

Pull back the endpoint evaluation fibration by $(1,\sigma)$.
Transport along the reference exchange identifies the induced
action with label translation, of order dividing $p$ since the
$p$-fold exchange contracts in a ball. Equivalently use a regular
polygon and an exchange by rotation through $-2\pi/p$ in the
point model. Rotate coordinates by $2\pi t/p$ and precompose
the parametrization of the large circle by the opposite rotation.
This fixes the reference and preserves the parametrized $K$.
For $Z=X,X_0,Y$ and $j\ge2$ the two neighbouring maps of the
long exact sequence are differences $\sigma-1$, yielding
\begin{equation}\label{eq:time}
 0\longrightarrow(\pi_{j+1}Z)_C\longrightarrow
 \pi_j\Gamma_\sigma Z\longrightarrow(\pi_j Z)^C
 \longrightarrow0 .
\end{equation}
The left map inserts a sphere into a time interval. Actual
unfolding of $p$ periods preserves evaluation and sends that
time component to the sum of its translates.

For each label subset $J$ split off the subgroup on $J$ that
dies on every single deletion from $J$, called full support on
$J$. The splitting on the homotopy groups can be made compatible
with deletion and permutation. Compress the ambient space into
a large ball by an embedding isotopic to the identity, fixed on
a smaller ball containing $K$ and all initial points. Add missing
points outside the image. In $Y$ compress the image of $a$ too.
Forgetting the added points gives the identity up to homotopy.
Forgetting an original point commutes with the addition procedure.
Use basepoint paths inside a thickened tree from the initial ball
to the distant points avoiding $K$. Its regular neighbourhood
is a ball, so different choices there induce the same transport.
The outer points can also be exchanged outside the compressed
region. Starting with single labels, restrict to each subset in
increasing order of cardinality and subtract the lift of the
remaining restriction. It has full support on that subset and
does not affect restrictions to subsets not containing it.
The same procedure proves uniqueness. The empty-set groups vanish
in the dimensions used here.

A proper nonempty subset has orbit length $p$. On the sum over
such an orbit the norm from coinvariants projects back to the
chosen representative as the identity, even for torsion
summands. Thus once the evaluation term of \eqref{eq:time} is
zero, the unfolded small deletions remove all proper supports.

\subsection{Full support in the critical dimensions}

Fix a root $r$. Forgetting it is a configuration fibration
\cite{FN} with a section obtained by placing it far away.
For $X_0$ the fibre is homotopy equivalent to a wedge of $p-1$
two-spheres. For $X$ use the coordinates
\begin{equation}\label{eq:covercoords}
 \begin{split}
 W&=X^2+Y^2+Z^2-1+2\mathrm iZ,\qquad
 \zeta=\frac{2(X-\mathrm i Y)}{|W|},\quad
 \theta=\widetilde{\arg}(W)/(2\pi),\\
 (X,Y,Z)&=\frac{(\Re\zeta,-\Im\zeta,\sin 2\pi\theta)}
                   {\sqrt{1+|\zeta|^2}-\cos 2\pi\theta}.
 \end{split}
\end{equation}
Here the three coordinate letters are Cartesian coordinates.
The inverse formula identifies the covering of $M_K$ with
$\R^3\setminus\Z e_3$ and deck translation with addition of
$e_3$. The complement of these locally finite punctures is
simply connected by general position. The covered root fibre
has in addition the punctures at all lifts of the other points.
Small meridians with access paths give a wedge of two-spheres
up to homotopy. Exhaustion by large balls computes its homology
and simple connectivity gives the homotopy equivalence.

The wedge decomposition of homotopy groups \cite{Hilton} assigns
a sphere of dimension $l+1$ to a basic product of length $l$.
For the countable wedge one passes over finite subwedges.
A full-support product must use each of the $p-1$ other labels.
There is no such term in degree $p-1$ and in degree $p$ it uses
each exactly once, with no extra puncture. The only coefficient
groups here are copies of $\Z$. For $X_0$ the root meridians
$b_i=b_{ri}$ give the graded multilinear bracket lattice.
The terminal-letter right combs give an integral basis by
Jacobi and their distinct terminal-word coefficients.
For $X$ each letter also has a sheet choice relative to $r$.
Project a covered configuration $y$ to ordinary distinct points by
\[
                       Q_\la(y)=(y_i+\la_i e_3)_i .
\]
This map takes a meridian to degree one precisely at the matching
relative sheet and otherwise kills it. Hence it selects exactly
the $\la$ term on full support. Changing the common origin
translates all heights together. The full-support groups in
degree $p$ are therefore $T$ and $\Z[\La]\otimes T$.
Forgetting $K$ is augmentation, with an equivariant zero-sheet
section supported in the reference ball.

For $Y$ the projection to $X_0$ has fibre $LV_0$ for
$V_0=\R^3\setminus\{x_i\}$, with a section by a distant constant
map. Evaluation of the free loop also has a constant section.
These give the fibre summands $\pi_j V_0$ and $\pi_{j+1}V_0$.
They can be used compatibly with deletion by contracting $K$
outside the initial ball. Full support now requires $p$ punctures.
At $j=p-1$ all full-support terms vanish. At $j=p$ only
$\pi_{p+1}V_0$ adds a new summand, the graded multilinear
bracket lattice on the $p$ outer-point meridians $a_i$.
The original $T$ splits off, and deleting the large component
projects to it.

Thus the evaluation term vanishes for a family satisfying the
unfolded deletions, by the preceding full-support calculation.
The discussion after \eqref{eq:time} removes the smaller supports.
Deleting the large component on the strict side then gives the
coinvariants of the augmentation ideal tensored with $T$.
The elements $t^\la-1$ for nonzero $\la$ form its position
basis. On the relaxed side the new summand alone remains.

\subsection{The coefficient and sign of the comparison}

For precision, orient $b_{ij}$ by the degree of the normalized
difference of the two points, so $b_{ji}=-b_{ij}$. In the loop
grading all meridians have degree one. Disjoint pairs bracket to
zero by taking meridians in disjoint balls. Moving a small cluster
of two points about a third, with an independent internal
meridian, gives a product extension and hence a vanishing
bracket. In particular, for a new vertex $i$ attached to $j$
away from the root, these relations with $b_l=b_{rl}$ read
\[
 [b_{ij},b_j]=[b_j,b_i],\quad
 [b_{ij},b_i]=-[b_j,b_i],\quad [b_{ij},b_l]=0
                   \quad(l\notin\{i,j,r\}).
\]
An adjoint by this new edge replaces $b_j$ in a word by
$[b_j,b_i]$ with a sign for the length of the preceding prefix.
Multiplying the coefficient by the sign of the permutation
including the root cancels this prefix sign and turns the two
insertions into $ji-ij$, up to the common orientation sign.
For an attachment at $r$, $b_{ir}=-b_i$ compensates for the
one-position shift of insertion. Starting from the edge between
two neighbouring choices of root, the initial reversal is
cancelled by the permutation sign. Moving along the tree proves
root independence. Jacobi moves any chosen seed innermost with
the remaining edges acting successively. A disjoint edge then
gives zero, and a connected addition to a tree introduces just
one new label. This identifies the bracket span with the
growth-tree lattice of Section~\ref{sec:model}.

Include $Y$ in $L\Conf_{P\cup\{*\}}(\R^3)$ by keeping the small
points constant in the large-circle variable. This inclusion
is injective on the homotopy groups at hand. Projection to
$LX_0$ detects the constant base terms, and on the fibre the
claim follows from free-loop evaluation and the section of the
forgetful configuration fibration. In this loop space each
winding acts through a two-sphere class. Pairwise normalized
differences on the torus of the two parameters give its integral
coordinates in $\pi_2\Conf_{P\cup\{*\}}(\R^3)$. A small-small
pair depends on only one parameter and gives zero. The outer-small
degree is the signed linking number, one unit per turn.
As in Section~\ref{sec:real}, position $\la$ corresponds to actual
winding numbers $-\la$ modulo a common shift.

In a loop group model the change of the constant lift $h(u)$
by this action, after subtracting the original class, is the
commutator $g(s)h(u)g(s)^{-1}h(u)^{-1}$. It factors through
$S^1\wedge S^{p-1}$ and gives a Samelson bracket. Orient the
outer summand compatibly with \eqref{eq:covercoords} so that
the contribution of the $j$th sheet is $J_j(v)=[v,a_j]$.
The zero sheet contributes no constant correction. Concatenation
of the winding paths adds these brackets.

For a check on the unit, the same cluster relations give
\[
 [b_i,a_j]=0\quad(j\ne i,r),\qquad
 [b_i,a_i]=[a_i,a_r]=-[b_i,a_r].
\]
Thus $\sum_j J_j=0$. Put $l=p-1$. A terminal-$b_j$ right comb
with preceding letters $b_{i_1},\ldots,b_{i_{l-1}}$, $j\ne r$,
is sent by $J_j$ to
\[
 (-1)^{1+l(l-1)/2}
       [a_j,[a_{i_{l-1}},[\cdots,[a_{i_1},a_r]]]] .
\]
Indeed only the action on $b_j$ survives initially. The next
steps pass the existing letters and replace $a_r$, with signs
$(-1)^{k+1}$ for $1\le k<l$. These outputs traverse the
terminal-$a_r$ basis exactly once. Under the full permutation
sign convention the initial-$j$, terminal-$r$ coefficient
is precisely $v_{[jw]}$ for the corresponding remaining word
$w$, by reading the comb in reverse order. Together with the
sum-zero relation this is $[x_j,v^{(j)}]$ on ordinary words.
We obtain \eqref{eq:Phi} with no additional index. Taking
coinvariants gives the comparison of Proposition~\ref{prop:model}
by Lemma~\ref{lem:free}.

\section{Necessity of the strict angular budget}\label{sec:width}

This appendix proves that the coefficient of a nonzero position
$\la$ belongs to the integral lattice $T_{H_\la}$ in
Proposition~\ref{prop:model}. Together with Section~\ref{sec:real}
it establishes the exact strict endpoint.

\subsection{A sphere in overlapping horizontal bands}

Use $Q_\la$ from Appendix~\ref{sec:topology} on the whole
unfolded family of material points. Net winding over $p$ periods
is zero in the reference component. The functions $\ang_i$ are
time shifts of a single lifted periodic function. For fixed $u$
each label traverses its entire range. In particular every value
lies in $\ang_0(u,0)+[-R,R]$, even though the initial angles of
the labels may be different. In the ordinary configuration space
subtract $\ang_0(u,0)$ from every final coordinate. The heights
now lie in $\la_i+[-R,R]$.

For $R>0$, let $\Delta_0$ be the minimum point separation of this
compact family after projection. Move each height a common
fraction $\epsilon>0$ towards $\la_i$, with $2\epsilon R<\Delta_0$.
All points remain distinct. We have obtained a family in
\[
 U=\{(y_i)\in X_0:y_i\in\R^2\times I_i\},\qquad
             I_i=(\la_i-R,\la_i+R).
\]
Two bands overlap exactly when $|\la_i-\la_j|<2R$. This explains
the strict inequality even at a half-integer budget. At $R=0$
use any sufficiently small positive budget to obtain the same
upper bound with $L=0$.

The space $U$ is simply connected by general position, since it
is an open product of convex sets with codimension-three
diagonals removed. Contract the time loop of the base parameter
in $U$ and extend the homotopy. At each time the resulting map
$f_t:S^{p-1}\to U$ is based. In the iterated loop space
multiply $f_t$ by the reverse of $f_0$ in one suspension
coordinate. Its endpoints are the same backtracking map.
Cap both ends by the same backtracking contraction, obtaining
a sphere $S^p\to U$. Its image in $X_0$ is the time component
selected by $Q_\la$, since the evaluation term in $X_0$ vanishes.
Changing a return path amounts to conjugation in the fundamental
group of the corresponding iterated loop component, which is
abelian. A change of the contraction at the base parameter acts
trivially on pure time components by insertion in disjoint time
intervals. No filling of the initial frame inside $U$ is assumed.

\subsection{The integral cohomology needed for the filtration}

For a subgraph $H$ of the overlap graph remove only its specified
collision diagonals, giving a space $U_H$. Its integral cohomology
is free in even degrees, zero in odd degrees, with a basis of
monomials in normalized-difference two-classes $\omega_{ij}$ for
the forbidden edges. Here is a deletion argument. For $e=ij$ let
$U^-=U_{H-e}$. Its diagonal $D_e$ given by $y_i=y_j$ has trivial
oriented normal bundle of rank three. It has the same type of
description after merging $i,j$, replacing their intervals by
the intersection, combining repeated edges and omitting pairs
that can no longer collide. Induct on the number of constraints,
starting with the contractible product. The Thom sequence gives
\[
 0\to H^{2d}(U^-;\Z)\to H^{2d}(U_H;\Z)
             \xrightarrow{\mathrm{res}_e} H^{2d-2}(D_e;\Z)\to0
\]
and vanishing of the odd groups. Each monomial on $D_e$ lifts
from the corresponding edges on $U^-$. Multiplying such a lift
by $\omega_{ij}$ gives the required residue by the unit degree
on the normal two-sphere. This gives the integral monomial basis
and its dual homology basis. The spaces have finite CW type, for
instance from their semialgebraic descriptions.

For a partition $\Pi$ of the labels let $\rho_\Pi$ push each
block horizontally into a separate vertical tube, leaving heights
fixed. To fix a base configuration with distinct horizontal
projections, first use a plane diffeomorphism to put these finitely
many projections into small disks according to the blocks.
Inside each block use an orientation-preserving embedding of
the plane into its larger disk, fixed on the smaller one, and
undo the preliminary diffeomorphism. Use the same construction
on $U$ and $X_0$. A within-block two-class pulls back to itself
by isotopy. A cross-block class pulls back to zero since the two
points lie in disjoint contractible tubes. Thus a basis monomial
is kept or killed according as all its edges stay inside blocks
or some edge crosses blocks. In $X_0$ the map for a proper split
factors through a product of smaller configuration spaces and
kills every full-support sphere.

\subsection{Connectivity forces the longest filtration}

On based loop homology form the endomorphism
\[
 \mathcal P=\sum_\Pi(-1)^{|\Pi|-1}(|\Pi|-1)!
                               (\Omega\rho_\Pi)_* .
\]
Use the natural Adams cobar construction for simply connected
spaces \cite{Rivera}, on a functorial 1-reduced chain model.
The decreasing filtration by tensor length at least $l$ is finite
in every total degree since each desuspended factor has positive
degree. The preceding freeness gives
$E^1=T_\Z(s^{-1}\widetilde H_*(U;\Z))$, where $s^{-1}$ denotes
desuspension. On a dual monomial tensor, $\mathcal P$ on $E^1$
keeps only the terms whose union of edges is connected on all
labels. This is the partition-lattice inversion formula, summing
the displayed coefficients over the coarsenings of the component
partition.

Write $d_0=p-1$. In total degree $d_0$ a tensor of $l$ factors
using $b$ edges has
\[
                d_0=2b-l,\qquad l\le b,\qquad
                b\ge p-1\quad\text{if connected}.
\]
Thus the connected part can occur only at $l=b=d_0$. On smaller
lengths in that total degree $\mathcal P$ acts by zero on the
first page and hence on each successive subquotient. Each
application raises the filtration until the longest term is
reached. In particular $\mathcal P^{d_0}$ sends all these
classes to filtration $d_0$. This term is generated by products
of the degree-one loop classes of the allowed edge meridians.
The reduced coproduct of the corresponding degree-two chains
in the 1-reduced model is zero. Incoming differentials can only
impose relations on these generators.

Apply this argument to the loop Hurewicz image of the sphere
constructed above. After inclusion into $X_0$, every proper
split kills it and the one-block term fixes it. Thus its image
is an integral sum of products of the allowed edge meridians.
This conclusion uses no collapse assumption on the spectral
sequence.

\subsection{Primitives without division by two}

Inside $H_*(\Omega X_0;\Q)$ let $B$ be the integral algebra
generated by the allowed degree-one primitives. Let $D'$ be
the graded subgroup generated from them by integral linear
combinations, graded brackets and squares of odd homogeneous
elements. Such squares are primitive by cancellation of the
two cross terms. In each degree $D'$ is finite free, as it
lies in the integral span of finitely many products in that
degree. Extend its homogeneous integral basis to a rational
basis of the primitives. The Milnor--Moore theorem \cite{MM}
and graded Poincar\'e--Birkhoff--Witt theorem give rational
independence of ordered monomials with each odd basis element
used at most once. The monomials formed from the basis of $D'$
span $B$ integrally. To straighten, interchange neighbours at
the cost of an integral bracket and replace repeated odd basis
elements by their squares in $D'$. Induct on length and then
inversion number. Comparison with the rational basis proves
\[
             B\cap\operatorname{Prim}H_*(\Omega X_0;\Q)=D'.
\]
This retains the square $x^2$ itself, even when $[x,x]=2x^2$.

Apply $\mathcal P$ again in $X_0$. On edge expressions it
removes any term whose edges fail to connect all labels.
Expand squares of sums using
$(x+y)^2=x^2+[x,y]+y^2$ in odd degree. With only $p-1$ edges,
a connected term must be a tree without any repeated edge.
Every remaining square has a repetition and drops out.
We are left with an integer combination of the allowed tree
brackets. The full-support lattice in $X_0$ injects into
rational loop homology by the root-fibre calculation and the
rational primitive theorem, or by the terminal-word coordinates
in the wedge model. Hence the equality holds in $T$ integrally.
The coefficient at $\la$ belongs to $T_{H_\la}$, completing the
proof of Proposition~\ref{prop:model}.

\section{Dimension bounds beyond the four-block quotient}\label{sec:bounds}

Here we return to $s>5$ and $B=M(s)$. These estimates are for
the dimension of the correction, which can be smaller than the
dimension of the ambient Tate group. They do not require that
the correction be nonzero.

\subsection{A bound for all pairs}

Let $\Lie_b(V)$ denote the degree-$b$ part of the free Lie
algebra on a rational vector space $V$. Taking the logarithm
of the trace series of the tensor algebra in its PBW filtration,
then applying M\"obius inversion, gives
\begin{equation}\label{eq:Witt}
 \Tr(g|\Lie_b(V))=\frac1b\sum_{d\mid b}
         \mu(d)\big(\Tr(g^d|V)\big)^{b/d}.
\end{equation}
Indeed the logarithm on the tensor side has coefficient
$(\Tr g)^b/b$. On the symmetric-algebra side it has coefficient
$\sum_{d\mid b}\Tr(g^d|\Lie_{b/d}(V))/d$, which gives the formula.
Insert $g=\operatorname{diag}(t_i)\tau$ for a permutation $\tau$
and take the coefficient of $\prod_i t_i$. The resulting trace
on the multilinear Lie lattice is zero except when all cycles
of $\tau$ have the same length. For a prime $p$ its two nonzero
values are $(p-1)!$ at the identity and $-1$ at a $p$-cycle.
The latter fixes no proper nonempty subset. Averaging over all
permutations yields
\[
             \rk K_i(F_P)=\frac1p\binom pi,\qquad 1\le i<p.
\]
Over $\Q$ the deletion complex is exact and its end terms vanish.
Successive subtraction of ranks, or Pascal's identity, gives
\[
 \rk\ker(d|K_k(F_P))=\frac{\binom{p-1}k-(-1)^k}{p}.
\]
Apply \eqref{eq:pairbound} and sum the even indices from $4$
through $p-3$. The omitted endpoint contributions are zero and
the $k=2$ term is excluded by Proposition~\ref{prop:tests}.
Thus
\begin{equation}\label{eq:exp}
                      e\le\frac{2^{p-1}-(p-1)^2}{2p}.
\end{equation}

\subsection{Bounded ratios}

For a fixed $s_0>5$ put $a=\lceil s_0/2\rceil$ and denote
derived terms by $F^{(0)}=F$ and
$F^{(j+1)}=[F^{(j)},F^{(j)}]$. For $5<s\le s_0$,
\begin{equation}\label{eq:derived}
                       F^{(a)}_P\subseteq M(s).
\end{equation}
To see this, write a generating term as $[U,V]$ with children
of complete binary depth $a-1$ and arbitrary disjoint Lie
monomials at the leaves. A depth-$j$ tree can occupy layers
$0,\ldots,j$, its left child on $0,\ldots,j-1$ and its right
child on $1,\ldots,j$. Either endpoint can be retained by
induction, joining the corresponding two child endpoints.
A leaf is placed in one layer. Put the two halves in consecutive
groups of $a$ layers, using heights $\lfloor mt/(2a)\rfloor$.
The middle and wrap bridges cost at most $\lceil m/(2a)\rceil\le L$.
Lowering $V$ by $m$ gives the two lifts of $\cyc(UV)$ as before,
with moment $[U,V]$. This proves \eqref{eq:derived}.

After choosing sections in Lemma~\ref{lem:blocks}, further
derived brackets act on the outer block names. Induction on
the smaller number of block names shows that successive derived
quotients on multilinear supports are torsion free. Proper-block
sections may be averaged over internal permutations over $\Oc$.
For $a\ge2$ the term $F^{(a)}_P$ is free over $\Oc C$ by
transport on partition orbits. The lifting argument of
\eqref{eq:tateQ} allows us to use $M(s)/F^{(a)}_P$ in the
Tate group. The intermediate exterior functors are exact directly
on this quotient.

For a derived quotient $F^{(j)}/F^{(j+1)}$ let $w_{j,n,i}$ be
the dimension over $\Q$ of its multilinear component on $n$
labels tensored with $\bigwedge^i\Q^n$ and taken modulo
$\sym_n$. Define $W_j(z,t)=\sum w_{j,n,i}z^nt^i$. The recursive
block decomposition gives
\[
 \begin{aligned}
 W_0(z,t)&=z(1+t),\\
 P_j(z,t)&=\prod_{n\ge1,\ i\ {\rm even}}(1-z^nt^i)^{-w_{j,n,i}}
            \prod_{n\ge1,\ i\ {\rm odd}}(1+z^nt^i)^{w_{j,n,i}},\\
 W_{j+1}(z,t)&=1+(W_j(z,t)-1)P_j(z,t).
 \end{aligned}
\]
Here $P_j(z,t)$ denotes the indicated formal product.
Interchanging two blocks of mark counts $i,i'$ contributes
$(-1)^{ii'}$. Even basis types may be repeated, and odd ones
occur at most once. This gives the unordered product $P_j$.
Choosing one distinguished block gives $W_jP_j$. Removing
$P_j-1$ subtracts the trivial component on nonempty collections
and retains the augmentation kernel. This proves the recurrence.

Each retained test uses a distinct exterior degree, so the total
ranks in the ambient derived quotients give
\[
             e\le [z^p]\sum_{j=2}^{a-1}W_j(z,1).
\]
For $0<r<1$ the bound
$\log P_j(r,1)\le W_j(r,1)/(1-r)$ proves convergence at $r$
by induction. Bound the coefficient by $r^{-p}$ times the
value at $r$, take the upper limit in $p$ and then let $r$
increase to one. This proves
\[
             \sup_{5<s\le s_0}\log(1+e(p,s))=o(p).
\]
Here $e(p,s)$ denotes the fixed-cell dimension for that ratio
when such cells exist. The absence of fixed cells gives zero.

\subsection{A fixed exterior degree}

Write $e_k^\pm$ for the actual dimensions at $t^{\pm k/2}$ and
$b_*=\max(4,\lceil s/2\rceil)$. We use zero for out-of-range
binomial coefficients. For $4\le k\le p-3$ even,
\begin{equation}\label{eq:fixed1}
 e_k^-+e_k^+\le
 \sum_{b=b_*}^{\min(k,(p-1)/2)}
 \frac1b\binom{p-b-1}{b-1}\binom{b-1}{k-b}.
\end{equation}
For any fixed even $k\ge4$ and fixed $a_0\ge5$ there exist
$\eta>0$ and $p_0$ such that on $a_0<s\le a_0+\eta$ with
$p>p_0$,
\begin{equation}\label{eq:fixed2}
       e_k^-=0,\qquad
       e_k^+\le\sum_{b=b_*}^{k-1}
       \frac1b\binom{p-b-1}{b-1}\binom{b-2}{k-b-1}
       =O_k(p^{k-2}).
\end{equation}

For the first assertion use Proposition~\ref{prop:cuts} and
filter by the number of blocks as in \eqref{eq:blocks}. On $b$
blocks, keep the full outer $\Lie(\{1,\ldots,b\})\otimes\sgn$.
The inner readings of \eqref{eq:local} have $b$ obligatory
marks and exterior degree $k-b$. The deletion kernel has rank
$\binom{b-1}{k-b}$ before tensoring with the outer representation.
There are $\binom{p-b-1}{b-1}$ ordered length vectors.
A nonidentity permutation fixing a vector of lengths cannot
have all cycles of the same length $d>1$, since $d$ would
divide $p$ and $b<p$. Thus \eqref{eq:Witt} kills its outer
trace. The identity contributes $(b-1)!/b!=1/b$ after averaging.
Now use \eqref{eq:pairbound}.

For the second assertion, on auxiliary supports set
\[
       M_{n,b}=M_n(s)\cap(\Gamma_b)_{[n]},\qquad
       B_{n,b}=M_{n,b}/M_{n,b+1}.
\]
These are the actual graded images. For each $4\le b\le k+1$
repeat the construction of Section~\ref{sec:finite} over
$\Z[1/b!]$ with $b$ variables, the full outer Lie representation
and the same sign rule. Substitution preserves the filtration
and acts only on the inner factors. The first $b$ power sums have
the same null homotopies. The finite generation and integer
torsion arguments give zero ordinary homology and primitive
column images on every one of these finitely many graded pieces
in a common right-hand interval for sufficiently large $p$.

To pass back to the actual filtered lattice use exactness in
degrees $k-1,k,k+1$. Project a closed element to the first
graded piece, solve its boundary equation there, lift the solution
and subtract its boundary. The result lies in the next filtration
term. More than $k$ blocks contribute nothing in degree $k$.
For primitivity in degrees $k,k+1$, exactness also preserves the
intersections defining the filtration, by writing each as the
kernel of a difference map. When $p$ times an ambient vector
belongs to the actual lattice, lift an actual vector with its
first graded coordinate using primitivity there, subtract and
continue. This proves primitivity in the two required degrees.

In the ambient $b$-block term the simultaneous kernel modulo $p$
has exterior part $n\wedge\bigwedge^{k-b-1} A_b$ where $n$ is
the nonzero vector of lengths modulo $p$ and $A_b$ is the
augmentation space on the block names. Its dimension is
$\binom{b-2}{k-b-1}$. As in \eqref{eq:W6}, lift $n$ by
$n-(p/b)\one$ and average using the same trace calculation.
This proves \eqref{eq:fixed2}. When $b_*>k$ the two tests
vanish directly because $K_k=0$ and $\delta d=p$ on the
next signed kernel. No assertion in \eqref{eq:fixed2} is
uniform for indices growing with $p$.

\section{A lower bound for the cost of an open chain}\label{sec:cost}

A restriction on the number of labels can rule out the source of
a correction even when the target is large. Here the question is
whether an integral kernel is zero. We may work over $\Q$ because
the kernel is a subgroup of a free lattice. This use of rational
coefficients does not determine any index.

For positive integers $l,h,r$ define $b(0)=0$ and let $b(n)$ be
the maximum of the following entries for which the indicated indices exist.
\begin{equation}\label{eq:cost}
 \begin{aligned}
 &2n,\\
 &b(a)+b(n-a) &&(0<a<n),\\
 &b(l)+b(h)+b(r)+8+\min\{l,b(h),r\} &&(l+h+r+4=n).
 \end{aligned}
\end{equation}
The two conclusions we will need are
\begin{align}
 qn<b(n),\quad d=\lfloor p/q\rfloor\ge8,\quad
 n=\lfloor d/4\rfloor-1
      &\quad\Longrightarrow\quad R_1=0,\label{eq:sourceb}\\
 \liminf_{p\to\infty}\frac{q}{\log_2p}&\ \ge\ \frac12
       \quad\text{along any sequence with }R_1\ne0.\label{eq:lowerq}
\end{align}
Here $q>0$. Both apply to every nonzero slope by relabelling.
This appendix proves the cost estimate. Appendix~\ref{sec:circle}
makes the passage back to the circular geometry.

\subsection{Free letters at the ends of a subinterval}

Take a chain of layers $0,\ldots,n+1$ with independent alphabets
$X_i$. In this appendix and the next two, write $U$ for a universal
enveloping algebra and $\mathcal L$ for the free Lie functor.
Use alphabets of formal adjoints defined by
\[
 \begin{aligned}
 A_i&=X_i\sqcup L_i^{\rm ext},&
 B_i&=X_i\sqcup R_i^{\rm ext},\\
 L_i^{\rm ext}&=\ad_{A_{i-1}^+} B_i,&
 R_i^{\rm ext}&=\ad_{B_{i+1}^+} A_i,\\
 E_i&=\mathcal L(X_i\sqcup L_i^{\rm ext}\sqcup R_i^{\rm ext}),&
 V_i&=\mathcal L(A_i\sqcup B_{i+1}).
 \end{aligned}
\]
The two outside sets $L_0^{\rm ext},R_{n+1}^{\rm ext}$ are empty.
A plus denotes a nonempty string of adjoint actions read from
outside to inside. The construction is recursive in total degree
in original letters. Each formal letter uses an original letter in
its own layer, called its head layer, and visits a connected
interval of layers.

In $\mathcal L(A\sqcup B)$ the ideal generated by $B$ is free
on $\ad_{A^*}B$, with the empty prefix allowed. For an inverse
description, let each letter in $A$ prepend itself to these
generators, extend by derivations and form the semidirect product
with $\mathcal L(A)$. Thus $E_i,E_{i+1}$ embed in $V_i$ as
the ideals generated by $A_i,B_{i+1}$, respectively. Viewed
inside $E_i$, the intersection with the left neighbour is the
ideal containing a letter of $L_i^{\rm ext}$, and that with the
right neighbour is the ideal containing a letter of $R_i^{\rm ext}$.

Amalgamating along the intermediate $E_i$ gives on $[a,b]$
\begin{equation}\label{eq:gab}
 G_{ab}=\mathcal L(A_a\sqcup X_{a+1}\sqcup\cdots
                             \sqcup X_{b-1}\sqcup B_b),\qquad a<b .
\end{equation}
Indeed one substitutes internal adjoint letters in increasing
degree, and the displayed generators give the inverse. We
recall the embedding argument to specify the intersection
property used below. For a free product amalgamated over a Lie
subalgebra $J$, choose bases of complements on the two sides
and put the same basis of $J$ last on each side. In the
enveloping algebra the normal words consist of alternating,
ordered, nonempty complement blocks and a common ordered tail,
with zero blocks allowed. Rewriting an inverted pair on one
side by $xy=yx+[x,y]$ decreases length or the inversion count.
Overlaps of two rewrites are resolved on one side by the
Poincar\'e--Birkhoff--Witt theorem (PBW). Indeed a middle
complement letter fixes the side, and a middle common letter
in an overlap requires the preceding letter to be common too.
This gives the asserted basis, hence both embeddings and
intersection exactly $J$. In particular an element in both
$E_a$ and $E_b$ lies in each intermediate $E_i$.

\subsection{Visible and hidden labels}

Call a nonzero homogeneous element of $E_0\cap E_{n+1}$ a
crossing if no original label is used twice. Let $c(n)$ be
the minimum number of internal labels in a crossing, allowing
arbitrary independent endpoint alphabets free of charge.
One can build a crossing by recursively bracketing two
crossings on overlapping intervals with disjoint letters,
using the left and right ideals to retain either end. Equivalently,
the complete binary tree construction of \eqref{eq:derived}
supplies a finite example. We have $c(0)=0$. At an interior
layer $i$ every surviving tensor word on the generators of $E_i$
has both a left and a right external letter. Hence $c(n)\ge2n$.

When \eqref{eq:gab} is used to shorten an interval, grade anew by
the independent letters $A_a,B_b$ and the interior $X_i$.
Every generator of each $E_i$ in the interval is homogeneous in
this grading. Any nonzero component is still in the two endpoint
algebras. Moreover, if a nonzero word on the generators of some
$E_i$ uses a specified endpoint letter after substitution, the
group of terms of that multidegree is nonzero. The words on the
free generators are independent and $U(E_i)$ embeds in
$U(G_{ab})$. Thus a label inside such an endpoint letter can be
counted separately from the remaining visible letters.

In particular every $v$ consecutive internal layers cost at least
$c(v)$ visible letters after cutting at their neighbours. This
gives $c(v+w)\ge c(v)+c(w)$. If an endpoint letter contains a
label from each of those $v$ layers the cost is at least
$c(v)+v$. For a longer interval first fix a nonzero component
that uses this endpoint letter. Cut again around the $v$ layers
treating the first pair of endpoint alphabets as independent.
The second count still requires $c(v)$ visible letters.
Multilinearity makes these disjoint from the hidden labels.

\subsection{The extra term in the recurrence}

Take $n=l+h+r+4$, $i=l+1$, $j=i+h+1$ and $t=n$. The three
interior intervals are
\[
 D_L=[1,i-1],\qquad D_M=[i+1,j-1],\qquad D_R=[j+2,t-1].
\]
Let $|Y|_D$ count the original letters in $D$ of a crossing $Y$.
Suppose
\begin{equation}\label{eq:lean}
           |Y|_{D_L}<c(l)+l,\qquad |Y|_{D_R}<c(r)+r .
\end{equation}
We prove $|Y|_{D_M}\ge 2c(h)$. The remaining four layers
$i,j,j+1,t$ cost at least eight. If either inequality fails, the
corresponding outer interval already supplies the extra term
in \eqref{eq:cost} with $c$ in place of $b$.

Fix a used letter $a\in A_0$. For $u=i,j,j+1$, no used $B_u$
letter of $G_{0u}$ can contain $a$. Its contents would hide a
label in every layer of $D_L$. Thus a generator of $E_u$
containing $a$ must be in $L_u^{\rm ext}\subset A_u$.
Similarly for $u=j,j+1$, a used $A_u$ letter in $G_{u,n+1}$
cannot contain a label of layer $t$, by the second inequality
in \eqref{eq:lean}. These restrictions hold for every surviving
word by the homogeneous grouping argument above.

For a tensor word write $\partial_\lambda$ for retaining just
the words ending in $\lambda$ and removing that letter. Thus
$\partial_\lambda(PQ)=P\partial_\lambda Q$ when $Q$ has no
constant term. In the generators of $E_u$ write
\[
             Y=\sum_\lambda u_{u,\lambda}\lambda,\qquad
 \mathcal Z_u=\{\lambda:u_{u,\lambda}\ne0,\ \lambda
                                      \text{ contains }a\}.
\]
This set is nonempty. In any nonzero generator multidegree, the
right combs with the unique letter containing $a$ fixed at the
end are separated by their terminal words. For $u=i,j$ such
a terminal letter $\lambda$ is an independent $A_u$ letter of
$G_{uv}$, $v>u$. No other used generator on the left can contain
it, since that generator would also contain $a$ and be another
independent $A_u$ letter. Taking the coefficient in this alphabet
gives
\begin{equation}\label{eq:terminal}
        u_{u,\lambda}=\sum_{\mu\in\mathcal Z_v}
                 u_{v,\mu}\,\partial_\lambda\mu .
\end{equation}
One can also use an intermediate $E_v$ on the right in a
longer interval. We use three instances.
\begin{enumerate}
\item For $(u,v)=(i,j)$ the rightmost factor uses no layer-$t$
letter.
\item For $(j,j+1)$ work in $G_{jt}$. The letter
$\mu\in L_{j+1}^{\rm ext}$ has length at least two there.
Its terminal removal has positive length if nonzero and uses
no $B_t$. No word in $u_{j,\lambda}$ ends in $B_t$.
\item For $(j,t)$ every $E_t$ word of $Y$ has at least two
generators. Consequently $u_{j,\lambda}\in U(E_t)^+U(G_{jt})$,
where $+$ now denotes the augmentation ideal.
\end{enumerate}

For Lie subalgebras $P',Q'$ in an ambient algebra, order a
homogeneous basis by first taking $P'\cap Q'$, then a complement
in $Q'$, a complement in $P'$ and finally the rest. PBW gives
unique coefficients in $z=\sum_D z_D D$, where $z_D\in U(Q')$
and $D$ is a monomial in the remaining basis. Coefficient
extraction is left $U(Q')$-linear. For $z\in U(P')$ each
coefficient is in $U(P'\cap Q')$ and the tail uses only the
complement in $P'$.

First take $P'=E_i,Q'=E_j$ in $G_{ij}$ and let $J=E_i\cap E_j$.
Select any nonzero coefficient $v$ of $u_{i,\lambda}$ for
$\lambda\in\mathcal Z_i$, allowing the empty tail. Equation
\eqref{eq:terminal} gives
\[
         0\ne v\in U(J),\qquad
         v=\sum_{\mu\in\mathcal Z_j}u_{j,\mu}w_\mu,\qquad
         w_\mu\in U(E_j).
\]
Each $w_\mu$ is free of layer-$t$ labels since its multidegree
is bounded by that of $\partial_\lambda\mu$. View $J$ in
$G_{jt}$ through $E_j$. The preceding three instances show that
$v\in U(E_t)^+U(G_{jt})$ and that no word of $v$ ends in $B_t$,
even if a $w_\mu$ is constant.

We claim $v\notin U(E_t)$. In a free algebra on $D'\sqcup B$,
let $I$ be the Lie ideal generated by $B$. Projection to words
ending in $B$ is injective on $U(I)^+$. Indeed in a product
of generators $\ad_{(D')^*}B$ compare the complete strings of
types lexicographically with $D'<B$. Only for identical type
strings do we break ties by comparing labels lexicographically.
The unique smallest word puts each prefix wholly before its own
$B$ and has coefficient one. Cutting after each $B$ recovers the
product. Thus the smallest of these words in a nonzero combination
survives. In $G_{jt}$ use $B=B_t$.
Every generator of $E_t$ belongs to $I$, proving the claim.

Now take $P'=J,Q'=E_t$ in $G_{jt}$. There is a nonempty tail
with nonzero coefficient because $v\notin U(E_t)$. Every
coefficient has zero constant term because $v$ has a positive
left factor in $U(E_t)$. Thus a single nonzero PBW monomial
contains both a basis letter of $J$ in the complement and a
basis letter of $J\cap E_t$. Both cross $[i,j]$, and they have
disjoint supports since all original degrees are at most one.
Each costs $c(h)$ in $D_M$. This proves the asserted double
count and hence $c(n)\ge b(n)$ by induction.

\subsection{The logarithmic constant}

Taking three equal intervals gives
$b(3l+4)\ge3b(l)+8+l$. For $N_a=3^{a+1}-2$ iteration gives
\[
 b(N_a)-2N_a\ge\sum_{u=0}^{a-1}3^{a-1-u}N_u=(a-1)3^a+1.
\]
Cutting an arbitrary long interval into pieces of fixed length
$N_a$ and a remainder gives $\liminf b(n)/n\ge b(N_a)/N_a$.
Thus $b(n)/n\to\infty$.

Fix $0<\theta<1/3$, take $h=\lfloor\theta n\rfloor$ and split
$n-4-h$ as evenly as possible. For large $n$ we have
$b(h)\ge\min(l,r)$, so the gain is at least
$(1-\theta)n/2-O(1)$. Counting all three intervals with
multiplicity, we have
\[
 \begin{aligned}
 n\log_2n-\sum_{x=l,h,r}x\log_2 x&=nH_\theta+O(\log n),\\
 H_\theta&=-\theta\log_2\theta
          -(1-\theta)\log_2((1-\theta)/2).
 \end{aligned}
\]
For $A<(1-\theta)/(2H_\theta)$, choose $B\ge0$ to cover the
initial range. Induction gives $b(n)\ge An\log_2n-Bn$, since
the gain pays for the logarithmic difference and the linear
terms leave $4B$. Letting $\theta$ decrease to zero gives
\begin{equation}\label{eq:blog}
        c(n)\ge b(n)\ge(\tfrac12-o(1))n\log_2 n.
\end{equation}

\section{From a chain to a circle}\label{sec:circle}

\subsection{Four arcs suffice}

First use $d$ cyclic layers with unit allowed steps and fill in
all edges within a layer and between neighbouring layers. The
gain remembers the crossing of the seam. Define $A_i,B_i,E_i,V_i$
as in Appendix~\ref{sec:cost}, with indices now cyclic. Formal
letters are still recursive by total degree. An open arc uses
\eqref{eq:gab} with independent endpoint letters, including those
arriving from outside the arc. On the whole circle amalgamating
all $V_i$ returns the free Lie algebra on the original letters. In fact,
each extra letter is eliminated by its defining adjoint of
lower-degree letters, with the original letters giving the
inverse map.

Suppose the circle is divided into four successive arcs, each
containing a subarc across which the endpoint intersection is
zero in all degrees with no repeated original label. By the
intersection property of \eqref{eq:gab}, each full arc has the
same vanishing. Choose opposite division points $a,b$. On each
half let $z$ be the intermediate division point. When joining
at $E_z$, the two endpoint subalgebras $E_a,E_b$ each meet
$E_z$ trivially. Choose the complement bases in the amalgamation
argument to include bases of these endpoint subalgebras.
Alternating blocks then show that $E_a*E_b$ embeds in this
half, where $*$ denotes a free Lie product. Joining both halves
along this same free product embeds each half in the full circle.

Here all of these injections are needed only in the degrees
under consideration. One may first factor each algebra by all
multidegrees with some label repeated, form the indicated free
products and then discard excess degrees again. The amalgamation
maps on retained degrees are unchanged. This follows from the
universal property since each discarded generator of the ideal
already has excess degree, and brackets cannot decrease any
label count. The PBW argument therefore applies with the stated
intersection hypothesis.

Open a cyclic tree at a root inside one half, with the two
neighbour layers of the root also in that half. Fix its lifted
height. For a retained representative in a layer, its branch
lies in that $E_i$ by induction. Adjacent representatives are
bracketed in the intervening $V_i$, where the ideal of either
retained representative contains the result. A join within a
layer stays in $E_i$. At the root, the other branches enter
from its own or its two neighbouring layers, by the reopening
argument in Section~\ref{sec:blocks}.

There is a finer grading on this half. Choose consecutive
integer heights for its layers. Give each endpoint letter its
head height and recursively assign the heights of its internal
labels, moving one unit on each oriented layer edge and none
within a layer. Every substitution of an external letter
preserves the resulting multiset of pairs (label, height).
In particular a branch entered at a specified height has the
heights obtained by integrating its tree edges, including any
moves outside the half. Fixing the root height removes the
common translation. Different potentials have different
height degrees. If the sum of opened directions vanishes on the
original letters, injectivity of the half gives zero there,
and the grading gives zero separately for each lift. Opening
is injective, so the relation group vanishes over $\Q$ and
hence over $\Z$.

\subsection{The fixed graph and arbitrary graphs}

For slope one take $d=\lfloor p/q\rfloor$ consecutive groups,
each of $q$ labels, and put the excess in group zero. Every
original short pair is in the same group or in neighbouring
groups, and the seam gain is unchanged. Completing these pairs
to the unit-step model keeps the original potentials distinct.
From group zero divide the circle into four arcs of lengths at
least $\lfloor d/4\rfloor$. Each has $n=\lfloor d/4\rfloor-1$
consecutive interior layers of size $q$ away from group zero.
If $qn<b(n)$, \eqref{eq:cost} excludes a crossing in each arc.
This proves \eqref{eq:sourceb}. Along a sequence with nonzero
source and bounded $q/\log_2p$ one has $d\to\infty$ and
$\log_2 n\sim\log_2p$. Use $q\ge b(n)/n$ and \eqref{eq:blog}.
Any finite lower limit is approached on such a subsequence,
proving \eqref{eq:lowerq}.

For any admissible unbalanced graph let $d=\lfloor s\rfloor$.
The difference constraints in Section~\ref{sec:graphs} have
an integral solution with modulus $d$ and budget one.
Reduction to the $d$ layers changes each potential by the same
reference shift. An unbalanced cycle winds nontrivially and
visits all layers. For $k\ge1$ cut out $\lfloor d/(k+1)\rfloor$
successive arcs of length $k+1$. Their interiors are disjoint.
If four of them each have fewer than $b(k)$ internal labels,
extend them across the remaining gaps to obtain the preceding
four-arc decomposition. Hence
\begin{equation}\label{eq:allcost}
 R_H\ne0\quad\Longrightarrow\quad
           p\ge\left(\left\lfloor\frac d{k+1}\right\rfloor-3\right)b(k).
\end{equation}
Choose $k=\lfloor d/\log_2 d\rfloor$ as $d$ grows. Then
$p\ge(\tfrac12-o(1))d\log_2 d$. Since a nonzero simple cycle
has length at most $p$, $d\le p$. On subsequences with
$d\ge p/\log_2p$ one has $\log d\sim\log p$. The smaller
values of $d$ already satisfy the upper estimate below.

\subsection{Relation with the coverage threshold}\label{sec:coverage}

To specify the meaning of the upper estimate, put
\[
 \begin{aligned}
 \kappa(p)&=\max\{a+b+2:a,b\in\Z_{\ge1},\ 2^a+2^b\le p\},\\
 \beta(H)&=\min_{\eps(Z)\ne0}|Z|/|\eps(Z)|,\\
 \gamma(p)&=\max\big(\{\kappa(p)\}\cup
                       \{\beta(H): R_H\ne0\}\big).
 \end{aligned}
\]
In the last line take connected unbalanced gain graphs on $P$ as
in Section~\ref{sec:graphs}, and in the middle line take simple
cycles. There are only finitely many possibilities. The binary
term is $O(\log p)$. Equation~\eqref{eq:allcost} yields
\begin{equation}\label{eq:gamma}
                  \gamma(p)\le(2+o(1))\,p/\log_2p .
\end{equation}
We recall the connection between this definition and the original
observations. If $m>\gamma(p)L$, then $m>4L$ and all gains are
unique. Any nonzero kernel element unfolds to a nonzero table
away from the origin by \eqref{eq:geom}. At some residue its
distinct actual lifts would give a nonzero relation, contrary to
the definition. This uses the entire unfolded cell even when
the residue is fixed.

For $m\le\kappa(p)L$ use complete binary trees of depths $a,b$
attaining the maximum. Put the first tree in layers $0,\ldots,a$
and the second in layers $a+1,\ldots,a+b+1$ by the construction
of \eqref{eq:derived}. Attach excess labels at a layer-zero
leaf. Heights are $\lfloor mj/\kappa(p)\rfloor$. As in that
construction join at the two inner ends and then at the outer
ends after lowering the second tree by $m$. Their cyclic direction
$v$ is identical and nonzero. A sibling pair at the leaves
must be adjacent in every supporting cyclic word. Choose a
nonzero word and a $p$-cycle that sends this pair to two
nonadjacent letters of the word. Such a cycle is obtained by
extending two disjoint directed edges on four distinct letters,
choosing the latter pair among the other $p-2$ letters.
Conjugate this cycle to $\sigma$ by relabelling the input.
Then $Sv\ne v$. For the proper nonempty set $B$ of labels in the
second tree, $\sum_{i\in B}S^{-i}$ is invertible on the rational
nontrivial part of $T$ because its polynomial cannot be a multiple of
$1+X+\cdots+X^{p-1}$ after reduction to degrees $0,\ldots,p-1$.
Thus the two positions give a permanent difference by the
formula in Proposition~\ref{prop:model}.

For completeness, suppose $\gamma(p)>\kappa(p)$ and take a graph
attaining this maximum. Then $\beta(H)>5$ for $p\ge7$ since
$\kappa(p)\ge5$. For $p=5$ the only possible larger ratio
would be five. We include the argument at five as well. Among nonzero relations choose one
with smallest support in the potentials. If $X_H(f)=0$,
Lemma~\ref{lem:free} implies $\sum k_i f_k=0$ for every $i$
when $k_0=0$. Choose a nonconstant coordinate on the support
and replace each $f_k$ by $(k_i-\min k_i)f_k$. This is a
nonzero relation of smaller support, a contradiction. Write
$X=X_H(f)\ne0$.

For $\beta(H)>5$ we have $X\in(\Gamma_4)_P$.
At the five-site exception the graph must be the five-cycle,
with one label at each site. More generally, at $m=5,\ell=1$
the coverage proof of \eqref{eq:cover} already requires at least
three marks. Hence $X\in(\Gamma_3)_P$, which vanishes for
$p=5$. In particular in all possible cases $DX=0$, where $D$
is the first-letter sum.

We explain why some $p$-cycle has nonzero norm on $X$.
Over $\mathbb C$ let $V$ be the standard augmentation representation
of $\sym_P$. The exterior powers $W_j=\bigwedge^j V$,
$0\le j\le p-1$, are distinct irreducibles. Indeed
$\bigwedge^j\mathbb C^P=W_j\oplus W_{j-1}$ in intermediate
degrees. An equivariant matrix on oriented subsets can be
nonzero only when neither subset has two letters outside the
other, by transposing those letters. For equal sizes there are
at most two orbits of pairs and hence the endomorphism dimension
is at most two. This proves irreducibility and distinction of
the two summands, and degrees differing by at least two have
no intertwiners by the same transposition argument.

On a $p$-cycle the trace of $W_j$ is $(-1)^j$, by the exterior
decomposition. The sum of their squared characters is already
the centralizer order $p$, so every other irreducible has trace
zero there. For an irreducible $U$ the dimension fixed by $C$
is $(\dim U+(p-1)\chi_U(\sigma))/p$. Only $V$ and
$V\otimes\sgn$ have zero fixed dimension. The intersection of
the kernels of all cycle norms is a subrepresentation, so only
these two types can occur in it. Fixing the terminal letter
gives the regular representation on restriction of $F_P$ to
$\sym_{p-1}$. The trivial and sign lines there each have
multiplicity one. Thus each of the two types occurs at most
once, and $D$ detects the first.

To exclude the remaining type, realize $H$ with modulus five
and budget one as before. Order the five nonempty layers by
$0,2,4,1,3$, with arbitrary orders inside the layers. A spanning
tree must use at least four of the five neighbour-layer pairs.
After a cyclic change of layer numbers it uses pairs $01,23$.
Their chords cross in the displayed order, whereas successive
growth inserts a letter beside its old endpoint and cannot
create a crossing of tree edges. Thus $X$ is zero on every
rotation of this order. A nonzero rational vector in a single
copy of $V\otimes\sgn$ spans that copy under the cycle of this
order by irreducibility of the prime cyclotomic polynomial.
The copy is defined over $\Q$ by multiplicity one and its
rational character. A coefficient functional would vanish on
this whole copy, then by permutation so would all coefficient
functionals. This is impossible.

Conjugating a detecting cycle to $\sigma$ therefore produces
an input with the original time seam and nonzero norm. For
$\kappa(p)L<m\le\gamma(p)L$ solve the difference inequalities
at $m,L$, and take the relabelled combination of $b_{y+mk}(f_k)$.
Its folded sum is zero before unfolding and its relaxed norm
is $m$ times the detecting norm, up to the same relabelling.
This proves that strict recovery and recovery of permanent
differences have the same threshold
\[
                  m_{\rm full}=\lfloor\gamma(p)L\rfloor+1 .
\]
In particular the same threshold applies to recovery of the
whole relaxed class. The estimate \eqref{eq:gamma} is asymptotic.
It does not give a general formula for $\gamma(p)$.

\subsection{The adjacent interval}

The equality immediately below the range of Theorem~\ref{thm:A}
helps distinguish a change of lattice from a change of threshold.
For $4L<m\le5L$ one has
\begin{equation}\label{eq:five}
                 M(s)=(\Gamma_3)_P,\qquad I_{m,L}=m\cJ .
\end{equation}
Here use the same definition \eqref{eq:M} for $s>4$.
Indeed \eqref{eq:allcuts} and \eqref{eq:cover} still hold for
$m>4L$. The only arc requirement for these steps was that a short
clique fit in length $L$, which already follows for $m>3L$.
One and two marks cannot cover all cuts. Equation~\eqref{eq:ideal}
therefore gives the upper inclusion. Conversely, for a generator
$[[U,V],W]$ with three nonsingleton factors, place each across
two occupied layers $01,12,34$, respectively, at heights
$\lfloor mj/5\rfloor$. The bracket $[U,V]$ can retain layer
zero or two. Join it to $W$ at layers two and three or at
layers zero and four after lowering $W$ by $m$. The two
directions coincide, giving this generator as a moment.
This proves equality. The proof of Proposition~\ref{prop:correction}
now applies with the verified upper inclusion in $(\Gamma_3)_P$.
As this lattice is free over $\Z C$, there is no correction.
For example when $p=7$, $L=1$ and $m=5$ one obtains
\[
              G/I_{5,1}\simeq
                   \Z^{42}\oplus(\Z/5)^{60}\oplus\Z/7 .
\]
Indeed the free part has rank $(6!-6)/7=102$ by
\eqref{eq:Witt}. The three-block sublattice has rank $60$
after coinvariants, from $105$ partitions of sizes $2,2,3$
with outer rank two and inner rank product two, divided by
seven. It is primitive in $G_0$ by Lemma~\ref{lem:free}.

\section{A finite bound for short steps}\label{sec:smallq}

For $1\le q\le3$ and $\lfloor p/q\rfloor\ge32$ one has
$R_1=0$. In particular $p\ge97$ suffices for $q=3$.
We give the separate proof since the recurrence alone does
not give this cutoff. It is enough to rule out a crossing of
$[0,8]$ with at most three original letters in each internal
layer. The four arcs of Appendix~\ref{sec:circle} then apply.

\subsection{A prefix restriction}

Let $A,B$ be disjoint, $x=|A|\ge2$ and $y=|B|\ge1$.
Write a multilinear Lie element first on the free generators
$\ad_{B^*}A$ and then on $\ad_{A^*}B$. Call a letter bare if
its prefix is empty. Suppose each term of the first expression
has at most one nonempty prefix and some fixed $b_*\in B$ is
always bare in the second. The element is zero.

Indeed, fixing the unique prefixed generator at the end of
a right comb in the first expression gives terms
\[
            \ad_{a_1}\cdots\ad_{a_{x-1}}
                     \ad_{b_1}\cdots\ad_{b_y}a_x .
\]
Write the innermost bracket as $-[a_x,b_y]$. Distribute the
$x-1$ outer adjoints by the derivation rule. A length-$x$ prefix
at $b_*$ requires $b_y=b_*$ and all adjoints at this letter.
Its prefix and the right comb with that terminal generator
recover both orders. Their coefficients must all vanish.
For the remaining terms use a length-$(x-1)$ prefix at $b_*$.
The other prefixed letter must be $b_y$, with single prefix
$a_x$. This still distinguishes the two letters at $x=2$.
For this fixed generator multidegree the terminal-$b_y$
combs again separate all coefficients, proving the claim.
Consequently, if each side has a fixed bare letter, a nonzero
element requires at least three letters on each side. With
three on one side two fixed bare letters there are impossible.
With only a single bare letter as the entire alphabet on one
side there is no place for the opposite alphabet.

\subsection{Two small matrices}

Use the chain notation of Appendix~\ref{sec:cost}.
For $1\le a\le5$, grade a crossing $Y$ on $[a,a+2]$ with
alphabets $A=A_a$, $Y_0=X_{a+1}$, $Z=B_{a+2}$.
In any nonzero component let the three respective counts be
$u,w,v$. We claim
\begin{equation}\label{eq:localtriple}
                    u=v=3,\qquad w\ge2 .
\end{equation}
At the middle layer the two ideals require at least two
visible letters. At the left end we have the free generators
$\ad_{B_{a+1}^*} A$. Since the element also lies in $E_{a-1}$,
a left external letter must remain bare, while some other
letter has nonempty prefix. The same holds on the right.
Thus $2\le u,w,v\le3$.

For clarity, $B_{a+1}$ here is made of bare middle letters and
adjoint strings in $A,Z$ acting on middle letters, with first
letter in $Z$ whenever nonempty. This follows by alternating
the left and right definitions of the formal letters. If
$u=v=2$, the left expression is a sum of brackets of one
bare $A$ letter with one prefixed $A$ letter. Retaining a
specified middle letter at the end forces an $A$ at the start.
The right expression forces a $Z$ at the start. The terminal
coordinates separate Lie elements, so the component is zero.

If exactly one outer count is two we can interchange sides
and take $(u,w,v)=(3,2,2)$ or $(3,3,2)$. Here is the finite
rank certificate. On the left select any subset of at least
two outer letters of $A$ to remain as heads. Distribute all of
$Z$ and the other $A$ letters into ordered strings for the $w$
middle letters, requiring each nonempty string to start in $Z$.
Use these middle generators in ordered strings acting on the
chosen heads. Leave at least one head bare, allowing any head
to have that role. Form left combs on the resulting generators
with the first head fixed, in all orders of the others.
This gives a spanning list for a possible enlargement of
the left space. Reverse $A,Z$ for the right list. Read linear
words beginning with a fixed member of $Z$ and eliminate the
two lists together modulo two.
\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
$(u,w,v)$ & Left columns & Right columns & Joint rank modulo two\\
\midrule
$(3,2,2)$ & 288 & 96 & 384\\
$(3,3,2)$ & 2,160 & 720 & 2,880\\
\bottomrule
\end{tabular}
\end{center}
The program \texttt{windows.py} implements exactly this test,
using $UV+VU$ in characteristic two and a separate binary pivot
for each column. An odd full minor implies zero rational
intersection. No primitivity conclusion is needed. This proves
\eqref{eq:localtriple}.

\subsection{Overlapping windows}

All three original labels at either end are now required as
heads there. No used $A_a$ letter can hide a layer-$(a+2)$
label, and no used $B_{a+2}$ letter can hide a layer-$a$ label.
These statements transfer to the $E_i$ expressions by
homogeneous grouping.

For $s'=3,4$ fix a used multidegree on the generators
$A_{s'},B_{s'+1}$ of $V_{s'}$. Some $A_{s'}$ letter must
contain a label of layer $s'-2$, since a $B_{s'+1}$ letter
would also have to hide a label of layer $s'-1$.
That $A_{s'}$ letter cannot receive a $B_{s'+1}$ prefix in
the $E_{s'}$ expression. It would then belong to
$R_{s'}^{\rm ext}\subset B_{s'}$ and hide layer $s'-2$.
By the reverse argument with layer $s'+3$ a fixed
$B_{s'+1}$ letter is bare on the opposite side. The prefix
restriction forces exactly three heads on each side in both
$V_3$ and $V_4$.

In a used multidegree in $V_3$, every $B_4$ letter containing
layer five must be bare in the $E_4$ expression. Otherwise it
would enter $L_4^{\rm ext}\subset A_4$ and cost a fourth layer-five
label in $V_4$. There is a fixed bare $A_3$ letter on the other
side. Hence at most one $B_4$ letter contains layer five.
Every $E_4$ word therefore contains at most one $R_4^{\rm ext}$
letter. In $V_4$ this says at most one $A_4$ head has a
nonempty prefix. The opposite side has a fixed bare $B_5$
letter, a contradiction. The bare letter need be fixed only
within its own multidegree. The count is what passes through
the common $E_4$ alphabet.

A single window would not suffice. Take $A=\{a,u,v\}$ and
$B=\{b,x,y\}$. In the element $[[a,[u,x]],[b,[v,y]]]$ the
letters $a,b$ are bare in the respective expressions. The rational intersection
has dimension four in this single window, as checked in
\texttt{adjoints.py}. The argument proves sufficiency of the
stated prime bound and does not assert its optimality.

\section{An integral model of the source on one graph}\label{sec:window}

Return to the actual slope-one graph $H_1$ with $q>0$ and put
$D_*=T_{H_1}$. On full support let $\mathcal R_i$ be the lattice
of expressions retaining $i$ on this graph, as in
Section~\ref{sec:blocks}. Put $d_i(v)=[x_i,v^{(i)}]$ and
\[
 \cL_H=\sum_i\mathcal R_i,\quad
 \cP_j=\sum_{a=0}^{q-1}\mathcal R_{j+a},\quad
 \cV_j=\cP_j+\mathcal R_{j+q},\quad
 \mathcal K=\bigcap_j\cP_j .
\]
These definitions use actual subsets of $F_P$. There are natural
isomorphisms
\begin{equation}\label{eq:windows}
       R_1^C/NR_1\xrightarrow[\sim]{X_1}\tate^0(C,\mathcal K)
                 \xrightarrow[\sim]{\rm inclusion}\tate^0(C,\cL_H).
\end{equation}
This makes the source in \eqref{eq:quant} computable without
listing every lift. The target of the correction still involves
all admissible graphs.

\subsection{Two exact sequences}

Write $\cP=\bigoplus_j\cP_j$, $\cV=\bigoplus_j\cV_j$.
There are integral exact sequences
\begin{align}
 0\longrightarrow D_*\xrightarrow{\rm diag}\bigoplus_i D_*
     \xrightarrow{\rho_*}\cL_H\longrightarrow0,\qquad
 &\rho_*((v_i))=\sum_i d_i(v_i),\label{eq:w1}\\
 0\longrightarrow\mathcal K\longrightarrow\cP
     \xrightarrow{d_{\rm w}}\cV\xrightarrow{\tau}\cL_H
     \longrightarrow0,\qquad
 &(d_{\rm w}y)_j=y_j-y_{j+1} .\label{eq:w2}
\end{align}
Here $\mathcal K$ maps to constant arrays and $\tau$ sums the slots.
Reopening at an edge as in Section~\ref{sec:blocks} shows that
$\Phi(\one_B,v)$ lies in $\mathcal R_i\cap\mathcal R_j$ when
that edge is $ij$ and $B$ is its $i$-side. Continuing to a
single letter gives $d_i(D_*)\subseteq\mathcal R_i$.
A legal top bracket is a sum of the $d_i(v)$ over one side.
This proves surjectivity in \eqref{eq:w1}. If the sum vanishes,
the coefficient of each cyclic order in $v_i$ and $v_j$ agrees
for any two successive letters $j,i$ of that order, by reading
the linear word beginning with $i$ and ending with $j$. Going
around the word gives the diagonal kernel.

In $\cV/d_{\rm w}\cP$ all copies of $\mathcal R_i$ agree,
by successive overlaps of their windows. Elements in
$\mathcal R_i\cap\mathcal R_j$ agree there for neighbouring
representatives because the two have a common window.
When $U$ retains $i$ and $Z$ is a Lie expression in branches
represented by neighbours of $i$, we have in this quotient
\begin{equation}\label{eq:windowexpand}
             [U,Z]\equiv\sum_{k\in\supp U}d_k(\cyc(UZ)).
\end{equation}
For a single letter this is the definition. For
$U=[U_1,U_2]$ retaining the first representative use
\[
 [[U_1,U_2],Z]=[U_1,[U_2,Z]]+[U_2,[Z,U_1]] .
\]
The second term can retain the second representative as well
as the first, by expanding $[Z,U_1]$ at the first. Move it to
the second slot. The two reopened cyclic expressions agree,
so induction proves \eqref{eq:windowexpand}. By this formula
the maps $d_i$ give a surjection from $\bigoplus_i D_*$ to
the quotient. Applying the formula to $[U,V]$ and $[V,U]$
at a common seed cancels the diagonal. Now \eqref{eq:w1}
gives a surjection from $\cL_H$ to the quotient, inverse to
summation. This proves \eqref{eq:w2} without assuming a formula
for the intersection of two windows.

\subsection{The cut sign and two connecting maps}

Put $h_j=\sum_{0\le a<j}e_a$ and $B_*=\ker\tau$. On
$M_{H_1}$ define
\[
      \beta(f)_j=X_1(f)-\Phi(h_j,\Sigma f)
                =\sum_k\Phi(k-h_j,f_k).
\]
For a forward tree edge $a\to b$ of length at most $q$,
the actual lift $x+pk$, $x_i=i$, satisfies
\[
      (k-h_j)_b-(k-h_j)_a=\one_{\{j\in(a,b]\}} .
\]
At a crossing $b$ is one of $j,\ldots,j+q-1$. Decomposing the
potential into edge differences times side indicators and
reopening the tree gives $\beta(f)_j\in\cP_j$.
The shift is $k\mapsto\sigma k+e_0$ and
$h_{j+1}=\sigma h_j+e_0$, modulo constants at the wrap.
Thus $\beta$ is equivariant, $d_{\rm w}\beta(f)=(d_j(\Sigma f))_j$,
and on $R_1$ it is the constant array $X_1(f)$.

We obtain a comparison of the short exact sequence
$0\to R_1\to M_{H_1}\to D_*\to0$ with the first short exact
sequence of \eqref{eq:w2}, via $X_1,\beta,d_\bullet$, where
$d_\bullet(v)=(d_j(v))_j$. Another comparison takes
\eqref{eq:w1} to the second short exact sequence of
\eqref{eq:w2} by $d_\bullet,(d_j)_j$ and the identity.
All four middle terms are sums of free orbit modules.
For such a sequence $0\to A\to U\to B\to0$, lift an element
of $B$ to $u\in U$. The two connecting isomorphisms are
\[
  \tate^{-1}(C,B)\longrightarrow\tate^0(C,A),\quad b\longmapsto Nu,
  \qquad
  \tate^0(C,B)\longrightarrow\tate^{-1}(C,A),\quad b\longmapsto\Delta u .
\]
Their inverses follow from the norm and difference identities
on $U$. The second comparison identifies the negative groups
of $D_*$ and $B_*$, hence the first gives the $X_1$ isomorphism.
For $z\in\mathcal K^C$ put $z$ in slot zero of $\cP$ to get
$y'$. Then $Ny'$ is constant with value $z$ and $d_{\rm w}y'$
is $\Delta$ of the array $u'$ with $z$ in slot $p-1$ of $\cV$.
Its sum is $z$. Thus the other isomorphism is inclusion with
the stated sign, proving \eqref{eq:windows}.

\subsection{Recovering the actual representative}

Given $z\in\cL_H^C$ write $z=\sum d_i(v_i)$. Equation
\eqref{eq:w1} shows that $w=Sv_{i-1}-v_i$ is independent of
$i$ and $N_Sw=0$. Integrate the trees of $w$ to obtain $f$
with $\Sigma f=w$, and put $r=Nf$. Using
$\sum_{j=i+1}^{p-1}S^jw=v_i-S^{i+1}v_{p-1}$ in the cut formula
gives
\[
 X_1(r)-z=N\big(X_1(f)-d_{p-1}(v_{p-1})\big)\in N\cL_H .
\]
Here $X_1(f)=\beta(f)_0\in\cP_0$.
If $z\in\mathcal K^C$, the difference is in $N\mathcal K$
by injectivity of the second map in \eqref{eq:windows}.
One must test $X_1(r)$ in $NM(s)$. We have not assumed
$\mathcal K\subseteq M(s)$, so testing an arbitrary $z$
there could change the answer. The sign in $\beta$ and all
seed changes of the seventeen-label example are checked by
\texttt{reopening.py}.

\section{Recovering four-block readings at a single cut}\label{sec:fourcuts}

We use the notation of Section~\ref{sec:cuts}, with $m>5\ell$.
Let $E_t^{[4]}\subset E_t$ be generated by trees that partition
all their leaves into at least four legal rooted subtrees of
size at least two, each with a retained representative. Above
these subtrees every join uses two adjacent representatives
and keeps one of them, with the last join crossing the cut.
Representatives and partitions may change with $t$. We show
\begin{equation}\label{eq:fouratom}
                  \bigcap_t E_t^{[4]}\ \subseteq\ L_6 .
\end{equation}

\subsection{The paths of four selected points}

Fix a tuple of four marked traces as in \eqref{eq:ideal}.
Unless their minimal cliques cover all cuts its coefficient on
an element of $\bigcap_t E_t$ is zero. Suppose they cover all
cuts and write $v\in A_4$ for the vector of first-letter sums
on the four marks. A generator of $E_t^{[4]}$ contributing to
this coefficient must have exactly four of the specified subtrees
and one mark in each. Its upper joins use just four points, one
from each minimal clique.

Extend each minimal arc to length $\ell$. Write the cyclically
ordered starts as $s_i$, breaking ties consistently. Their gaps
$g_i$ are at most $2\ell$ by coverage, and at least two gaps
exceed $\ell$ since $m>5\ell$. For a long gap take as interior
cuts the integers $s_i+\ell\le t<s_{i+1}$ in lifted coordinates.

Integrate the three short tree edges on the chosen points.
Their span is at most $3\ell$, so the starts of their arcs
span at most $4\ell<m$. Renumber to have
$s_1\le\cdots\le s_4$. The omitted gap
$g_4=m-(s_4-s_1)$ exceeds $\ell$. No edge crosses its interior.
Write $r_1\le\cdots\le r_4$ for the sorted selected points,
without assuming that the ordering of their owners is the same.
The order statistics satisfy $s_i\le r_i\le s_i+\ell$. Since
successive point differences are at most $\ell$, any two
successive used start gaps sum to at most $3\ell$. Also
\[
             r_4-r_1\ge m-g_4-\ell>2\ell .
\]
Thus no two points coincide and no nonconsecutive pair can be
joined in this lifted tree. Its edges form the ordered path.

If at least two different omitted gaps occur, the two lower
points must come from $s_1,s_2$. Otherwise
$s_3\le r_2<r_3\le s_2+\ell$. Hence $g_2<\ell$,
$s_3-s_1\le2\ell$ and $s_4-s_2\le2\ell$.
Then $g_3+g_4>3\ell$ and $g_4+g_1>3\ell$.
A second omission cannot be $g_2$, and omitting either $g_1$
or $g_3$ leaves a forbidden consecutive pair. This proves
the claim. Each of the two pairs can still change its internal
order.

A balanced top shape $[[a,b],[c,d]]$ has zero first-letter
vector. In a comb the top edge of the path must be an end
edge. Reading from its singleton as $a,b,c,d$, the remaining
branch must retain $b$ for the last join. Starting with $b,c$
would lose $b$ or prevent the attachment of $d$. Thus the
innermost pair is $c,d$, giving $\pm(e_c-e_d)$.

Let $J_t\subseteq A_4$ be the span of all such innermost
differences for legal combs using these four cliques across
the cut $t$. If there are no paths, $J_t=0$ for all $t$.
With one possible omitted gap, $J_t=0$ in its interior. With
two or more, at an interior cut of a long gap only the pair
of starts bounding it can give the top edge, by the ordering
just proved. The lost direction is at most the complementary
difference line. Two different long gaps give different
complementary lines. Any two such differences extend to an
integral basis of $A_4$ by completing a forest to a tree.
Thus $v$ is recovered over $\Z$ from its residues modulo $J_t$
at at most two cuts. A vector in every $J_t$ vanishes.
For \eqref{eq:fouratom} all these residues vanish, and
forgetting partial commutations gives zero in \eqref{eq:Q}.
The same recovery works for arbitrary $Y\in\bigcap_t E_t$
if all remaining terms are retained.

\subsection{How often a nonzero residue must occur}

For the same four cliques and $v\ne0$ one has
\begin{equation}\label{eq:manycuts}
 \#\{t:v\notin J_t\}\ \ge\
   \begin{cases}2m-8\ell&\text{if }5\ell<m\le6\ell,\\
                 m&\text{if }m>6\ell .
   \end{cases}
\end{equation}
Indeed a path requires $m-4\ell\le g_4\le2\ell$.
It suffices to count the cuts where $v\in J_t$ in the first range.

For a single omitted gap the two possible end edges cover cuts
in the respective intervals
\[
 [r_1,r_2)\subseteq[s_4-3\ell,s_1+2\ell),\qquad
 [r_3,r_4)\subseteq[s_4-\ell,s_1+4\ell).
\]
Since $s_4-s_1>3\ell$, the outer intervals are disjoint, each
of length at most $7\ell-m$. If both sides supply cuts where
$v\in J_t$, the first start must be in the lower pair and
the last in the upper pair, since
$r_3\ge s_4-\ell>s_1+2\ell$ and symmetrically at the other
end. The low side omits coordinate one in every difference,
the high side omits coordinate four. Hence $v$ is a nonzero
multiple of $e_2-e_3$. Each qualifying low cut then requires
both top pairs $12,13$, so $r_2\ge s_3$ for the second pair
and $t\ge s_3-\ell$. Each qualifying high cut requires pair
$24$, hence $t<s_2+2\ell$. The combined length is at most
$6\ell-(s_4-s_1)-(s_3-s_2)\le8\ell-m$.

With multiple omitted gaps, a top pair $i,i+1$ covers at most
$[s_i,s_{i+1}+\ell)$. Opposite pairs cannot cover a common
cut. For their covering arcs to meet, one intervening gap
would be shorter than $\ell$ and therefore could not be omitted.
Both paths would have to omit the other intervening gap, putting
the same cut in the two disjoint end intervals above.
Thus the available complementary differences at one cut come
from at most two adjacent edges. A specified top pair covers at
most $7\ell-m$ cuts for one omission. If it can use both
omissions, then $g_{i-1},g_{i+1}\ge m-4\ell$ and
$g_i+g_{i+1}\le3\ell$ for one of the paths. Thus
$g_i+\ell\le8\ell-m$.

Four nonzero coordinates of $v$ are impossible at a qualifying
cut. Three, or two adjacent ones, require a specified difference
edge, and the last bound applies. For two opposite nonzero
coordinates, one of two paths of two adjacent differences is
required. Each path needs an intersection of two consecutive
covering arcs, of length at most $\ell$ since
$g_i+g_{i+1}+\ell\le5\ell<m$. This gives at most
$2\ell\le8\ell-m$ cuts, completing \eqref{eq:manycuts}.

The geometric count is sharp for independent cliques. Put
$m=5\ell+\alpha$, $1\le\alpha\le\ell$, use the full intervals
of length $\ell$ starting at $0,\ell+\alpha,\ell+\alpha,3\ell+\alpha$
with distinct labels, and take $v=e_2-e_3$. For each of
\[
 (\alpha,\ell+\alpha,2\ell+\alpha,3\ell+\alpha),\qquad
 (\ell,2\ell,2\ell+\alpha,3\ell+\alpha)
\]
exchange the ownership of the two middle points. The two
readings give $v$ at cuts in $[\alpha,2\ell)$ and
$[2\ell+\alpha,3\ell+\alpha)$, together $8\ell-m$ cuts.
This attainment concerns the geometric count alone.

\subsection{One cut on the fixed graph}

At $m=p$, $\ell=q$, $x=X_1(r)$ is invariant for $r\in R_1^C$.
The data $v\bmod J_t$ at one cut, for all trace tuples and
marks, give the corresponding residues at every cut by translation.
Unrecorded residues are zero. The integral recovery above and
the four-mark calculation following \eqref{eq:tateQ} yield
$P_4x$. If $P_4x\ne0$, the translates of at least one tuple
give at least $2p-8q$ nonzero residues at that one cut for
$p\le6q$, or $p$ for $p>6q$. The marked four-set has no
nontrivial translation stabilizer.

In $5<p/q\le6$ a sufficient condition for vanishing is
$x\in E_t^{[4]}+NM(p/q)$ at one cut. Subtract an actual
integral norm. The invariant remainder lies in every translated
$E_t^{[4]}$, hence in $L_6^C=NL_6$. After fixing that norm,
rational membership of the remainder in $E_t^{[4]}$ even
suffices because $L_6$ is primitive in $(\Gamma_4)_P$.

It is essential to keep the residual terms with singleton
attachments. For $p=11,q=2$ take
\[
 \begin{gathered}
 A=[1,2],\quad B=[3,4],\quad C_*=[5,[6,7]],\quad D=[8,[9,10]],\\
                 Y=[0,[A,[B,[C_*,D]]]] .
 \end{gathered}
\]
Representatives $2,4,6,8$ allow successive retentions $6,4,2$,
then a join across cut zero. For marks $2,4,7,10$ give letter
zero to the first branch. The minimal cliques are
$\{0,1,2\},\{3,4\},\{5,6,7\},\{8,9,10\}$.
The first-letter vector reads a unit on $e_{C_*}-e_D$ up to
sign. A four-point comb at cut zero can only use $10,1$ as
the top edge, losing just the $e_B-e_{C_*}$ line. Hence
$Y\in E_0\cap(\Gamma_4)_P$ but $Y\notin E_0^{[4]}$.
This is a single-cut example. It has no asserted invariant
relation or correction.

\section{Scope of the computational checks}\label{sec:verification}

The source archive includes two signed examples, nineteen checks
and their outputs in \texttt{anc/}. From the extracted archive root,
run \texttt{python3 -B anc/reproduce.py} with Python 3.12, assertions
enabled and SymPy 1.14.0. It verifies the embedded file manifest,
rebuilds the thirty-one-label data and compares the outputs byte
for byte. Only the two small
ranks in Appendix~\ref{sec:smallq} enter a proof as finite
eliminations. The other calculations check signs, normalizations
and implications used in the proofs.

\subsection{What the finite checks distinguish}

In the seventeen-label example the reverse tree check makes
$491\,520$ successful inverse insertions per tree and rejects
six altered inputs. The seed changes give $35$ and $28$
signed re-expressions across the sixteen edges of the two
trees. Using $k+h_j$ instead of $k-h_j$ fails in all $34$
cut tests. The thirty-one-label check uses all $120$ permutations
of the five factors and obtains the signed linear coefficient
on every translate separately. It also tests sixteen altered
certificates by reverse decoding.

As a separate test of the two signs, in arity seven take
\[
 \begin{array}{ll}
 B_A=d(\bigwedge^5 E), & x_A=\omega^2/2,\\
 B_B=d*d(\bigwedge^3 E), & x_B=d*\omega
 \end{array}
\]
in $\bigwedge^4 E$. Map the basis vector $e_I$ to the sum
of translates under permutations of
$Y=[[0,1],[[2,3],[4,[5,6]]]]$ sending the list $(0,2,4,5)$
to the set $I$, weighted by the sign of its order there. Test
the images of $x_A,x_B$ in the respective image lattices.
Both lattices have rank $15$ and norm rank three. In the first
the degree-five signed target reads $-288$ at $(0,1,2,4,5)$,
and in the second the degree-four ordinary target reads $-576$
at $(0,1,2,4)$. Both corresponding boundary coordinates have
greatest common divisor $672$. The other branch in each case
has an integer solution. Both tests vanish after enlargement
to $(\Gamma_3)_P$. The program \texttt{ind\_hnf.py} verifies
these statements by Hermite forms. They concern restricted
algebraic lattices, with no claim of a fixed-cell input.

Two implementations of the four-clique calculation give the
same minimum number of cuts with nonzero residues.
The middle row below is a circle of sites used solely for the
geometric lemma.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$m$ & $\ell$ & Arc profiles & Minimum number\\
\midrule
11 & 2 & 49 & 6\\
18 & 3 & 83 & 12\\
19 & 3 & 56 & 19\\
\bottomrule
\end{tabular}
\end{center}
For $p=11$ two identities in \eqref{eq:dist} are checked in
$65\,890$ formal coefficient coordinates in total. At $(p,q)=(11,2)$
the $539$ choices of four pairwise disjoint short chords give
$66$ failures of the lift modulo $p^2$, $385$ choices admitting
an exact signed solution alone and $88$ admitting also an ordinary
unit solution. At $(31,6)$ the crossing check takes $15\,159$
disjoint pairs through $454\,770$ multiplier orders counted
with their pairs. These counts test the chord equations. They
do not enumerate the graph relations or determine the correction.

\subsection{Previously checked coverage data}

For orientation, earlier separate coverage calculations for
the same observation gave
\[
 \begin{array}{c|ccccc}
 p&5&7&11&13&17\\ \hline
 \gamma(p)&4&5&6&7&8 .
 \end{array}
\]
In particular $m_{\rm full}=8L+1$ for seventeen small circles.
At $L=2$ a modulus of $17$ is safe, whereas the example in
Section~\ref{sec:examples} has $L=3$. These statements refer to
different inputs. Earlier bounds also give
$\gamma(23)\ge9>\kappa(23)=8$ and the asymptotic lower estimate
$4\log_3 p-O(1)\le\gamma(p)$. The direct estimate
\eqref{eq:gamma} is an upper bound. These values and lower bounds come from earlier, unpublished
coverage calculations. The proofs here do not use them. The
underlying records and the large seventeen-label enumeration
are outside the scope of the checks reported here.

\subsection{Index to the verification programs}

Under \texttt{anc/}, each name denotes a file in \texttt{checks/} with
extension \texttt{.py}. The \texttt{.log} file in \texttt{results/} with
the same stem records the full output. The first row supplies the
finite ranks used in the open-chain argument. The other rows
can be read independently.
\begin{center}
\begingroup\small
\renewcommand{\arraystretch}{1.20}
\begin{tabular}{@{}p{.37\linewidth}p{.59\linewidth}@{}}
\toprule
Programs & Quantity checked\\
\midrule
\texttt{windows}
 & The two joint ranks over $\mathbb F_2$ in Appendix~\ref{sec:smallq}\\
\texttt{adjoints}, \texttt{ind\_chain}
 & Local intersections, chain costs and the choice of a solution in \eqref{eq:quant}\\
\texttt{ind\_tree}, \texttt{reopening}
 & Signed tree growth, cut signs and the coefficient $-17$\\
\texttt{actual\_motion}, \texttt{motion}
 & Forward construction and inverse decoding for the coefficient $+31$\\
\texttt{ind\_hnf}
 & Two restricted lattices and both types of boundary\\
\texttt{trace\_cuts}, \texttt{four\_cuts}, \texttt{arcs}
 & Three-mark signs and four-mark cut counts\\
\texttt{block}, \texttt{four\_rows}
 & Equal-length symmetries and the comparison index in arity eleven\\
\texttt{colour\_columns}
 & A coloured projection on two lifts and its translation factor\\
\texttt{polynomial}, \texttt{distance\_forms}
 & Exterior signs, comparison chains and distance substitutions\\
\texttt{endpoints}, \texttt{lift}, \texttt{lift\_screen}
 & Chord crossings, integer solutions and lifts modulo $p^2$\\
\bottomrule
\end{tabular}
\endgroup
\end{center}

In particular, \texttt{lift\_screen} accepts a list of chord
quadruples and tests rows of $C_0,C_1$. It has no input for the
global family of graph relations. A rank increase in its output
cannot give the separating functional in
Section~\ref{sec:algorithm}.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\small\raggedright

\endgroup

\clearpage
\phantomsection
\addcontentsline{toc}{section}{Research guidance, AI assistance and authorship}
\section*{Research guidance, AI assistance and authorship}

Rui Hao directed the research, guided its development, and oversaw the
preparation of the manuscript.

OpenAI’s ChatGPT and Codex provided substantial assistance in
mathematical exploration, the development of proofs and counterexamples,
computational verification, literature review, and manuscript
preparation. The text was primarily generated by AI. Additional
AI-assisted checks were conducted internally.

Rui Hao has reviewed and understood the research overview and the
statements of the main results, but has not independently verified all
mathematical proofs. Rui Hao has authorized public posting of this
version on Hexagon.

The manuscript has not undergone external peer review.

The complete original existence arguments of December 25 and 26, 2026
and the associated contemporaneous review notes were unavailable. The
geometric arguments presented here use the subsequent reconstructions.
The literature discussion is selective and does not establish priority.

The author grants Hexagon a perpetual, non-exclusive licence
to distribute this article under HEX NOAI 1.0.

\begingroup
\raggedright\hyphenpenalty=10000\exhyphenpenalty=10000
\medskip\noindent No permission is granted to use this manuscript or supplementary materials for training or fine-tuning AI models without the rights holder’s express written consent.\par
\endgroup
\end{document}